%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[letterpaper,margin=1.2in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{tikz-cd}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{20,55,125}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{pdftitle={First Koszul homology and multiplicity under m-adic perturbations},pdfauthor={Nicholas Cox-Steib}}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}

\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=4pt}
\newlist{romlist}{enumerate}{1}
\setlist[romlist]{label=\textup{(\roman*)},ref=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\newlist{alphlist}{enumerate}{1}
\setlist[alphlist]{label=\textup{(\alph*)},ref=\textup{(\alph*)},leftmargin=*,itemsep=2pt,topsep=4pt}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{question}[theorem]{Question}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{diagramD}{Diagram $\mathcal D$}
\newtheorem{claim}{Claim}
\crefname{mainthm}{Theorem}{Theorems}
\crefname{construction}{Construction}{Constructions}
\crefname{question}{Question}{Questions}
\crefname{claim}{Claim}{Claims}
\crefname{romlisti}{}{}
\crefname{alphlisti}{}{}
\numberwithin{equation}{section}

\newcommand{\uf}{\underline{f}}
\newcommand{\ug}{\underline{g}}
\newcommand{\ue}{\varepsilon}                          
\newcommand{\ux}{\underline{x}}
\newcommand{\uy}{\underline{y}}
\newcommand{\uY}{\underline{Y}}
\newcommand{\uU}{\underline{U}}
\newcommand{\ufe}[1][\varepsilon]{\underline{f+#1}}     
\newcommand{\fe}{(\ufe)}                               
\newcommand{\Mbar}{\overline{M}}
\newcommand{\Rbar}{\overline{R}}
\newcommand{\Nbar}{\underline{N}}                      
\newcommand{\Mp}[1][\varepsilon]{\overline{M}_{(\underline{f+#1})}}   
\newcommand{\Rp}[1][\varepsilon]{\overline{R}_{(\underline{f+#1})}}
\newcommand{\Np}[1][\varepsilon]{\underline{N}_{(\underline{f+#1})}}  
\newcommand{\fkm}{\mathfrak m}
\newcommand{\mR}{\mathfrak m_R}
\newcommand{\mA}{\mathfrak m_A}
\newcommand{\mS}{\mathfrak m_S}
\newcommand{\fkp}{\mathfrak p}
\newcommand{\fkq}{\mathfrak q}
\newcommand{\fkP}{\mathfrak P}
\newcommand{\fka}{\mathfrak a}
\newcommand{\fkb}{\mathfrak b}
\newcommand{\fkc}{\mathfrak c}
\newcommand{\fkl}{\mathfrak l}
\newcommand{\cD}{\mathcal D}
\newcommand{\NN}{\mathbb N}
\newcommand{\FF}{\mathbb F}
\newcommand{\len}{\lambda}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\minh}{minh}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\AR}{AR}
\DeclareMathOperator{\depth}{depth}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\Soc}{Soc}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\init}{in}
\DeclareMathOperator{\HK}{HK}                        
\newcommand{\eHK}{e_{\mathrm{HK}}}
\newcommand{\eHKa}{e_{\mathrm{HK}}^{(a)}}
\newcommand{\ea}{e^{(a)}}
\newcommand{\KH}{\mathbf{H}}                           
\newcommand{\KK}{\mathbf{K}}                           
\newcommand{\chiHK}{\chi_{\mathrm{HK}}}
\newcommand{\Lq}{\Lambda}
\newcommand{\red}{\mathrm{red}}
\newcommand{\sep}{\mathrm{s}}
\newcommand{\srat}{s_{\mathrm{rat}}}
\newcommand{\srel}{s_{\mathrm{rel}}}
\newcommand{\lra}{\longrightarrow}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\bracket}[2]{#1^{[#2]}}
\allowdisplaybreaks[1]

\begin{document}

\title[Koszul homology and multiplicity under $\fkm$-adic perturbations]{First Koszul homology and multiplicity\\ under $\fkm$-adic perturbations}
\author{Nicholas Cox-Steib}
\date{December 15, 2026}

\begin{abstract}
Let $I$ be an ideal in a Noetherian local ring $(R,\mR)$ with minimal generators $f_1,\dots,f_c$, and let $M$ be a
finite $R$-module such that $M/IM$ has positive dimension. We compare $M/IM$ with the quotients
$M/(f_1+\varepsilon_1,\dots,f_c+\varepsilon_c)M$, where the $\varepsilon_i$ lie in a large power of $\mR$. We show
that the dimension and the Hilbert--Samuel multiplicity of $M/IM$ are shared by all sufficiently small perturbations
if and only if the first Koszul homology $\KH_1(I;M)$ has smaller dimension than $M/IM$. In characteristic $p>0$ the
same condition implies that the Hilbert--Kunz functions of the perturbations converge uniformly, and that the
Hilbert--Kunz multiplicities of two perturbations which agree modulo $\mR^{T}$ differ by at most a constant times
$1/T$; no assumption of reducedness, equidimensionality or $F$-finiteness is needed. As a special case we get the
$\mR$-adic continuity of $f\mapsto\eHK(R/(f))$ for all nonzero $f\in\mR$ in a local domain $R$: there are $T_0$ and
$C$ such that $|\eHK(R/(f+\varepsilon))-\eHK(R/(f+\varepsilon'))|\le C/T$ whenever
$\varepsilon,\varepsilon'\in\mR^{T_0}$ and $\varepsilon-\varepsilon'\in\mR^{T}$. Without any condition on
$\KH_1(I;M)$, the same estimate holds for the alternating sum of the Hilbert--Kunz multiplicities of the Koszul
homology modules of the perturbed generators. It follows that the condition on $\KH_1(I;M)$ is also necessary: if it
fails, there are perturbations of arbitrarily high order whose Hilbert--Kunz multiplicity, computed in the dimension
of $M/IM$, is smaller than that of $M/IM$ by a fixed amount. Applications are given to radical extensions, the
$F$-signature, the $F$-rational signature, and Taylor's $s$\nobreakdash-multiplicity.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\input{01-introduction}
\input{02-perturbations}
\input{03-technical-tools}
\input{04-hilbert-samuel}
\input{05-hilbert-kunz}
\input{06-euler-characteristic}
\input{07-applications}
\input{08-examples}

\bibliographystyle{amsalpha}
\bibliography{refs}

\end{document}

%% file: 01-introduction.tex
\section{Introduction}\label{sec:intro}

The subject of this paper is the comparison of a fixed ideal, $I=(f_1,\dots,f_c)=(\uf)$, inside a Noetherian local
ring, $(R,\mR)$, with the ideals
\[
(f_1+\varepsilon_1,\ f_2+\varepsilon_2,\ \dots,\ f_c+\varepsilon_c)=\fe,
\]
where $\varepsilon_1,\dots,\varepsilon_c$ are in some large power of the maximal ideal. We refer to the ideals $\fe$
as \emph{$\mR$-adic perturbations} of $I$. When $M$ is an $R$-module we use the notation
\[
\Mbar:=\frac{M}{IM}=\frac{M}{(\uf)M}\qquad\text{and}\qquad\Mp:=\frac{M}{\fe M},
\]
and we also speak of the quotients $\Mp$ as perturbations of $\Mbar$. We want to understand the relationship between
$\Mbar$ and its perturbations.

The idea of perturbing the equations which define a singularity is quite natural, and interest in $\fkm$-adic
perturbations is not new. Building on work of Samuel \cite{Sam56}, Hironaka \cite{Hir65} considered an ideal $I$ in a
power series ring $S=k[[x_1,\dots,x_n]]$ such that $S/I$ is a reduced equidimensional isolated singularity, and showed
that every sufficiently small perturbation $J$ of $I$ of the same height which again defines a reduced
equidimensional isolated singularity is of the form $J=\sigma(I)$ for an automorphism $\sigma$ of $S$. This work was
continued by Cutkosky and Srinivasan \cite{CS93,CS97}. Eisenbud \cite{Eis74} showed that the homology of a complex is
well behaved under perturbations of high order; for example, small perturbations of a regular sequence are again
regular sequences. More recently, De Stefani and Smirnov \cite{DSS24} formalized the notion of an $\fkm$-adically
stable property of local rings and related it to the deformation of the property.

The behavior of numerical invariants under perturbations has also been studied. Srinivas and Trivedi \cite{ST96}
showed that the Hilbert function of $R/I$ with respect to an $\mR$-primary ideal can only decrease when the generators
of $I$ are replaced by a sufficiently small perturbation, and Ma, Quy and Smirnov \cite{MQS20} proved that it does not
change at all when $I$ is generated by a filter-regular sequence. Related results for the associated graded ring, for
Koszul homology and for Bass and Betti numbers can be found in \cite{QT23,Tru26b,Tru26a}. In positive characteristic,
Polstra and Smirnov \cite{PS20} proved that if $I$ is generated by part of a system of parameters in an $F$-finite
Cohen--Macaulay local ring and the completion of $R/I$ is reduced, then the Hilbert--Kunz multiplicity of the
quotient $R/I$ exhibits a remarkable continuity when the generators of $I$ are perturbed (see \cref{thm:B} below for a
statement).

The author's thesis \cite{CS21} (see also \cite{CS20}) extended the theorem of Polstra and Smirnov to local rings
which are not necessarily Cohen--Macaulay, under a condition on the first Koszul homology of $I$ and some
further assumptions. The present paper is an updated form of that work. It turns out that the condition on the
Koszul homology is exactly the right one, and that the other assumptions are not needed.

Before stating the results we look at a simple example. Two quotients $\Mbar$ and $\Mp$ with
$\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$ agree modulo $\mR^{T}$, so any invariant which only depends on a
truncation of fixed order is unchanged by small perturbations. A multiplicity depends on all of the truncations
$\Mbar/\mR^{n}\Mbar$ at once, and it can change under arbitrarily small perturbations.

\begin{example}\label{ex:intro}
Let $k$ be a field, let $R=k[[x,t,u]]/(u^{2},xu)$ and $I=(x)$. As a module over $k[[x,t]]$ we have
$R=k[[x,t]]\oplus u\,k[[t]]$. The quotient
\[
\Rbar=R/(x)=k[[t,u]]/(u^{2})
\]
has dimension one and multiplicity $e(\Rbar)=2$. For $N\ge1$ the element $x+t^{N}$ is a perturbation of $x$ of
order $N$. In the quotient $x$ is identified with $-t^{N}$, so the relation $xu=0$ becomes $t^{N}u=0$, and
\[
R/(x+t^{N})=k[[t,u]]/(u^{2},t^{N}u)
\]
has multiplicity $1$, no matter how large $N$ is. Counting the monomials $t^{i}$ and $ut^{i}$ of degree at most $n$
(see \cref{fig:intro}) one finds
\[
\len\bigl(\Rbar/\mR^{n+1}\Rbar\bigr)=2n+1\qquad\text{and}\qquad
\len\bigl(R/(x+t^{N},\mR^{n+1})\bigr)=n+1+\min\{n,N\}.
\]
The two Hilbert functions agree for $n\le N$, and after that their slopes differ by one. Note that
\[
\KH_1(x;R)=(0:_Rx)=u\,k[[t]]
\]
is a module of dimension one, the same as the dimension of $\Rbar$.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.6cm,y=0.6cm,every node/.style={font=\small}]
\begin{scope}
\foreach \i in {0,...,7} {\fill (\i,0) circle (2.1pt); \fill (\i,1) circle (2.1pt);}
\node at (8,0) {$\cdots$}; \node at (8,1) {$\cdots$};
\node[left] at (-0.4,0) {$1$}; \node[left] at (-0.4,1) {$u$};
\foreach \i/\lab in {0/1,1/t,2/t^{2},3/t^{3},4/t^{4},5/t^{5},6/t^{6},7/t^{7}} {\node[below] at (\i,-0.35) {$\lab$};}
\node at (3.7,2.1) {$k[[t,u]]/(u^{2})$};
\end{scope}
\begin{scope}[xshift=7.2cm]
\foreach \i in {0,...,7} {\fill (\i,0) circle (2.1pt);}
\foreach \i in {0,...,3} {\fill (\i,1) circle (2.1pt);}
\foreach \i in {4,...,7} {\draw[gray] (\i,1) circle (2.1pt);}
\node at (8,0) {$\cdots$}; \node[gray] at (8,1) {$\cdots$};
\node[left] at (-0.4,0) {$1$}; \node[left] at (-0.4,1) {$u$};
\foreach \i/\lab in {0/1,1/t,2/t^{2},3/t^{3},4/t^{4},5/t^{5},6/t^{6},7/t^{7}} {\node[below] at (\i,-0.35) {$\lab$};}
\node at (3.7,2.1) {$k[[t,u]]/(u^{2},t^{N}u)$,\quad $N=4$};
\end{scope}
\end{tikzpicture}
\caption{Monomial bases of $R/(x)$ and $R/(x+t^{N})$ in \cref{ex:intro}. The open dots are the monomials $ut^{i}$
with $i\ge N$, which vanish in the perturbation.}
\label{fig:intro}
\end{figure}

In general, let $\KH_1(I;M)$ denote the first Koszul homology of a minimal set of generators of $I$ with coefficients in
$M$. The condition which plays the central role in this paper is
\begin{equation}\label{eq:H1}
\dim \KH_1(I;M)<\dim\Mbar .
\end{equation}
It was introduced in \cite[Section~2.3]{CS21}. Condition \eqref{eq:H1} holds if and only if a minimal generating set
of $I$ is a regular sequence on $M_{\fkp}$ for every prime $\fkp$ in the support of $\Mbar$ with
$\dim R/\fkp=\dim\Mbar$ (\cref{prop:H1}). For example, it holds when $I$ is generated by an $M$-regular sequence, when
$I$ is generated by a sequence which is filter-regular on $M$ and $\dim\Mbar\ge1$, and when $M=R$ is a domain and
$I$ is a nonzero principal ideal. It fails in \cref{ex:intro}.

\subsection{Summary of main results}\label{ss:results}

In the statements below the Hilbert--Samuel multiplicity and the Hilbert--Kunz multiplicity of a finite $R$-module
$V$ with respect to an ideal $J$ are denoted by $e(J,V)$ and $\eHK(J,V)$, respectively. The dimension of the zero
module is $-\infty$. When $\dim\Mbar=0$ the ideal $I+\Ann_R(M)$ is $\mR$-primary, and then $\Mp=\Mbar$ for all
sufficiently small perturbations (\cref{cor:primary}); so we always assume that $\dim\Mbar\ge1$.

\begin{mainthm}\label{thm:A}
Let $(R,\mR)$ be a Noetherian local ring, let $I\subset R$ be an ideal, and let $M$ be a finite $R$-module such that
$a:=\dim\Mbar\ge1$. The following are equivalent.
\begin{romlist}
\item\label{thm:A:1} $\dim \KH_1(I;M)<a$.
\item\label{thm:A:2} There are an $\mR$-primary ideal $J$ and a $T\in\NN$ such that, for all minimal generators
$(f_1,\dots,f_c)=I$ and all $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$,
\[
\dim\Mp=a\qquad\text{and}\qquad e\bigl(J,\Mp\bigr)=e\bigl(J,\Mbar\bigr).
\]
\item\label{thm:A:3} For every $\mR$-primary ideal $J$ there is a $T\in\NN$ as in \ref{thm:A:2}.
\end{romlist}
\end{mainthm}

The implication \ref{thm:A:1}$\Rightarrow$\ref{thm:A:3} is \cite[Theorem~4.1.5]{CS21}, where it is proved for
equicharacteristic rings; the proof given in \cref{sec:HS} works in every characteristic. The implication
\ref{thm:A:2}$\Rightarrow$\ref{thm:A:1} is new, and it answers \cite[Section~5.2, Question~2.3]{CS21}: condition \eqref{eq:H1}
is the correct general condition for the Hilbert--Samuel multiplicity to be preserved. \Cref{thm:A} is a
consequence of a formula for the multiplicities of all small perturbations (\cref{thm:HSformula}), which also shows
that, when \eqref{eq:H1} fails, the multiplicity can only decrease, and computes the largest possible decrease.

Now let $R$ have characteristic $p>0$. For a power $q$ of $p$ and an ideal $J\subset R$ we write
$\bracket{J}{q}=(u^{q}\mid u\in J)$, and for a finite $R$-module $V$ such that $V/JV$ has finite length we write
\[
\HK_q(J,V):=\len_R\bigl(V/\bracket{J}{q}V\bigr),
\]
so that $\eHK(J,V)=\lim_{q\to\infty}\HK_q(J,V)/q^{\dim V}$ is the Hilbert--Kunz multiplicity of $V$ with respect to
$J$.

\begin{mainthm}\label{thm:B}
Let $(R,\mR)$ be a Noetherian local ring of characteristic $p>0$, let $I\subset R$ be an ideal, and let $M$ be a
finite $R$-module such that $a:=\dim\Mbar\ge1$. Assume that
\[
\dim \KH_1(I;M)<a .
\]
Let $J_0\subset R$ be an ideal such that $\Mbar/J_0\Mbar$ has finite length. Then there are a $T_0\in\NN$ and a
constant $C$ such that, for all minimal generators $(f_1,\dots,f_c)=I$, all
$\varepsilon_1,\dots,\varepsilon_c,\varepsilon_1',\dots,\varepsilon_c'\in\mR^{T_0}$, all proper ideals $J\supset J_0$
and all $q=p^{e}$:
\begin{romlist}
\item\label{thm:B:1} $\displaystyle\left|\,\frac{\HK_q\bigl(J,\Mp\bigr)}{q^{a}}-\eHK\bigl(J,\Mp\bigr)\right|\le\frac Cq$\,;
\item\label{thm:B:2} if $\varepsilon_i-\varepsilon_i'\in\mR^{T}$ for all $i$ and some $T\ge1$, then
$\displaystyle\bigl|\eHK\bigl(J,\Mp\bigr)-\eHK\bigl(J,\Mp[\varepsilon']\bigr)\bigr|\le\frac CT$\,.
\end{romlist}
\end{mainthm}

In particular, taking $\varepsilon_1'=\dots=\varepsilon_c'=0$ in \ref{thm:B:2},
\[
\bigl|\eHK\bigl(J,\Mp\bigr)-\eHK\bigl(J,\Mbar\bigr)\bigr|\le\frac CT\qquad\text{for all }T\ge T_0\text{ and all }\varepsilon_1,\dots,\varepsilon_c\in\mR^{T},
\]
and the rate $1/T$ cannot be improved (\cref{ex:sharp}). \Cref{thm:B} should be compared with
\cite[Theorem~4.2.14]{CS21}. There, for $M=R$, an $\mR$-primary ideal $J$ and any $\delta>0$, a $T$ is found such that
$|\eHK(J,\Rbar)-\eHK(J,\Rp)|<\delta$ for all $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$, under the additional
assumptions that $R$ is $F$-finite and that the completion of $R/I$ is equidimensional and generically reduced. None
of these assumptions is needed. For instance:

\begin{corollary}\label{cor:intro-domain}
Let $(R,\mR)$ be a local domain of characteristic $p>0$, let $f\in\mR$ be a nonzero element, and let $J$ be an
$\mR$-primary ideal. Then there are $T_0$ and $C$ such that
\[
\bigl|\eHK\bigl(J,R/(f+\varepsilon)\bigr)-\eHK\bigl(J,R/(f)\bigr)\bigr|\le C/T
\]
for all $T\ge T_0$ and all $\varepsilon\in\mR^{T}$.
\end{corollary}

Our third result does not assume \eqref{eq:H1}. To state it we need to keep track of the dimension: if $V$ is a
finite $R$-module with $\dim V\le a$ and $J$ is an ideal such that $V/JV$ has finite length, we write
\[
\eHKa(J,V)=\lim_{q\to\infty}\frac{\HK_q(J,V)}{q^{a}},
\]
which is $\eHK(J,V)$ if $\dim V=a$, and zero if $\dim V<a$. For a sequence $\ug=g_1,\dots,g_c$ of elements of $R$
put
\[
\chiHK(\ug;M,J)=\sum_{i=0}^{c}(-1)^{i}\,\eHKa\bigl(J,\KH_i(\ug;M)\bigr),
\]
where the $\KH_i(\ug;M)$ are the Koszul homology modules. We call this number the \emph{Hilbert--Kunz Euler
characteristic} of $\ug$ on $M$; it is defined for $\ug=\ufe$ as soon as the perturbation is small enough
(\cref{ss:chi}).

\begin{mainthm}\label{thm:C}
Let $(R,\mR)$ be a Noetherian local ring of characteristic $p>0$, let $I\subset R$ be an ideal with minimal
generators $f_1,\dots,f_c$, and let $M$ be a finite $R$-module such that $a:=\dim\Mbar\ge1$. Let $J_0\subset R$ be an
ideal such that $\Mbar/J_0\Mbar$ has finite length. Then there are a $T_0\in\NN$ and a constant $C$ such that
\[
\bigl|\chiHK(\ufe;M,J)-\chiHK(\ufe[\varepsilon'];M,J)\bigr|\le\frac CT
\]
for all proper ideals $J\supset J_0$ and all
$\varepsilon_1,\dots,\varepsilon_c,\varepsilon_1',\dots,\varepsilon_c'\in\mR^{T_0}$ with
$\varepsilon_i-\varepsilon_i'\in\mR^{T}$ for every $i$. Consequently, for every such $J$:
\begin{romlist}
\item\label{thm:C:1} for every $T\ge T_0$ and all $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$,
\[
\eHKa\bigl(J,\Mp\bigr)\ge\chiHK(\uf;M,J)-\frac CT ,
\]
and
\[
\bigl|\eHKa\bigl(J,\Mp\bigr)-\chiHK(\uf;M,J)\bigr|\le\frac CT
\]
if the sequence $f_1+\varepsilon_1,\dots,f_c+\varepsilon_c$ is filter-regular on $M$;
\item\label{thm:C:2} we have $\dim\KH_1(I;M)<a$ if and only if for every $\delta>0$ there is a $T\in\NN$ such that
\[
\bigl|\eHKa\bigl(J,\Mp\bigr)-\eHK\bigl(J,\Mbar\bigr)\bigr|<\delta\qquad\text{for all }\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}.
\]
\end{romlist}
\end{mainthm}

Filter-regular perturbations exist in every power of $\mR$ (\cref{lem:filter}). So \ref{thm:C:1} says that, up to an
error of at most $C/T$, the number $\chiHK(\uf;M,J)$ is the smallest Hilbert--Kunz multiplicity, computed in
dimension $a$, which occurs among the perturbations of $\Mbar$ of order $T$. By \ref{thm:C:2}, the condition on
$\KH_1(I;M)$ in \cref{thm:B} is necessary as well as sufficient, even for a single ideal such as $J=\mR$. The
difference between $\eHK(J,\Mbar)$ and $\chiHK(\uf;M,J)$ is computed in \cref{cor:single}; in \cref{ex:intro} it is
equal to one.

The proofs of \cref{thm:B,thm:C} rest on the technical results of \cite[Chapters~2 and~3]{CS21} about the
perturbations $\Mp$. After completing, we choose a regular local ring $A$ and a local map $A\to R$ such that $R/I$ is
a finite $A$-module (diagram $\cD$ of \cref{ss:diagram}). The results themselves do not require $A$ to be regular.

\begin{mainthm}\label{thm:D}
Suppose that $(R,\mR)$ and $(A,\mA)$ are complete Noetherian local rings, that $I\subset R$ is an ideal, and that
$R$, $A$ and $R/I$ are related as in diagram $\cD$. Let $M$ be a finite $R$-module.
\begin{romlist}
\item\label{thm:D:1} Let $T=T(\cD)$ be any element of $\NN$ such that $\mR^{T}\subset\mR(I+\mA R)$. Then, for any
$(f_1,\dots,f_c)=I$ and any $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$, the composition $A\to R\to\Rp$ is module
finite, and any elements $m_1,\dots,m_{\mu_A(\Mbar)}\in M$ whose images are minimal $A$-module generators of $\Mbar$
are mapped to an $A$-minimal generating set of $\Mp$.
\item\label{thm:D:2} Assume that $\depth_{\mA}(A)\ge1$, and that $d\,\KH_1(I;M)=0$ for some $d\in A$ which is a
non-zero divisor in $A$. Let $m_1,\dots,m_n\in M$ be any elements such that the image of
\[
N:=Am_1+\dots+Am_n
\]
is a free $A$-module of rank $n$ in $\Mbar$. Then there is a $T=T(\cD,M,N)$ such that for all
$\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$ and all minimal generators $(f_1,\dots,f_c)=I$, the image $\Np$ of $N$
in $\Mp$ is a free $A$-module of rank $n$.
\item\label{thm:D:3} Let $N\subset M$ be a finite $A$-submodule with image $\Nbar\subset\Mbar$, and let $\alpha\in A$
be such that $\alpha\Mbar\subset\Nbar$. Then, for any integer $H\ge1$, any $(f_1,\dots,f_c)=I$ and any
$\varepsilon_1,\dots,\varepsilon_c\in\mR(I+\mA^{H}R)$, there is an element $\alpha_{\ue}\in A$ such that
\[
\alpha_{\ue}\,\Mp\subset\Np\qquad\text{and}\qquad\alpha_{\ue}-\alpha^{\mu_A(\Mbar)}\in\mA^{H}.
\]
\end{romlist}
\end{mainthm}

The three parts of \cref{thm:D} are \cite[Lemma~2.2.6, Theorem~3.2.1 and Lemma~2.2.8]{CS21}; they are proved in
\cref{lem:finite}, \cref{thm:free} and \cref{lem:ann}.

The results above have the following applications, which are discussed in \cref{sec:applications}.
\begin{itemize}
\item \emph{Radical extensions} (\cref{cor:roots}). When \eqref{eq:H1} holds for $M=R$, the Hilbert--Kunz
multiplicity of $R/I$ is the limit of the Hilbert--Kunz multiplicities of the rings
$R[f_1^{1/n_1},\dots,f_c^{1/n_c}]$ as $n_1,\dots,n_c\to\infty$, with an error of at most $C/\min_i n_i$. This
improves \cite[Theorem~4.2.15]{CS21}.
\item \emph{$F$-signature and $F$-rational signature} (\cref{thm:sig,cor:Fsig}). If $R/I$ is Cohen--Macaulay and
\eqref{eq:H1} holds, then the $F$-rational signature of Hochster and Yao and the relative $F$-rational signature of
Smirnov and Tucker of the rings $R/\fe$ satisfy the same estimates as in \cref{thm:B}. If $R/I$ is Gorenstein and
$R$ is $F$-finite, the same is true for the $F$-signature.
\item \emph{$s$-multiplicity} (\cref{thm:taylor}). When \eqref{eq:H1} holds, the $s$-multiplicities of Taylor
\cite{Tay18} of the perturbations $\Mp$ converge to those of $\Mbar$, uniformly in $s$. This answers
\cite[Section~5.2, Question~2.6]{CS21}.
\end{itemize}

\subsection{Relation to the thesis and to other work}\label{ss:relation}

The setup of this paper is the one of \cite[Chapters~2 and~3]{CS21}, and \cref{sec:perturbations,sec:tools} follow
these chapters closely: a ring $A$ over which $R/I$ is finite is used to compare the perturbations $\Mp$ with each
other as $A$-modules, and an element $d$ of $A$ which annihilates $\KH_1(I;M)$ controls the comparison. The main
technical result, \cref{thm:D}\ref{thm:D:2}, is proved as in \cite{CS21}, with a version of the Artin--Rees lemma
which is uniform in the perturbation (\cref{lem:AR,lem:main}).

For the Hilbert--Samuel multiplicity, the proof in \cite{CS21} compared the ranks of $\Mbar$ and $\Mp$ over $A$. In
\cref{sec:HS} we use instead Serre's formula for the Euler characteristic of a Koszul complex, which gives the
converse at the same time. \Cref{thm:A} concerns a single coefficient of the Hilbert polynomial. If $I$ is generated
by a filter-regular sequence, the whole Hilbert function is preserved by \cite{MQS20}; condition \eqref{eq:H1} is
weaker (\cref{ex:H1}\ref{ex:H1:d}).

For the Hilbert--Kunz multiplicity, the argument of \cite{CS21} followed \cite{PS20}, which in turn uses the
discriminant technique of \cite{HH90}. This requires a ring $A$ as in diagram $\cD$ over which $R/I$ is generically \'etale,
and it is the reason for the assumptions of equidimensionality, generic reducedness and $F$-finiteness in
\cite[Theorem~4.2.14]{CS21}; whether they can be dropped was asked in \cite[Section~5.2, Question~2.2]{CS21}. The proof given
here avoids the discriminant. After raising to a fixed power of $p$, the action of $R$ on $\Mbar$ can be expressed
through a single element $z\in R$ (\cref{lem:coord}), and the Hilbert--Kunz functions of the perturbations are then
compared with those of the hypersurfaces defined by the characteristic polynomial of $z$, for which all estimates are
explicit. For \cref{thm:C} the same idea is applied over the power series ring $S=A[[Y_1,\dots,Y_c]]$, where the
variable $Y_i$ acts on $M$ as multiplication by $f_i+\varepsilon_i$.

De Stefani and Smirnov \cite{DSS24} proved, among other things, that $F$-rationality is $\fkm$-adically stable for
quotients by a nonzerodivisor; \cref{ss:signature} contains a quantitative statement of this kind. For the related
question of how multiplicities vary in families, see \cite{Smi20}.

\subsection{Outline}\label{ss:outline}

\Cref{sec:perturbations} introduces the notation, diagram $\cD$ and the condition on $\KH_1(I;M)$. \Cref{sec:tools}
contains the technical tools; together these two sections prove \cref{thm:D}. \Cref{sec:HS} treats the Hilbert--Samuel multiplicity and
proves \cref{thm:A}; it is independent of \cref{sec:tools}. \Cref{thm:B} is proved in \cref{sec:HK} and \cref{thm:C}
in \cref{sec:chi}. The applications are in \cref{sec:applications}, and \cref{sec:examples} contains examples and
some questions.

\subsection{Use of artificial intelligence}\label{ss:AI}

This paper is an updated form of the author's 2021 thesis \cite{CS21} (see also the preprint \cite{CS20}). Its
exposition is based on that of the thesis, and large parts of the text are taken from it; in particular,
\cref{sec:perturbations,sec:tools} follow \cite[Chapters~2 and~3]{CS21} closely. The drafting was done with the help
of Claude Fable, with additional revision by the author. Artificial intelligence was also involved in checking the
arguments, and it contributed to many of the results which improve on those of \cite{CS21}. The improved
Hilbert--Kunz continuity results, \cref{thm:B} (\cref{thm:HK}) and \cref{thm:C} (\cref{thm:chi}), are the result of AI
collaboration. So are the converse results, which say that the stability of the multiplicities under small
perturbations implies condition \eqref{eq:H1}; these are the implication
\ref{thm:A:2}$\Rightarrow$\ref{thm:A:1} of \cref{thm:A}, which rests on \cref{thm:HSformula}, and
\cref{thm:C}\ref{thm:C:2} (\cref{cor:single}). The lengths listed in \cref{tab:sharp,tab:Aj} were confirmed by
machine computation.

%% file: 02-perturbations.tex
\section{\texorpdfstring{$\fkm$}{m}-adic perturbations}\label{sec:perturbations}

\subsection{Notation}\label{ss:notation}

Throughout, $(R,\mR)$ is a Noetherian local ring. All modules are finitely generated, and we use the word
\emph{finite} for finitely generated modules and for module finite ring maps. We write $\len_R(V)$ for the length
and $\mu_R(V)$ for the minimal number of generators of an $R$-module $V$. The dimension of the zero module is
$-\infty$. For an ideal $I\subset R$,
\[
\minh(R/I):=\{\fkp\in\Spec(R)\mid\fkp\supset I\text{ and }\dim R/\fkp=\dim R/I\}.
\]

\begin{definition}\label{def:perturbation}
An \emph{$\mR$-adic perturbation of $I\subset R$, of order $T$}, is an ideal
$(f_1+\varepsilon_1,\dots,f_c+\varepsilon_c)=\fe\subset R$, where $(f_1,\dots,f_c)=I$ are minimal generators and
$\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$.
\end{definition}

A perturbation is \emph{small} if its order, $T$, is large. As in the introduction, $\Mbar=M/IM$ and $\Mp=M/\fe M$ for
an $R$-module $M$; in particular $\Rbar=R/I$ and $\Rp=R/\fe$. When a second perturbation $(\ufe[\varepsilon'])$ is
involved we write $\Mp[\varepsilon']$ and $\Rp[\varepsilon']$ in the same way.

The Artin--Rees lemma makes several appearances. If $J\subset R$ is an ideal and $M'\subset M$ are finite
$R$-modules, then $\AR_R(J\mid M'\subset M)$ denotes the corresponding Artin--Rees number: it is the smallest integer
$t\ge0$ such that
\[
J^{n+t}M\cap M'=J^{n}\bigl(J^{t}M\cap M'\bigr)\subset J^{n}M'\qquad\text{for all }n\ge0 .
\]

For elements $\ug=g_1,\dots,g_m$ of $R$ and an $R$-module $M$,
\[
\KK(g_1,\dots,g_m;M)=\KK\bigl(\ug;M\bigr)
\]
is the corresponding Koszul complex on $M$, and $\KH_i(\ug;M)$ is its homology. The differentials of $\KK(\ug;M)$ are
denoted by $\partial^{M}_{i,(\ug)}$. If $J\subset R$ is an ideal, the Koszul complex of $J$ with coefficients in $M$ is $\KK(J;M):=\KK(\ug;M)$, where
$(\ug)=J$ are minimal generators; recall that, since we are working in a local ring, this complex and its homology
$\KH_i(J;M)$ are well defined up to isomorphism (see, e.g., the discussion on \cite[p.~52]{BH98}). We will use the following standard facts: $\KH_i(\ug;M)$ is annihilated by $(\ug)+\Ann_R(M)$;
Koszul homology commutes with flat base change, in particular with localization and completion; and if $M\ne0$ and
$\ug\subset\mR$, then $\KH_1(\ug;M)=0$ if and only if $\ug$ is an $M$-regular sequence
\cite[Corollary~1.6.19]{BH98}.

\subsubsection*{Multiplicities} Let $V$ be a finite $R$-module and let $J\subset R$ be an ideal such that
$V/JV$ has finite length. For an integer $a\ge\dim V$ we put
\[
\ea(J,V):=\lim_{n\to\infty}\frac{a!}{n^{a}}\,\len_R\!\left(\frac{V}{J^{n}V}\right),
\]
so that $\ea(J,V)$ is the Hilbert--Samuel multiplicity $e(J,V)$ if $\dim V=a$, and $\ea(J,V)=0$ if $\dim V<a$. When
$R$ has characteristic $p>0$ and $q=p^{e}$, we write $\bracket{J}{q}=(u^{q}\mid u\in J)$ for the Frobenius powers of
$J$, and
\[
\HK_q(J,V):=\len_R\!\left(\frac{V}{\bracket{J}{q}V}\right).
\]
So $q\mapsto\HK_q(J,V)$ is the Hilbert--Kunz function of $V$ with respect to $J$; we use the same notation over any
Noetherian ring of characteristic $p$. We put
\[
\eHKa(J,V):=\lim_{q\to\infty}\frac{\HK_q(J,V)}{q^{a}}.
\]
This limit exists by \cite{Mon83}; it is the Hilbert--Kunz multiplicity $\eHK(J,V)$ if $\dim V=a$, and zero if
$\dim V<a$. We write $e(V)=e(\mR,V)$ and $\eHK(V)=\eHK(\mR,V)$. Both $\ea(J,-)$ and $\eHKa(J,-)$ are additive on short
exact sequences of modules of dimension at most $a$, and they satisfy the associativity formulas
\begin{equation}\label{eq:assoc}
\ea(J,V)=\sum_{\fkp}\len_{R_\fkp}(V_\fkp)\,e(J,R/\fkp),\qquad
\eHKa(J,V)=\sum_{\fkp}\len_{R_\fkp}(V_\fkp)\,\eHK(J,R/\fkp),
\end{equation}
where the sums are over the primes $\fkp\in\Supp(V)$ with $\dim R/\fkp=a$; see \cite[Theorem~14.7]{Mat89} and
\cite{Mon83,Hun13}. Since $\bracket{J}{q}\subset J^{q}$, we have $\eHK(J,R/\fkp)\ge e(J,R/\fkp)/a!>0$ for each of
these primes. For details about Hilbert--Samuel multiplicity we refer to \cite{HS06} and \cite[Chapter~4]{BH98}, and
for Hilbert--Kunz multiplicity to \cite{PT18} and \cite{Hun13}.

\subsection{Perturbations, first results and diagram \texorpdfstring{$\cD$}{D}}\label{ss:diagram}

Our treatment begins with a fundamental lemma from \cite{ST96}.

\begin{lemma}\label{lem:nak}
Suppose that $I$ and $J$ are ideals in a Noetherian local ring $(R,\mR)$. Then, for any
$\varepsilon_1,\dots,\varepsilon_c\in\mR(I+J)$ and any generators $(f_1,\dots,f_c)=I$, there is an equality
\[
I+J=\fe+J .
\]
\end{lemma}

\begin{proof}
Notice that
\[
I+J\subset\fe+J+\mR(I+J)\subset I+J+\mR(I+J)=I+J ,
\]
and now the result follows from Nakayama's lemma.
\end{proof}

\begin{corollary}\label{cor:primary}
Suppose that $M$ is a finite $R$-module and $I\subset R$ is an ideal such that $\Mbar$ has finite length. Let
$T\in\NN$ be such that $\mR^{T}\subset\mR\,(I+\Ann_R(M))$. Then, for any $(f_1,\dots,f_c)=I$ and all
$\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$, there is an equality $\Mp=\Mbar$.
\end{corollary}

\begin{proof}
Apply \cref{lem:nak} with $J=\Ann_R(M)$; then $\fe M=IM$.
\end{proof}

Perturbing ideals $I$ for which $\Mbar$ has positive dimension can be considerably more complicated, as the example
in the introduction shows. We first record that the set of perturbations of a given order does not depend on the
choice of the minimal generators of $I$.

\begin{lemma}\label{lem:mingens}
Let $I\subset R$ be an ideal.
\begin{romlist}
\item\label{lem:mingens:a} Let $(f_1,\dots,f_c)=I$ and $(f_1',\dots,f_c')=I$ be generators such that
$\uf'=\uf\,G$ for an invertible $c\times c$ matrix $G$ over $R$, where we think of $\uf$ and $\uf'$ as row vectors;
for example, any two sets of minimal generators of $I$. Then, for every $T\ge1$, every ideal
$(\underline{f'+\varepsilon'})$ with $\varepsilon_1',\dots,\varepsilon_c'\in\mR^{T}$ is of the form $\fe$ for some
$\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$.
\item\label{lem:mingens:b} Let $c=\mu_R(I)$. There is a $T\in\NN$ such that for all minimal generators
$(f_1,\dots,f_c)=I$ and all $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$, the elements
$f_1+\varepsilon_1,\dots,f_c+\varepsilon_c$ are minimal generators of the ideal $\fe$.
\end{romlist}
\end{lemma}

\begin{proof}
\ref{lem:mingens:a} We have $\underline{f'+\varepsilon'}=(\uf+\underline{\varepsilon'}\,G^{-1})\,G$, so
$(\underline{f'+\varepsilon'})=\fe$, where $(\varepsilon_1,\dots,\varepsilon_c)=(\varepsilon_1',\dots,\varepsilon_c')\,G^{-1}$
has entries in $\mR^{T}$. Two sets of minimal generators of $I$ are related by an invertible matrix because $R$ is
local.

\ref{lem:mingens:b} By the Artin--Rees lemma there is a $T$ with $I\cap\mR^{T}\subset\mR I$. If
$f_1+\varepsilon_1,\dots,f_c+\varepsilon_c$ are not minimal generators of $\fe$, there are $r_1,\dots,r_c\in R$, not
all in $\mR$, with $\sum_ir_i(f_i+\varepsilon_i)=0$. Then $\sum_ir_if_i=-\sum_ir_i\varepsilon_i\in I\cap\mR^{T}\subset\mR I$,
which is impossible because $f_1,\dots,f_c$ are minimal generators.
\end{proof}

Because of \cref{lem:mingens}\ref{lem:mingens:a}, a statement about \emph{all minimal generators
$(f_1,\dots,f_c)=I$ and all $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$}, which only involves the ideals $\fe$, holds
as soon as it holds for one fixed choice of minimal generators. Because of \ref{lem:mingens:b}, for small
perturbations $\KH_i(\fe;M)=\KH_i(\ufe;M)$.

The next lemma, which is also from \cite{ST96}, says that the Hilbert function can only decrease under small
perturbations.

\begin{lemma}[{\cite[Lemma~3]{ST96}}]\label{lem:ST}
Let $M$ be a finite $R$-module, let $(f_1,\dots,f_c)=I$, and let $J$ be an $\mR$-primary ideal. Then there is a
$T\in\NN$ such that, for all $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$ and all $n\ge0$,
\[
\len_R\!\left(\frac{\Mp}{J^{n}\Mp}\right)\le\len_R\!\left(\frac{\Mbar}{J^{n}\Mbar}\right).
\]
In particular, $\dim\Mp\le\dim\Mbar$, and $\ea(J,\Mp)\le e(J,\Mbar)$ for $a=\dim\Mbar$.
\end{lemma}

\begin{proof}
For a submodule $L\subset M$ let $\init(L)\subset\gr_J(M)$ be the submodule of initial forms of elements of $L$
with respect to the $J$-adic filtration of $M$, so that $\gr_J(M/L)=\gr_J(M)/\init(L)$. The graded module
$\init(IM)$ is generated by the initial forms of finitely many elements $w_1,\dots,w_m\in IM$. Write
$w_l=\sum_if_iv_{il}$ with $v_{il}\in M$, and choose $k$ such that $w_l\notin J^{k}M$ for all $l$. If
$\varepsilon_1,\dots,\varepsilon_c\in J^{k}$, then $w_l':=\sum_i(f_i+\varepsilon_i)v_{il}\in\fe M$ has the same
initial form as $w_l$. Hence $\init(IM)\subset\init(\fe M)$, and $\gr_J(\Mp)$ is a quotient of $\gr_J(\Mbar)$. Now
take $T$ with $\mR^{T}\subset J^{k}$.
\end{proof}

To say more we need some additional structure to work with.

\begin{diagramD}
Suppose that $(R,\mR)$ and $(A,\mA)$ are Noetherian local rings, that $I\subset R$ is an ideal, and that there is a
commuting diagram of local rings and local ring maps of the following form,
\[
\cD:\qquad
\begin{tikzcd}[row sep=2.2em,column sep=3.2em]
 & R \arrow[d,two heads]\\
A \arrow[ur] \arrow[r,"\text{finite}"'] & R/I
\end{tikzcd}
\]
where the map $A\to R/I$ is module finite. When we speak of rings $R$, $A$ and $R/I$ being `related as in diagram
$\cD$,' we are referring to this diagram.
\end{diagramD}

This configuration serves two functions. We show in \cref{lem:param} that the setup of diagram $\cD$ gives us a way to
parameterize the $\mR$-adic perturbations of $I$ in $R$ using $\mA$-primary ideals from $A$. The diagram's other
function is that it provides a useful way to re-frame our problem: the quotient $\Mbar$ and its perturbations $\Mp$
are all naturally modules over $A$, and this gives us another way to understand their relationship. Diagram $\cD$
is already present in the arguments of \cite{PS20}, and it also appears in equimultiplicity theory (see
\cite{Lip82,Smi19}). When $R$ is equal characteristic, the Cohen structure theorem produces, for every choice of
coefficient field and system of parameters on $R/I$, a diagram of this form, with $A$ a power series ring.

\begin{construction}\label{con:cohen}
Suppose that $I$ is an ideal in an equal characteristic complete Noetherian local ring $(R,\mR,\kappa)$. Fix a
coefficient field $\kappa\hookrightarrow R$. Given elements $x_1,\dots,x_a\in\mR$ whose images form a full system of
parameters of $R/I$, the $\kappa$-algebra map $\kappa[[X_1,\dots,X_a]]\to R$ with $X_i\mapsto x_i$ is injective, and
$R/I$ is module finite over its image,
\[
A:=\kappa[[x_1,\dots,x_a]]\subset R .
\]
This produces a diagram of the form $\cD$ in which $A$ is a complete regular local ring with the same residue field
as $R$, and $A\to R/I$ is injective (see \cite[Section~29]{Mat89}).
\end{construction}

In mixed characteristic there is an analogous construction under additional assumptions, for example if the residue
characteristic is a parameter on $R/I$; see \cite[Remark~4.0.1]{CS21}. We will only use \cref{con:cohen} in positive
characteristic. When we work with a module $M$ we will usually first replace $R$ by $R/\Ann_R(M)$. This changes
neither the modules $\Mp$ nor the Koszul homology of $M$, and it has the effect that $\dim R/I=\dim\Mbar$.

The following lemma shows that, in our setup, the $\mA$-primary ideals in $A$ can be used to parameterize
$\mR$-adic perturbations in $R$.

\begin{lemma}\label{lem:param}
Suppose $(R,\mR)$ and $(A,\mA)$ are Noetherian local rings, that $I\subset R$ is an ideal, and that $A$, $R$ and
$\Rbar=R/I$ are related as in diagram $\cD$. Let $J\subset A$ be an $\mA$-primary ideal. Then
\begin{romlist}
\item\label{lem:param:a} $I+JR\subset R$ is $\mR$-primary;
\item\label{lem:param:b} given any generators $(f_1,\dots,f_c)=I$ and any
$\varepsilon_1,\dots,\varepsilon_c\in\mR(I+JR)$, there are generators $(f_1',\dots,f_c')=I$ and
$\varepsilon_1',\dots,\varepsilon_c'\in JR$ such that
\[
(f_1+\varepsilon_1,\dots,f_c+\varepsilon_c)=(f_1'+\varepsilon_1',\dots,f_c'+\varepsilon_c') .
\]
Moreover $\uf'=\uf\,G$ for an invertible $c\times c$ matrix $G$ over $R$; in particular, if the $f_i$ are minimal
generators of $I$, then so are the $f_i'$.
\end{romlist}
\end{lemma}

\begin{proof}
For \ref{lem:param:a}, simply note that $A\to\Rbar$ is module finite, and
\[
\frac{R}{I+JR}\cong\frac{\Rbar}{J\Rbar},
\]
which has finite length.

To establish \ref{lem:param:b}, observe that $\varepsilon_i\in\mR(I+JR)\subset\mR I+JR$, and thus we may write
$\varepsilon_i=h_i+\varepsilon_i'$ with $h_i\in\mR I$ and $\varepsilon_i'\in JR$ for each $i$. Put $f_i'=f_i+h_i$.
Writing $h_i=\sum_jf_jv_{ji}$ with $v_{ji}\in\mR$ we get $\uf'=\uf\,G$ for the matrix $G=1+(v_{ji})$, which is
invertible because $R$ is local. So the $f_i'$ generate $I$, and the desired equality $\fe=(\underline{f'+\varepsilon'})$
holds by construction.
\end{proof}

\begin{lemma}\label{lem:finite}
Suppose that $(R,\mR)$ and $(A,\mA)$ are complete Noetherian local rings, that $I\subset R$ is an ideal, and that
$R$, $A$ and $R/I$ are related as in diagram $\cD$. Put
\[
\fkl:=I+\mA R ,
\]
which is an $\mR$-primary ideal, and let $s_0\ge1$ be an integer with $\mR^{s_0}\subset\fkl$. Let $T=T(\cD)$ be any
element of $\NN$ such that $\mR^{T}\subset\mR\,\fkl$; for example $T=s_0+1$. Then, for any $(f_1,\dots,f_c)=I$ and any
$\varepsilon_1,\dots,\varepsilon_c\in\mR\,\fkl$, and in particular for any
$\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$:
\begin{romlist}
\item\label{lem:finite:a} $\fe+\mA R=\fkl$, and $\mR^{s_0t}\,\Mp\subset\mA^{t}\,\Mp$ for every finite $R$-module $M$
and all $t\ge1$;
\item\label{lem:finite:b} the composition $A\to R\to\Rp$ is module finite;
\item\label{lem:finite:c} if $M$ is a finite $R$-module, any collection of elements $m_1,\dots,m_{\mu_A(\Mbar)}\in M$
whose images are minimal $A$-module generators of $\Mbar$ is mapped to a minimal generating set of $\Mp$ as an
$A$-module.
\end{romlist}
\end{lemma}

\begin{proof}
The equality in \ref{lem:finite:a} is \cref{lem:nak}, applied with $J=\mA R$. It follows that
$\mR^{s_0}\Mp\subset\fkl\,\Mp=\mA\Mp$, which gives the inclusions in \ref{lem:finite:a}. Statement \ref{lem:finite:b}
follows from \ref{lem:finite:c}, so it suffices to prove \ref{lem:finite:c}. For any finite $R$-module $M$ we have
an isomorphism of $A$-modules
\[
\Mbar\otimes_AA/\mA\cong\frac{M}{(I+\mA R)M}=\frac{M}{(\fe+\mA R)M}\cong\Mp\otimes_AA/\mA .
\]
Further, each $\Mp$ is separated in the $\mA$-adic topology,
\[
\bigcap_{k\ge1}\mA^{k}\,\Mp\subset\bigcap_{k\ge1}\mR^{k}\,\Mp=0 .
\]
Applying \cite[Theorem~8.4]{Mat89}, we see that if $m_1,\dots,m_{\mu_A(\Mbar)}\in M$ are any elements mapping to a
basis in each of the modules $\Mp\otimes_AA/\mA\cong\Mbar\otimes_AA/\mA$, their images will be generators in every
$\Mp$. They are minimal generators by Nakayama's lemma.
\end{proof}

\Cref{lem:finite} says that the same elements $m_1,\dots,m_{\mu_A(\Mbar)}\in M$ are simultaneous minimal $A$-module
generators for all sufficiently close perturbations of $\Mbar$. In other words, as $A$-modules, these close
perturbations $\Mp$ are all quotients of the same finite $A$-submodule of $M$,
\[
N:=Am_1+\dots+Am_{\mu_A(\Mbar)}\subset M .
\]
Motivated by this observation, we will investigate how the images of a given finite $A$-submodule $N\subset M$ in
these quotients $\Mp$ are related to one another. Of particular interest for the applications is the case when
$N\subset M$ maps to a free $A$-submodule in $\Mbar$ (see \cref{thm:free}). The following result and its corollary
are used later, and serve to illustrate these ideas.

\begin{lemma}\label{lem:ann}
Assume the setup of \cref{lem:finite}, and that $M$ is a finite $R$-module. Let $N\subset M$ be a finite
$A$-submodule of $M$, and write $\Nbar\subset\Mbar$ for the image of $N$ under the map $M\to\Mbar$. Suppose that
\[
\alpha\in\Ann_A\bigl(\Mbar/\Nbar\bigr),\qquad\text{i.e.}\qquad\alpha\Mbar\subset\Nbar .
\]
Then, for any integer $H\ge1$, any $\varepsilon_1,\dots,\varepsilon_c\in\mR\bigl(I+\mA^{H}R\bigr)$, and any
$(f_1,\dots,f_c)=(\uf)=I$,
\[
\alpha^{\mu_A(\Mbar)}\in\Ann_A\bigl(\Mp/\Np\bigr)+\mA^{H},
\]
where $\Np\subset\Mp$ is the image of $N$ in $\Mp$. In other words, there is an element $\alpha_{\ue}\in A$ such that
\[
\alpha_{\ue}\,\Mp\subset\Np\qquad\text{and}\qquad\alpha_{\ue}-\alpha^{\mu_A(\Mbar)}\in\mA^{H}.
\]
\end{lemma}

\begin{proof}
Recall that, for any such $\varepsilon$'s and generators $(f_1,\dots,f_c)=I$, we have, by \cref{lem:nak},
$I+\mA^{H}R=\fe+\mA^{H}R$, and, in particular, $I\subset\fe+\mA^{H}R$. Now, $\alpha\Mbar\subset\Nbar$ means that
$\alpha M\subset IM+N$, and therefore
\begin{align*}
\alpha\left(\frac{M}{\fe M+N}\right)\subset\frac{IM+N+\fe M}{\fe M+N}
&\subset\frac{\fe M+\mA^{H}M+N}{\fe M+N}\\
&=\mA^{H}\left(\frac{M}{\fe M+N}\right).
\end{align*}
In other words, multiplication by $\alpha$ satisfies
\[
\alpha\bigl(\Mp/\Np\bigr)\subset\mA^{H}\bigl(\Mp/\Np\bigr).
\]
Now, according to \cref{lem:finite}, which applies because $\mR(I+\mA^{H}R)\subset\mR(I+\mA R)$, each $\Mp$ can be
generated by the images of the same $\mu_A(\Mbar)$ elements as an $A$-module, and so the same is true of the quotients $\Mp/\Np$. Therefore, for any fixed $\fe$, we may apply the
`determinant trick' (see \cite{HS06}), to conclude that there are $h_1,h_2,\dots,h_{\mu_A(\Mbar)}\in A$, with
$h_i\in\mA^{iH}$, such that multiplication by the element
\[
\alpha_{\ue}:=\alpha^{\mu_A(\Mbar)}+h_1\alpha^{\mu_A(\Mbar)-1}+\dots+h_{\mu_A(\Mbar)-1}\alpha+h_{\mu_A(\Mbar)}\in A
\]
annihilates $\Mp/\Np$. This shows that $\alpha^{\mu_A(\Mbar)}$ differs from an element which annihilates $\Mp/\Np$
by something in $\mA^{H}$, and the demonstration is complete.
\end{proof}

\begin{corollary}\label{cor:rankineq}
Suppose $(R,\mR)$ and $(A,\mA)$ are complete Noetherian local rings, that $A$ is a domain, $I\subset R$ is an ideal,
$M$ is a finite $R$-module, and $A$, $R$ and $\Rbar$ are related via diagram $\cD$. Then there is a $T=T(\cD,M)$ such
that for all $(f_1,\dots,f_c)=I$ and all $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$,
\[
\rank_A\bigl(\Mp\bigr)\le\rank_A\bigl(\Mbar\bigr).
\]
\end{corollary}

\begin{proof}
Let $m_1,\dots,m_n\in M$ be elements whose images in $\Mbar$ generate a free $A$-submodule of maximal rank, so that
$n=\rank_A(\Mbar)$, and consider the finite $A$-submodule of $M$ spanned by these elements,
$N:=Am_1+\dots+Am_n\subset M$. Now $\Nbar\subset\Mbar$ is a free $A$-submodule of maximal rank, so there is a nonzero
$\alpha\in A$ such that $\alpha\Mbar\subset\Nbar$. Let $Q$ be any integer $\ge1$ such that
$\alpha^{\mu_A(\Mbar)}\notin\mA^{Q}$. By \cref{lem:param} the ideal $I+\mA^{Q}R$ is $\mR$-primary, so there is a
$T=T(\cD,M)$ such that $\mR^{T}\subset\mR(I+\mA^{Q}R)$. For $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$,
\cref{lem:ann} gives an element $\alpha_{\ue}$ of $\Ann_A(\Mp/\Np)$ with
$\alpha_{\ue}-\alpha^{\mu_A(\Mbar)}\in\mA^{Q}$; in particular
$\alpha_{\ue}\ne0$. Hence the image $\Np$ of $N$ in $\Mp$ is an $A$-submodule of maximal rank, and it is generated by
$n$ elements.
\end{proof}

The inequality in \cref{cor:rankineq} is not new. For example, it can be derived from \cref{lem:ST}.

\subsection{Technical conditions}\label{ss:H1}

With some additional assumptions, we will show, in \cref{sec:tools}, that the inequality in \cref{cor:rankineq} is
an equality when the perturbations are small enough. Not every ideal behaves well when its minimal generators are
perturbed, so we need our data to satisfy some technical conditions.

\begin{definition}\label{def:star}
Suppose that $(R,\mR)$ and $(A,\mA)$ are Noetherian local rings, $I\subset R$ is an ideal, and $\cD$ is our standard
commuting diagram of local ring maps. Given the information of a finite $R$-module $M$, together with a nonzero
finite $A$-submodule $N\subset M$, we say that a nonzero element $d\in A$ satisfies \emph{condition $(\ast)$ for
$(\cD,N\subset M)$}, if
\[
(\ast)\text{ for }(\cD,N\subset M):\qquad d\text{ is a non-zero divisor on }N\text{ and }d\,\KH_1(I;M)=0 .
\]
\end{definition}

When condition $(\ast)$ is satisfied we show, in \cref{ss:lemmas}, that a weakened form of the Artin--Rees lemma
applies uniformly across all sufficiently close perturbations (see \cref{lem:AR}). This is a key ingredient in the
proof of \cref{lem:main}, which is a general technical tool for relating the $A$-module properties of the $\Mp$.

Note that when $I\subset R$ is generated by an $M$-regular sequence the condition is automatic: $\KH_1(I;M)=0$ and
therefore $1\in A$ satisfies condition $(\ast)$ for $(\cD,N\subset M)$. The formulation of \cref{def:star}, as well
as the main results in \cref{ss:lemmas}, are intended to be very general. In this paper we fit our data into the
setting of diagram $\cD$ through \cref{con:cohen}, so we are especially concerned with the case where $A$ is a
regular local ring, and we are most interested in the case when $N\subset M$ is a free $A$-submodule of $M$. In
these circumstances, any nonzero $d\in A$ such that $d\,\KH_1(I;M)=0$ will satisfy $(\ast)$. The existence of such an
element is a condition on the dimension of $\KH_1(I;M)$.

\begin{proposition}\label{prop:H1}
Suppose $(R,\mR)$ is a Noetherian local ring, $I\subset R$ is an ideal, and $M$ is a finite $R$-module. Put
$a=\dim\Mbar$. Then the following are equivalent:
\begin{romlist}
\item\label{prop:H1:a} $\dim\KH_1(I;M)<a$;
\item\label{prop:H1:b} for any minimal generators $(f_1,\dots,f_c)=I$, the sequence $f_1/1,\dots,f_c/1$ is
$M_\fkp$-regular for every $\fkp\in\Supp(\Mbar)$ with $\dim R/\fkp=a$;
\item\label{prop:H1:c} there are minimal generators $(f_1,\dots,f_c)=I$ such that $f_1/1,\dots,f_c/1$ is an
$M_\fkp$-regular sequence for every $\fkp\in\Supp(\Mbar)$ with $\dim R/\fkp=a$.
\end{romlist}
Suppose, in addition, that $R$, $R/I$ and a local domain $(A,\mA)$ are related as in diagram $\cD$, and that
$\dim A=a$. Then these conditions are also equivalent to:
\begin{romlist}[resume]
\item\label{prop:H1:d} there is a nonzero element $d\in A$ such that $d\,\KH_1(I;M)=0$.
\end{romlist}
\end{proposition}

\begin{proof}
The module $\KH_1(I;M)$ is annihilated by $I+\Ann_R(M)$, so its support is contained in $\Supp(\Mbar)$. Hence
\ref{prop:H1:a} holds if and only if $\KH_1(I;M)_\fkp=0$ for every $\fkp\in\Supp(\Mbar)$ with $\dim R/\fkp=a$. For
such a prime and any minimal generators $(f_1,\dots,f_c)=I$ we have
$\KH_1(I;M)_\fkp\cong\KH_1(f_1/1,\dots,f_c/1;M_\fkp)$, and $M_\fkp\neq0$; by \cite[Corollary~1.6.19]{BH98} this module
is zero if and only if $f_1/1,\dots,f_c/1$ is $M_\fkp$-regular. This proves the equivalence of the first three
conditions.

In the situation of diagram $\cD$, the module $\KH_1(I;M)$ is a finite module over $R/I$, and hence over $A$, and
its dimension as an $A$-module is the same as its dimension as an $R$-module. A finite module over the domain $A$
has dimension less than $\dim A$ if and only if it is annihilated by a nonzero element of $A$.
\end{proof}

When $A$ is not a domain, the same argument shows that if $\dim\KH_1(I;M)<\dim A$, then there is an element $d\in A$
with $\dim A/dA=\dim A-1$ and $d\,\KH_1(I;M)=0$ \cite[Lemma~2.3.4]{CS21}; such an element is a non-zero divisor on $A$
if, for example, $A$ is Cohen--Macaulay.

A quick word of caution: this condition on the dimension of $\KH_1$ is somewhat subtle. The common source of confusion
is that $\KH_1(I;M)$ is computed using minimal generators of $I$ in $R$; after localizing at a prime $\fkp$ these
elements may no longer be minimal generators of $IR_\fkp$, and in this case $\KH_1(I;M)_\fkp\ne\KH_1(IR_\fkp;M_\fkp)$.
Statements \ref{prop:H1:b} and \ref{prop:H1:c} say that the minimal generators of $I$ `generically form a regular
sequence on $M$.' This is not the same thing as $I$ being `generically generated by an $M$-regular sequence.' For
example, every prime ideal $\fkp$ in a regular local ring $S$ is generically generated by a regular sequence, since
$S_\fkp$ is regular; but minimal generators of $\fkp$ form a regular sequence on $S_\fkp$ only when $\fkp$ is
generated by part of a system of parameters of $S$, and in this case they are already a regular sequence on $S$.

The condition puts strong constraints on the ideal $I$. For example, it forces the height of $I$ to be as large as
possible (compare \cite[Proposition~2.3.2]{CS21}):

\begin{proposition}\label{prop:height}
Suppose that $\dim\KH_1(I;M)<\dim\Mbar$, and let $c=\mu_R(I)$. Then $\dim M=\dim\Mbar+c$.
\end{proposition}

\begin{proof}
Let $a=\dim\Mbar$ and choose $\fkp\in\Supp(\Mbar)$ with $\dim R/\fkp=a$. By \cref{prop:H1}, minimal generators of
$I$ form an $M_\fkp$-regular sequence of length $c$, so $\dim M_\fkp\ge c$ and
$\dim M\ge\dim M_\fkp+\dim R/\fkp\ge c+a$. The inequality $\dim M\le\dim M/IM+c$ always holds.
\end{proof}

Recall that a sequence $g_1,\dots,g_c\in\mR$ is \emph{filter-regular on $M$} if, for each $i$, the element $g_i$ is
not in any prime $\fkp\ne\mR$ which is associated to $M/(g_1,\dots,g_{i-1})M$. In this case $g_1/1,\dots,g_c/1$ is
a regular sequence on $M_\fkp$ for every prime $\fkp\neq\mR$ in the support of $M/(\ug)M$, and therefore the
modules $\KH_i(\ug;M)$, $i\ge1$, have finite length. See \cite{MQS20} for details about filter-regular sequences.

\begin{example}\label{ex:H1}
\begin{alphlist}
\item\label{ex:H1:a} If $I$ is generated by an $M$-regular sequence, then $\KH_1(I;M)=0$ and the condition
$\dim\KH_1(I;M)<\dim\Mbar$ holds.
\item\label{ex:H1:b} If $I$ is generated by a sequence $\uf$ which is filter-regular on $M$, and $\dim\Mbar\ge1$,
then the condition holds, because $\KH_1(\uf;M)$ has finite length. (In this case $\uf$ is automatically a minimal
generating set: if a sequence $\ug$ generates $I$ and one of its entries is in the ideal generated by the others,
then $\KH_1(\ug;M)$ maps onto $\Mbar$, by the long exact sequence of Koszul homology.)
\item\label{ex:H1:c} If $R$ is a domain and $I=(f)$ with $f\ne0$, then $\KH_1(I;R)=(0:_Rf)=0$.
\item\label{ex:H1:d} Let $R=k[[x,y,z,u]]/(u^{2},ux,uy)=k[[x,y,z]]\oplus u\,k[[z]]$ and $I=(x)$. Then
$\KH_1(I;R)=(0:_Rx)=u\,k[[z]]$ has dimension one, while $\Rbar=k[[y,z,u]]/(u^{2},uy)$ has dimension two. So the
condition holds, although no generator of $I$ is filter-regular on $R$. In accordance with \cref{thm:A}, the rings
$R/(x+z^{N})=k[[y,z,u]]/(u^{2},uy,uz^{N})$ all have multiplicity one, like $\Rbar$.
\item\label{ex:H1:e} In \cref{ex:intro}, $\KH_1(I;R)$ and $\Rbar$ both have dimension one, and the condition fails.
\end{alphlist}
\end{example}

We will need to know that filter-regular perturbations always exist.

\begin{lemma}\label{lem:filter}
Let $M$ be a finite $R$-module and $f_1,\dots,f_c\in\mR$. For every $T\in\NN$ there are
$\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$ such that $f_1+\varepsilon_1,\dots,f_c+\varepsilon_c$ is filter-regular
on $M$.
\end{lemma}

\begin{proof}
Suppose that $\varepsilon_1,\dots,\varepsilon_{i-1}$ have been chosen, and let $\fkp_1,\dots,\fkp_m$ be the associated
primes of $M/(f_1+\varepsilon_1,\dots,f_{i-1}+\varepsilon_{i-1})M$ other than $\mR$. By prime avoidance there is a
$u\in\mR^{T}$ which is not in any $\fkp_j$. For a fixed $j$, at most one of the elements $f_i+u^{n}$, $n\ge1$, lies
in $\fkp_j$: if $f_i+u^{n}$ and $f_i+u^{n'}$ are in $\fkp_j$ with $n<n'$, then $u^{n}(1-u^{n'-n})\in\fkp_j$ and so
$u\in\fkp_j$. Hence $\varepsilon_i:=u^{n}$ has the required property for all but finitely many $n$.
\end{proof}

%% file: 03-technical-tools.tex
\section{Technical tools}\label{sec:tools}

Throughout this section $(R,\mR)$ and $(A,\mA)$ are Noetherian local rings, $I\subset R$ is an ideal, and $R$, $A$
and $\Rbar=R/I$ are related as in diagram $\cD$. Further, $M$ is a finite $R$-module. This section follows
\cite[Chapter~3]{CS21}, with one change in the setup. In \cite{CS21} the results are stated for minimal generators of
$I$. In \cref{sec:HK} we will have to apply them after replacing $R$ by $R/\Ann_R(M)$, and the images of minimal
generators of $I$ need not be minimal generators of the image of $I$. For this reason
\[
(f_1,\dots,f_c)=(\uf)=I
\]
denotes a fixed sequence of generators of $I$ throughout this section, \emph{not necessarily minimal}, and
$\KH_1(\uf;M)$ is the first Koszul homology of this sequence. Condition $(\ast)$ of \cref{def:star} is understood
with $\KH_1(\uf;M)$ in place of $\KH_1(I;M)$. When $f_1,\dots,f_c$ are minimal generators of $I$, we have
$\KH_1(\uf;M)=\KH_1(I;M)$, the ideals $\fe$ with $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$ are the perturbations of
$I$ of order $T$, and by \cref{lem:mingens}\ref{lem:mingens:a} a statement which is proved below for $\uf$ and all
$\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$ holds for all minimal generators $(f_1,\dots,f_c)=I$ and all
$\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$.

\subsection{Lemmas}\label{ss:lemmas}

The first result of this section is needed to show that the Artin--Rees number in \cref{lem:AR} is well defined.

\begin{lemma}\label{lem:ARiso}
Suppose that
\[
\begin{tikzcd}[row sep=2.2em,column sep=3.2em]
B \arrow[r,"\beta"] \arrow[d,"\alpha"'] & C \arrow[d,"\alpha'"]\\
B \arrow[r,"\beta'"'] & C
\end{tikzcd}
\]
is a commutative diagram of $R$-modules, and that $\alpha\colon B\to B$ and $\alpha'\colon C\to C$ are isomorphisms.
Then
\begin{romlist}
\item\label{lem:ARiso:a} $\ker(\beta')=\alpha(\ker(\beta))$, and $\ker(\beta)=\alpha^{-1}(\ker(\beta'))$;
\item\label{lem:ARiso:b} for any ideal $L\subset R$,
$\AR_R\bigl(L\mid\ker(\beta)\subset B\bigr)=\AR_R\bigl(L\mid\ker(\beta')\subset B\bigr)$.
\end{romlist}
\end{lemma}

\begin{proof}
\ref{lem:ARiso:a} Clearly
\[
x\in\ker(\beta)\iff\alpha'\circ\beta(x)=0\iff\beta'\circ\alpha(x)=0\iff\alpha(x)\in\ker(\beta').
\]

\ref{lem:ARiso:b} Since $\alpha$ is an isomorphism, $\alpha(K\cap K')=\alpha(K)\cap\alpha(K')$ for any submodules
$K,K'\subset B$. Of course, $\alpha$ is $R$-linear, so $\alpha(L^{k}K)=L^{k}\alpha(K)$ for any $k\ge0$ and any
$R$-submodule $K\subset B$. So, for any $n,t\ge0$, we get
\[
\alpha\bigl(L^{n+t}B\cap\ker(\beta)\bigr)=L^{n+t}B\cap\ker(\beta')\qquad\text{and}\qquad
\alpha\bigl(L^{n}(L^{t}B\cap\ker(\beta))\bigr)=L^{n}\bigl(L^{t}B\cap\ker(\beta')\bigr).
\]
Therefore $L^{n+t}B\cap\ker(\beta)=L^{n}(L^{t}B\cap\ker(\beta))$ if and only if
$L^{n+t}B\cap\ker(\beta')=L^{n}(L^{t}B\cap\ker(\beta'))$.
\end{proof}

We use this in the following situation. Let $(f_1',\dots,f_c')=I$ be generators such that $\uf'=\uf\,G$ for an
invertible $c\times c$ matrix $G$ over $R$, as in \cref{lem:mingens}\ref{lem:mingens:a}. Then $\KK(\uf';M)$ and
$\KK(\uf;M)$ are isomorphic complexes (see \cite[p.~52]{BH98}); in degrees one and zero the isomorphism is the
commutative diagram
\[
\begin{tikzcd}[row sep=2.2em,column sep=4.2em]
M^{\oplus c} \arrow[r,"\partial^{M}_{1,(\uf')}"] \arrow[d,"G"'] & M \arrow[d,equal]\\
M^{\oplus c} \arrow[r,"\partial^{M}_{1,(\uf)}"'] & M ,
\end{tikzcd}
\]
because $\sum_jf_j'v_j=\sum_if_i\,(Gv)_i$ for $v\in M^{\oplus c}$. Consequently an element $d\in R$ annihilates
$\KH_1(\uf';M)$ if and only if it annihilates $\KH_1(\uf;M)$, and by \cref{lem:ARiso}
\begin{equation}\label{eq:ARindep}
\AR_R\bigl(L\mid\ker\partial^{M}_{1,(\uf')}\subset M^{\oplus c}\bigr)
=\AR_R\bigl(L\mid\ker\partial^{M}_{1,(\uf)}\subset M^{\oplus c}\bigr)
\end{equation}
for every ideal $L\subset R$.

Next, for lack of a precise reference, we establish a length bound for use later on. For a regular local ring
$(A,\mA)$ and $b\in A$ we write $\ord_A(b)$ for the largest integer $j$ with $b\in\mA^{j}$ (and $\ord_A(0)=\infty$).
Since $A$ is regular, $\ord_A(bb')=\ord_A(b)+\ord_A(b')$.

\begin{lemma}\label{lem:count}
Let $A=\kappa[[x_1,\dots,x_a]]$ be a power series ring over a field, and let $W$ be an $A$-module which is generated
by $m$ elements and annihilated by $x_1^{t},\dots,x_a^{t}$, for some $t\ge1$. Then, for every nonzero $b\in A$,
\[
\len_A\bigl(0:_Wb\bigr)=\len_A\bigl(W/bW\bigr)\le m\cdot\ord_A(b)\cdot t^{a-1}.
\]
\end{lemma}

\begin{proof}
The equality holds because $W$ has finite length. Let $\overline A=A/(x_1^{t},\dots,x_a^{t})$. Since $W$ is a
quotient of $\overline A^{\oplus m}$, it is enough to prove the inequality for $W=\overline A$. This module has a
$\kappa$-basis consisting of the $t^{a}$ monomials $x^{\gamma}$ with all $\gamma_i<t$. Fix an ordering of the
monomials of $A$ which is compatible with multiplication and refines the ordering by degree, and let $x^{\beta}$ be
the smallest monomial which occurs in $b$; then $\beta_1+\dots+\beta_a=\ord_A(b)$. For every $\gamma$ with
$\gamma_i<t$ and $\gamma_i\ge\beta_i$ for all $i$, the smallest monomial of $x^{\gamma-\beta}b$ is $x^{\gamma}$. A
nontrivial $\kappa$-linear combination of these elements has a smallest monomial of the form $x^{\gamma}$ with all
$\gamma_i<t$, so it is not in the monomial ideal $(x_1^{t},\dots,x_a^{t})$. Thus the images of these elements in
$W$ are linearly independent elements of $bW$, and
\[
\len_A(W/bW)\le\#\{\gamma\mid\gamma_i<t\text{ for all }i,\ \gamma_j<\beta_j\text{ for some }j\}
\le\sum_j\beta_j\,t^{a-1}=\ord_A(b)\,t^{a-1}.\qedhere
\]
\end{proof}

With those preliminary results out of the way, we turn to the main results of this section. \Cref{lem:AR} shows
that, up to multiplication by an element that kills the relevant first Koszul homology module, a kind of
`coefficient-wise' uniformity holds when the generators of an ideal are replaced by a perturbation. This result,
which is interesting in its own right, is a key part of the proof of \cref{lem:main}.

\begin{lemma}\label{lem:AR}
Suppose $M$ is a finite module over a Noetherian local ring $(R,\mR)$, that $I,J,L\subset R$ are ideals, and that
$(f_1,\dots,f_c)=(\uf)=I$ are generators of $I$. Suppose that $d\in R$ annihilates the first Koszul homology of
$\uf$ with coefficients in $M$,
\[
d\,\KH_1(\uf;M)=0,
\]
and let $t\ge\AR_R\bigl(L\mid\ker\partial^{M}_{1,(\uf)}\subset M^{\oplus c}\bigr)$.

Assume that $k\ge t$ and $q\ge0$ are integers, and that $z_1,\dots,z_h\in L^{k}I\subset R$ and $m_1,\dots,m_h\in M$
are any elements such that
\[
z_1m_1+\dots+z_hm_h\in L^{k+q}IM.
\]
Write
\[
z_i=y_{i1}f_1+\dots+y_{ic}f_c
\]
with each $y_{ij}\in L^{k}$. Then, for any $\varepsilon_1,\dots,\varepsilon_c\in J$,
\[
d\,\bigl(\widetilde z_1m_1+\dots+\widetilde z_hm_h\bigr)\in\bigl(L^{k-t}J+dL^{k+q}\bigr)\fe M ,
\]
where
\[
\widetilde z_i=y_{i1}(f_1+\varepsilon_1)+\dots+y_{ic}(f_c+\varepsilon_c).
\]
\end{lemma}

\begin{proof}
We have $m=z_1m_1+\dots+z_hm_h\in L^{k+q}IM$, so there are $n_1,\dots,n_\ell\in M$ and $s_{ij}\in L^{k+q}$,
$i=1,\dots,\ell$ and $j=1,\dots,c$, such that
\[
m=\sum_{i=1}^{h}\Bigl(\sum_{j=1}^{c}y_{ij}f_j\Bigr)m_i=\sum_{i=1}^{\ell}\Bigl(\sum_{j=1}^{c}s_{ij}f_j\Bigr)n_i .
\]
Setting
\[
\alpha_j=\Bigl(\sum_{i=1}^{h}y_{ij}m_i\Bigr)-\Bigl(\sum_{i=1}^{\ell}s_{ij}n_i\Bigr)
\]
for each $j=1,2,\dots,c$, the equality above can be rearranged into the form
\[
f_1\alpha_1+f_2\alpha_2+\dots+f_c\alpha_c=0 .
\]
Noting that all the coefficients appearing in the $\alpha$'s are in $L^{k}$, and that
$k\ge t\ge\AR_R(L\mid\ker\partial^{M}_{1,(\uf)}\subset M^{\oplus c})$, we have
\[
(\alpha_1,\dots,\alpha_c)\in\ker\partial^{M}_{1,(\uf)}\cap L^{k}M^{\oplus c}\subset L^{k-t}\ker\partial^{M}_{1,(\uf)}.
\]
By assumption, the element $d$ annihilates $\KH_1(\uf;M)$, and hence we have
\begin{equation}\label{eq:AR1}
d\,(\alpha_1,\dots,\alpha_c)\in L^{k-t}\,\im\partial^{M}_{2,(\uf)}.
\end{equation}
Now choose any $\varepsilon_1,\dots,\varepsilon_c\in J$, and note that the difference
\[
\partial^{M}_{2,(\uf)}-\partial^{M}_{2,(\ufe)}\colon M^{\oplus\binom c2}\lra M^{\oplus c}
\]
takes values in $JM^{\oplus c}$, so that there is an inclusion
\begin{equation}\label{eq:AR2}
\im\partial^{M}_{2,(\uf)}\subset\im\partial^{M}_{2,(\ufe)}+JM^{\oplus c}.
\end{equation}
Combining \eqref{eq:AR1} and \eqref{eq:AR2} we have shown
\[
d\,(\alpha_1,\dots,\alpha_c)\in L^{k-t}\,\im\partial^{M}_{2,(\uf)}\subset
L^{k-t}\bigl(\im\partial^{M}_{2,(\ufe)}+JM^{\oplus c}\bigr)\subset\ker\partial^{M}_{1,(\ufe)}+L^{k-t}JM^{\oplus c}.
\]
So, applying $\partial^{M}_{1,(\ufe)}$ will give
\[
\partial^{M}_{1,(\ufe)}\bigl(d(\alpha_1,\dots,\alpha_c)\bigr)\in L^{k-t}J\,\im\partial^{M}_{1,(\ufe)}=L^{k-t}J\fe M .
\]
Unwinding this, we have shown that
\begin{align*}
\partial^{M}_{1,(\ufe)}\bigl(d(\alpha_1,\dots,\alpha_c)\bigr)
&=d(f_1+\varepsilon_1)\alpha_1+\dots+d(f_c+\varepsilon_c)\alpha_c\\
&=d\,\bigl(\widetilde z_1m_1+\dots+\widetilde z_hm_h\bigr)-d\beta_1n_1-\dots-d\beta_\ell n_\ell\\
&\in L^{k-t}J\fe M ,
\end{align*}
with each $\beta_i=s_{i1}(f_1+\varepsilon_1)+\dots+s_{ic}(f_c+\varepsilon_c)\in L^{k+q}\fe R$. This is the claim.
\end{proof}

\Cref{lem:AR} was partly inspired by \cite[Corollary~3.6]{MQS20}, where the authors show there is a uniform bound on
certain Artin--Rees numbers applying across small perturbations of a filter regular sequence. Now we are ready to
prove the main lemma of this section.

\begin{lemma}\label{lem:main}
Suppose $(R,\mR)$ and $(A,\mA)$ are Noetherian local rings, that $I\subset R$ is an ideal, and $\cD$ is a commuting
diagram of local rings and local ring maps as before. Suppose that $M$ is a finite $R$-module, and $N\subset M$ is a
finite $A$-submodule. Assume:
\begin{romlist}
\item\label{lem:main:a} there is a $d\in A$ satisfying condition $(\ast)$ for $(\cD,N\subset M)$;
\item\label{lem:main:b} $\depth_{\mA}(N)\ge1$, so there is an $x\in\mA$ which is a nzd on $N$;
\item\label{lem:main:c} $N\cap IM=0$.
\end{romlist}
Then there is a $T=T(d,\cD,N,M)\in\NN$ such that, for any $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$,
\[
N\cap\fe M=0 .
\]
\end{lemma}

Here, and below, nzd stands for non-zero divisor.

\begin{proof}
Assume \ref{lem:main:a}, \ref{lem:main:b} and \ref{lem:main:c} hold. By assumption $N\cap IM=0$, and with this in
mind, we will freely identify the finite $A$-module $N$ with its image in $\Mbar=M/IM$. Recall that $\Mbar$ is a
finite $A$-module, because $A\to\Rbar$ is module finite. Label the following Artin--Rees numbers:
\begin{align*}
t_1&=\AR_R\bigl(\mA R\mid IM\subset M\bigr),&
t_2&=\AR_R\bigl(\mA R\mid\ker\partial^{M}_{1,(\uf)}\subset M^{\oplus c}\bigr),\\
t_3&=\AR_A\bigl(\mA\mid dN\subset\Mbar\bigr),&
t_4&=\AR_A\bigl(\mA\mid N\subset\Mbar\bigr).
\end{align*}
Fix $t\ge\max(t_1,t_2,t_3,t_4)$, set $H=3t+1$, and choose $T$ large enough that
\[
\mR^{T}\subset\mR\bigl(I+\mA^{H}R\bigr);
\]
this is possible by \cref{lem:param}\ref{lem:param:a}.

Suppose $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$. We are interested in the ideal
$(f_1+\varepsilon_1,\dots,f_c+\varepsilon_c)$, and, according to \cref{lem:param}\ref{lem:param:b}, for the sake of
what follows, we may assume $\varepsilon_1,\dots,\varepsilon_c\in\mA^{H}R$ --- after harmlessly exchanging the $f$'s
with a different set of generators $\uf'=\uf\,G$, with $G$ invertible, if necessary. Indeed, the numbers $t_1$,
$t_3$ and $t_4$ do not involve the generators, the number $t_2$ is the same for $\uf'$ as for $\uf$ by
\eqref{eq:ARindep}, and $d\,\KH_1(\uf';M)=0$.

\begin{claim}\label{claim:one}
Suppose that $m\in N$, and $d^{k}m\in\mA^{n}\Mbar$, with $n>kt$. Then $m\in\mA^{n-kt}N$.
\end{claim}

\begin{proof}[Proof of \cref{claim:one}]
First suppose that $m\in N$, and $dm\in\mA^{n}\Mbar$ with $n\ge t$. Then, going modulo $IM$, and identifying $N$
with its image,
\[
dm\in(dN)\cap\mA^{n}\Mbar\subset\mA^{n-t}dN .
\]
By assumption, $d$ is a nzd on $N$, and so $m\in\mA^{n-t}N$. This establishes the claim for $k=1$, and the larger
values follow by induction.
\end{proof}

\begin{claim}\label{claim:two}
For $\ell\ge t$,
\[
d\,\Bigl[\mA^{\ell+H-t}N\cap\mA^{\ell}\fe M\Bigr]\subset\Bigl[\mA^{\ell+2H-3t}N\cap\mA^{\ell+H-2t}\fe M\Bigr].
\]
\end{claim}

\begin{proof}[Proof of \cref{claim:two}]
Suppose
\[
m\in\mA^{\ell+H-t}N\cap\mA^{\ell}\fe M ,
\]
so that we may write
\[
m=\Bigl(\sum_{j=1}^{c}y_{1j}(f_j+\varepsilon_j)\Bigr)m_1+\dots+\Bigl(\sum_{j=1}^{c}y_{hj}(f_j+\varepsilon_j)\Bigr)m_h
\in\mA^{\ell+H-t}N\subset\mA^{\ell+H-t}M ,
\]
with $m_1,\dots,m_h\in M$ and the $y_{ij}\in\mA^{\ell}R$. The products $y_{ij}\varepsilon_j$ are all in
$\mA^{\ell+H}R$, and thus the difference
\begin{equation}\label{eq:claimtwo}
m-\Bigl(\sum_{j=1}^{c}y_{1j}\varepsilon_j\Bigr)m_1-\dots-\Bigl(\sum_{j=1}^{c}y_{hj}\varepsilon_j\Bigr)m_h
=\Bigl(\sum_{j=1}^{c}y_{1j}f_j\Bigr)m_1+\dots+\Bigl(\sum_{j=1}^{c}y_{hj}f_j\Bigr)m_h
\end{equation}
belongs to $\bigl[\mA^{\ell+H-t}M\bigr]\cap IM\subset\mA^{\ell+H-2t}IM$, because $t\ge t_1$.

The right hand side of \eqref{eq:claimtwo} is in $\mA^{\ell+H-2t}IM$ and each of the $y_{ij}$ is in $\mA^{\ell}R$, so
we may apply \cref{lem:AR}, with $L=\mA R$, $J=\mA^{H}R$, $k=\ell$ and $q=H-2t$, to conclude that
\begin{align*}
dm&=d\,\Bigl[\Bigl(\sum_{j=1}^{c}y_{1j}(f_j+\varepsilon_j)\Bigr)m_1+\dots+\Bigl(\sum_{j=1}^{c}y_{hj}(f_j+\varepsilon_j)\Bigr)m_h\Bigr]\\
&\in\bigl(\mA^{\ell+H-t}R+d\,\mA^{\ell+H-2t}R\bigr)\fe M\subset\mA^{\ell+H-2t}\fe M .
\end{align*}
Now, $dm\in N$ as well. Identifying $N$ with its image in $\Mbar$, and noting that
\[
\fe\frac RI\subset\mA^{H}\frac RI ,
\]
we see that
\[
dm\in N\cap\mA^{\ell+2H-2t}\Mbar\subset\mA^{\ell+2H-3t}N ,
\]
because $t\ge t_4$, and the claim is proved.
\end{proof}

Now to establish the lemma. Applying \cref{claim:two} $k$ times and using $H=3t+1$, we have
\begin{align*}
d^{k}\Bigl[\mA^{\ell+H-t}N\cap\mA^{\ell}\fe M\Bigr]
&\subset\Bigl[\mA^{\ell+(k+1)H-(2k+1)t}N\cap\mA^{\ell+k(H-2t)}\fe M\Bigr]\\
&\subset\mA^{\ell+(k+1)(3t+1)-(2k+1)t}\Mbar
=\mA^{\ell+kt+2t+k+1}\Mbar\subset\mA^{\ell+kt+k+1}\Mbar .
\end{align*}
Now \cref{claim:one} gives
\[
\Bigl[\mA^{\ell+H-t}N\cap\mA^{\ell}\fe M\Bigr]\subset\mA^{\ell+k+1}N\subset\mA^{\ell+k+1}M .
\]
This inclusion is true for every $k$, so we conclude that
\[
\mA^{\ell+H-t}N\cap\mA^{\ell}\fe M=0
\]
for any $\ell\ge t$, by Krull intersection (note that $\mA^{\ell+k+1}M=(\mA R)^{\ell+k+1}M$).

So, take any $\ell\ge t$ and consider
\[
B=\mA^{\ell}\bigl(N\cap\fe M\bigr)\subset N\cap\mA^{\ell}\fe M .
\]
Going modulo $IM$, and identifying $B$ and $N$ with their images, we have
\[
B\subset\Bigl[N\cap\mA^{\ell}\fe\Mbar\Bigr]\subset\Bigl[N\cap\mA^{\ell+H}\Mbar\Bigr]\subset\mA^{\ell+H-t}N .
\]
It follows that
\[
B\subset\mA^{\ell+H-t}N\cap\mA^{\ell}\fe M=0 .
\]
So, we have shown that for every $\ell\ge t$,
\[
\mA^{\ell}\bigl(N\cap\fe M\bigr)=0 .
\]
We are assuming that $\mA$ contains a nzd on $N$, and therefore every element of $N\cap\fe M$ must be zero.
\end{proof}

More generally, if we do not assume that $N$ has positive depth on $A$, the proof shows that if the $\varepsilon$'s
are chosen as prescribed, all of the $N\cap\fe M$ are uniformly annihilated by $\mA^{t}$.

\subsection{Refinements}\label{ss:refinements}

We make repeated use of a particular application of \cref{lem:main}.

\begin{theorem}\label{thm:free}
Suppose that $(R,\mR)$ and $(A,\mA)$ are Noetherian local rings and that $I\subset R$ is an ideal. Assume these are
related as in diagram $\cD$. Set $\Rbar=R/I$ and assume that $A$ satisfies $\depth_{\mA}(A)\ge1$.

Suppose $M$ is a finite $R$-module such that $d\,\KH_1(\uf;M)=0$ for some $d\in A$ which is a nzd in $A$. Let
$m_1,\dots,m_n\in M$ be elements such that the image of
\[
N:=Am_1+\dots+Am_n
\]
under the quotient map $M\to\Mbar=M/IM$ is a free $A$-module of rank $n$.

Then there is a $T=T(\cD,M,N)$ such that for all $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$ the image of $N$ in
$\Mp$ is a free $A$-module of rank $n$.
\end{theorem}

In particular, if $d\,\KH_1(I;M)=0$, then the conclusion holds for all minimal generators $(f_1,\dots,f_c)=I$ and all
$\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$; this is \cite[Theorem~3.2.1]{CS21}. Note that $A$ is not assumed to be
regular, or complete.

\begin{proof}
We show the conditions of \cref{lem:main} are satisfied. First of all, any nonzero element of $N\cap IM$ would be
mapped to a non-trivial relation in the image of $N$ under the quotient map $M\to\Mbar$. Since we are assuming this
image is free of rank $n$, we must have $N\cap IM=0$, and, consequently, $N\cong A^{\oplus n}$. It follows that the
nzd $d\in A$ is a nzd on $N$, and thus $d$ satisfies condition $(\ast)$ for $(\cD,N\subset M)$. Finally, since $N$ is
free, $\depth_{\mA}(N)=\depth_{\mA}(A)\ge1$.

By \cref{lem:main} there is a $T$ such that $N\cap\fe M=0$ for all $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$. For
these $\fe$, the module $N\cong A^{\oplus n}$ is isomorphic to its image in $M/\fe M$.
\end{proof}

As in \cref{lem:ann} we write $\Np$ for the image of $N$ in $\Mp$. So, in the situation of \cref{thm:free}, the images
of $m_1,\dots,m_n$ are a basis of the free $A$-module $\Np$ for every sufficiently small perturbation.

\begin{remark}\label{rem:injective}
Assume the setup of \cref{thm:free} with $M=R$, and suppose that the map $A\to\Rbar$ in diagram $\cD$ is injective.
Applying \cref{thm:free} to the free $A$-module $A\cdot1\subset R$ shows that the compositions $A\to R\to\Rp$ are injections for large $T$. So, when $R$ and $A$ are
complete, \cref{lem:finite} guarantees these are module finite extensions $A\hookrightarrow\Rp$ for $T\gg0$. In
particular, this means that the dimensions of sufficiently small perturbations of $\Rbar$ will all agree.

Without the assumption on $\KH_1$ the conclusion of \cref{thm:free} can fail. In \cref{ex:intro}, with $A=k[[t]]$,
the ring $\Rbar=k[[t,u]]/(u^{2})$ is free over $A$ with basis $1,u$, but $t^{N}u=0$ in $R/(x+t^{N})$.
\end{remark}

Now we have arrived at the promised extension of \cref{cor:rankineq}.

\begin{corollary}\label{cor:rank}
Suppose that $(R,\mR)$, $(A,\mA)$ and $(\Rbar,\fkm_{\Rbar})$ are complete local rings related as in the commuting
diagram $\cD$, with $\Rbar=R/I$ and $A$ a domain. Assume that $M$ is a finite $R$-module such that
$d\,\KH_1(\uf;M)=0$ for some $d\ne0$ in $A$. Then there is a $T=T(\cD,M)$ such that for all
$\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$,
\[
\rank_A\bigl(\Mbar\bigr)=\rank_A\bigl(\Mp\bigr).
\]
\end{corollary}

\begin{proof}
If $A$ is a field, then $\Rbar$ has Krull dimension $0$ and $I$ must be $\mR$-primary. In this case,
\cref{cor:primary} shows that, in fact, all of the $\Mp$ are equal to $\Mbar$ if the $\varepsilon$'s are in a
sufficiently high power of $\mR$. If $\Mbar$ is torsion as an $A$-module, the claim is already settled by
\cref{cor:rankineq}.

It remains to establish the claim when $A$ is a local domain of dimension $\ge1$ and $\Mbar$ has positive rank as an
$A$-module. Set $k=\rank_A(\Mbar)$, choose elements $n_1,\dots,n_k\in M$ that map to a basis for a free submodule of
$\Mbar$ of maximal $A$-rank, $k$, and set
\[
N=An_1+\dots+An_k .
\]
By \cref{thm:free} there is a $T=T(d,\cD,N,M)$ such that for every $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$ the
image of $N$ in $\Mp$ is free of rank $k$ over $A$. It follows that $\rank_A(\Mp)\ge\rank_A(\Mbar)$. On the other
hand, by \cref{cor:rankineq}, if $T$ is large enough, the opposite inequality also holds. Thus, for $T\gg0$, we get
equality, and the result is proved.
\end{proof}

Before moving on to discuss multiplicities, it is worth mentioning another interesting application of the results
above. Assume the setup of \cref{thm:free}, and that the conditions of the theorem are satisfied with $M=R$. Also
assume that $R$ and $A$ are complete, so that \cref{lem:finite} applies.

If the finite map in our diagram, $A\to\Rbar$, is flat, $\Rbar$ is isomorphic to a finite free $A$-module. Assume
this is the case. Then elements $r_1,\dots,r_n\in R$ that map to minimal $A$-generators for $\Rbar$ span a free
$A$-submodule of $\Rbar$, namely $\Rbar$ itself. According to \cref{lem:finite}, if $T$ is large enough, these
elements will continue to be minimal $A$-generators for $R/\fe$, and, by \cref{thm:free}, for $T\gg0$, they will
continue to span a free $A$-module. This means that the induced maps $A\to R/\fe$ are also flat for $T\gg0$.
Furthermore, these values of $T$ have been constructed, in the proofs of \cref{lem:finite,lem:main}, such that
$I+\mA R=\fe+\mA R$. In other words, the closed fibers over $A$,
\[
\Rp/\mA\Rp=\frac{R}{\fe+\mA R}=\frac{R}{I+\mA R}=\Rbar/\mA\Rbar ,
\]
are all equal. We record this as \cref{thm:flat}.

\begin{theorem}\label{thm:flat}
Suppose $(R,\mR)$, $(A,\mA)$ are complete Noetherian local rings, that $I\subset R$ is an ideal, and that $R$, $A$
and $\Rbar=R/I$ are related as in diagram $\cD$. Assume $\depth_{\mA}(A)\ge1$, and that $d\,\KH_1(\uf;R)=0$ for some
nzd $d\in A$. Suppose the module finite map $A\to\Rbar$ appearing in $\cD$ is flat. Then there is a $T\in\NN$ such
that for all $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$,
\begin{romlist}
\item\label{thm:flat:a} the induced map $A\to\Rp$ is flat;
\item\label{thm:flat:b} $\dfrac{\Rp}{\mA\Rp}=\dfrac{\Rbar}{\mA\Rbar}$ as quotients of $R$.
\end{romlist}
\end{theorem}

The same argument applies to a finite $R$-module $M$ such that $\Mbar$ is a free $A$-module and
$d\,\KH_1(\uf;M)=0$ for some nzd $d\in A$: for all sufficiently small perturbations $\Mp$ is a free $A$-module, and
$\Mp/\mA\Mp=\Mbar/\mA\Mbar$.

%% file: 04-hilbert-samuel.tex
\section{Hilbert--Samuel multiplicity}\label{sec:HS}

In this section $(R,\mR)$ is an arbitrary Noetherian local ring, $M$ is a finite $R$-module and $I=(f_1,\dots,f_c)$ is
an ideal with a fixed set of minimal generators. We prove \cref{thm:A}. The results of \cref{sec:tools} are not
needed here; the relation to the argument of \cite{CS21} is explained in \cref{rem:HS-thesis}.

\subsection{Euler characteristics}\label{ss:euler}

Let $V$ be a finite $R$-module and let $\uy=y_1,\dots,y_r$ be elements of $\mR$ such that $V/(\uy)V$ has finite
length. Then all of the Koszul homology modules $\KH_i(\uy;V)$ have finite length, and we put
\begin{align*}
\chi(\uy;V)&:=\sum_{i=0}^{r}(-1)^{i}\,\len_R\bigl(\KH_i(\uy;V)\bigr),\\
\chi_1(\uy;V)&:=\sum_{i=1}^{r}(-1)^{i-1}\,\len_R\bigl(\KH_i(\uy;V)\bigr)=\len_R\bigl(V/(\uy)V\bigr)-\chi(\uy;V).
\end{align*}
Note that $\dim V\le r$. The following theorem of Serre is the main tool of this section; see
\cite[Chapter~IV]{Ser00} and \cite[Section~4.7]{BH98}.

\begin{lemma}[Serre]\label{lem:serre}
Let $V$ be a finite $R$-module and let $\uy=y_1,\dots,y_r\in\mR$ be such that $V/(\uy)V$ has finite length.
\begin{romlist}
\item\label{lem:serre:a} $\chi(\uy;V)=e^{(r)}\bigl((\uy),V\bigr)$. That is, $\chi(\uy;V)$ is the multiplicity
$e((\uy),V)$ if $\dim V=r$, and $\chi(\uy;V)=0$ if $\dim V<r$.
\item\label{lem:serre:b} $\chi_1(\uy;V)\ge0$. If $V\ne0$, then $\chi_1(\uy;V)=0$ if and only if $\uy$ is a
$V$-regular sequence.
\end{romlist}
\end{lemma}

For \ref{lem:serre:b} recall that when $\dim V=r$ the inequality $\len(V/(\uy)V)\ge e((\uy),V)$ holds, with equality
if and only if $V$ is Cohen--Macaulay, that is, if and only if the system of parameters $\uy$ is a $V$-regular
sequence. When $\dim V<r$ and $V\neq0$ we have $\chi_1(\uy;V)=\len(V/(\uy)V)>0$, and $\uy$ is not $V$-regular.

\begin{lemma}\label{lem:iterated}
Let $\ug=g_1,\dots,g_c$ and $\uy=y_1,\dots,y_r$ be elements of $\mR$ such that $M/(\ug,\uy)M$ has finite length.
Then
\[
\chi(\ug,\uy;M)=\sum_{i=0}^{c}(-1)^{i}\,\chi\bigl(\uy;\KH_i(\ug;M)\bigr).
\]
\end{lemma}

\begin{proof}
The Koszul complex $\KK(\ug,\uy;M)=\KK(\uy;R)\otimes_R\KK(\ug;M)$ is the total complex of a double
complex. Since the modules $\KK_j(\uy;R)$ are free, taking homology first in the direction of $\ug$ gives a spectral
sequence
\[
E^{2}_{j,i}=\KH_j\bigl(\uy;\KH_i(\ug;M)\bigr)\ \Longrightarrow\ \KH_{i+j}(\ug,\uy;M).
\]
Each $\KH_i(\ug;M)$ is a finite module over $R/((\ug)+\Ann_R(M))$, so $\KH_i(\ug;M)/(\uy)\KH_i(\ug;M)$ has finite length
and all of the modules $E^{2}_{j,i}$ have finite length. The alternating sum of the lengths is the same on every
page of the spectral sequence, and it agrees with that of the limit.
\end{proof}

\subsection{The multiplicity of a small perturbation}\label{ss:HSformula}

Let $a=\dim\Mbar$, and let $J$ be an $\mR$-primary ideal. For a sequence $\ug=g_1,\dots,g_c$ in $\mR$ such that
$\dim M/(\ug)M\le a$ we define
\begin{equation}\label{eq:Delta}
\Delta_J(\ug;M):=\sum_{i=1}^{c}(-1)^{i-1}\,\ea\bigl(J,\KH_i(\ug;M)\bigr).
\end{equation}
This makes sense because the modules $\KH_i(\ug;M)$ are annihilated by $(\ug)+\Ann_R(M)$, so their dimension is at most
$a$. By \cref{lem:ST} the number $\Delta_J(\ufe;M)$ is defined for all sufficiently small perturbations.

\begin{lemma}\label{lem:Delta}
Let $\ug=g_1,\dots,g_c$ be elements of $\mR$ such that $\dim M/(\ug)M\le a$. Then
\[
\Delta_J(\ug;M)=\sum_{\fkp}e(J,R/\fkp)\,\chi_1(\ug;M_\fkp),
\]
where the sum is over the primes $\fkp\in\Supp(M/(\ug)M)$ with $\dim R/\fkp=a$. In particular
$\Delta_J(\ug;M)\ge0$, and $\Delta_J(\ug;M)=0$ if and only if $\dim \KH_1(\ug;M)<a$.
\end{lemma}

\begin{proof}
Let $\fkp$ be a prime in the support of $M/(\ug)M$ with $\dim R/\fkp=a$. Then $\fkp$ is minimal in this support, so
$M_\fkp/(\ug)M_\fkp$ has finite length and $\chi_1(\ug;M_\fkp)$ is defined. The formula follows from the
associativity formula \eqref{eq:assoc}, applied to each $\KH_i(\ug;M)$, because $\KH_i(\ug;M)_\fkp=\KH_i(\ug;M_\fkp)$. By
\cref{lem:serre}\ref{lem:serre:b} every term of the sum is non-negative, and the term which belongs to $\fkp$
vanishes if and only if $\ug$ is $M_\fkp$-regular, that is, if and only if $\KH_1(\ug;M)_\fkp=0$. Since the support
of $\KH_1(\ug;M)$ is contained in the support of $M/(\ug)M$, all terms vanish if and only if $\dim \KH_1(\ug;M)<a$.
\end{proof}

Now we are ready for the main result of this section.

\begin{theorem}\label{thm:HSformula}
Let $(R,\mR)$ be a Noetherian local ring, let $M$ be a finite $R$-module and $I=(f_1,\dots,f_c)\subset R$ an ideal,
and put $a=\dim\Mbar$. Let $J$ be an $\mR$-primary ideal. Then there is a $T\in\NN$ such that, for all
$\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$,
\begin{equation}\label{eq:HSformula}
\ea\bigl(J,\Mp\bigr)-\Delta_J(\ufe;M)=e\bigl(J,\Mbar\bigr)-\Delta_J(\uf;M)
\end{equation}
and
\[
0\le\Delta_J(\ufe;M)\le\Delta_J(\uf;M).
\]
\end{theorem}

\begin{proof}
First choose $T$ as in \cref{lem:ST}, so that $\dim\Mp\le a$ and $\ea(J,\Mp)\le e(J,\Mbar)$ for all
$\varepsilon_1,\dots,\varepsilon_c\in \mR^{T}$. Then the inequalities for $\Delta_J$ follow from \eqref{eq:HSformula} and
\cref{lem:Delta}, and it remains to prove \eqref{eq:HSformula}, possibly after increasing $T$. By the definition
of $\Delta_J$, the left hand side of \eqref{eq:HSformula} is
\begin{equation}\label{eq:chiJ}
\sum_{i=0}^{c}(-1)^{i}\,\ea\bigl(J,\KH_i(\ufe;M)\bigr),
\end{equation}
and the right hand side is the same expression for $\varepsilon_1=\dots=\varepsilon_c=0$.

If the residue field of $R$ is finite we replace $R$ by $R(Y):=R[Y]_{\mR R[Y]}$, where $Y$ is an indeterminate, and
$M$ by $M\otimes_RR(Y)$. The extension $R\to R(Y)$ is faithfully flat, the maximal ideal of $R(Y)$ is $\mR R(Y)$,
and lengths and dimensions are preserved (see \cite[Section~8.4]{HS06}); hence the numbers \eqref{eq:chiJ} do not
change. So we may assume that the residue field of $R$ is infinite.

Put $I'=I+\Ann_R(M)$. The ring $R/I'$ has dimension $a$, so there are elements $\ux=x_1,\dots,x_a$ of $J$ which
generate a reduction of the image of $J$ in $R/I'$ \cite[Theorem~14.14]{Mat89}: for some $k\ge0$,
\[
J^{k+1}+I'=(\ux)J^{k}+I' .
\]
Choose $T$ large enough that also $\mR^{T}\subset\mR\bigl(I'+(\ux)^{k+1}\bigr)$, let $\varepsilon_1,\dots,\varepsilon_c\in \mR^{T}$, and
put $I'_{\ue}=\fe+\Ann_R(M)$. By \cref{lem:nak} we have $I'_{\ue}+(\ux)^{k+1}=I'+(\ux)^{k+1}$, and therefore
\[
(\ux)J^{k}+I'_{\ue}=(\ux)J^{k}+I'=J^{k+1}+I'=J^{k+1}+I'_{\ue}
\]
(compare \cite[Lemma~4.1.1]{CS21}). In other words, $\ux$ generates a reduction of $J$ modulo $I'_{\ue}$ as well.
Consequently, for every finite module $V$ over $R/I'_{\ue}$ we have $J^{n+k}V\subset(\ux)^{n}V\subset J^{n}V$
for all $n$, and so, using \cref{lem:serre}\ref{lem:serre:a},
\[
\ea(J,V)=\ea\bigl((\ux),V\bigr)=\chi(\ux;V).
\]
We apply this to the modules $V=\KH_i(\ufe;M)$ and use \cref{lem:iterated} and
\cref{lem:serre}\ref{lem:serre:a} once more:
\begin{align*}
\sum_{i=0}^{c}(-1)^{i}\,\ea\bigl(J,\KH_i(\ufe;M)\bigr)&=\sum_{i=0}^{c}(-1)^{i}\,\chi\bigl(\ux;\KH_i(\ufe;M)\bigr)\\
&=\chi(\ufe,\ux;M)=e^{(c+a)}\bigl((\ufe,\ux),M\bigr).
\end{align*}
Finally, $(\ufe,\ux)+\Ann_R(M)=(\uf,\ux)+\Ann_R(M)$ by \cref{lem:nak}, so the last number is
$e^{(c+a)}((\uf,\ux),M)$, which does not depend on $\varepsilon_1,\dots,\varepsilon_c$.
\end{proof}

\begin{theorem}\label{thm:HS}
Let $(R,\mR)$ be a Noetherian local ring, let $I\subset R$ be an ideal, and let $M$ be a finite $R$-module such that
$a:=\dim\Mbar\ge1$. The following are equivalent.
\begin{romlist}
\item\label{thm:HS:1} $\dim \KH_1(I;M)<a$.
\item\label{thm:HS:2} There are an $\mR$-primary ideal $J$ and a $T\in\NN$ such that, for all minimal generators
$(f_1,\dots,f_c)=I$ and all $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$,
\[
\dim\Mp=a\qquad\text{and}\qquad e\bigl(J,\Mp\bigr)=e\bigl(J,\Mbar\bigr).
\]
\item\label{thm:HS:3} For every $\mR$-primary ideal $J$ there is a $T\in\NN$ as in \ref{thm:HS:2}.
\end{romlist}
\end{theorem}

\begin{proof}
By \cref{lem:mingens} we may work with a fixed set of minimal generators $(f_1,\dots,f_c)=I$.

\ref{thm:HS:1}$\Rightarrow$\ref{thm:HS:3}. Let $J$ be an $\mR$-primary ideal and let $T$ be as in
\cref{thm:HSformula}. By assumption and \cref{lem:Delta}, $\Delta_J(\uf;M)=0$, so $\Delta_J(\ufe;M)=0$ and
$\ea(J,\Mp)=e(J,\Mbar)$ for all $\varepsilon_1,\dots,\varepsilon_c\in \mR^{T}$. Since this number is positive, $\dim\Mp=a$.

\ref{thm:HS:3}$\Rightarrow$\ref{thm:HS:2} is clear.

\ref{thm:HS:2}$\Rightarrow$\ref{thm:HS:1}. Let $J$ and $T$ be as in \ref{thm:HS:2}; after increasing $T$ we may
assume that \cref{thm:HSformula} holds for $J$ and $T$. By \cref{lem:filter} there are
$\varepsilon_1,\dots,\varepsilon_c\in \mR^{T}$ such that $\ufe$ is filter-regular on $M$. Then the modules $\KH_i(\ufe;M)$ with
$i\ge1$ have finite length, and $\Delta_J(\ufe;M)=0$ because $a\ge1$. Now \eqref{eq:HSformula} and
\ref{thm:HS:2} give
\[
e\bigl(J,\Mbar\bigr)=e\bigl(J,\Mp\bigr)=e\bigl(J,\Mbar\bigr)-\Delta_J(\uf;M).
\]
Hence $\Delta_J(\uf;M)=0$, and $\dim \KH_1(I;M)<a$ by \cref{lem:Delta}.
\end{proof}

The proof shows a little more than was stated.

\begin{corollary}\label{cor:open}
Suppose that $a=\dim\Mbar\ge1$ and $\dim \KH_1(I;M)<a$. Then there is a $T\in\NN$ such that, for all minimal
generators $(f_1,\dots,f_c)=I$ and all $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$,
\[
\dim\Mp=a\qquad\text{and}\qquad\dim \KH_1\bigl(\fe;M\bigr)<a .
\]
\end{corollary}

\begin{proof}
In the proof of \ref{thm:HS:1}$\Rightarrow$\ref{thm:HS:3} above we saw that $\dim\Mp=a$ and
$\Delta_J(\ufe;M)=0$ for small perturbations, so $\dim \KH_1(\ufe;M)<a$ by \cref{lem:Delta}. By
\cref{lem:mingens}\ref{lem:mingens:b}, $\ufe$ is a minimal generating set of $\fe$ when $T$ is large.
\end{proof}

\begin{corollary}\label{cor:decrease}
Suppose that $a=\dim\Mbar\ge1$, and let $J$ be an $\mR$-primary ideal. Then there is a $T\in\NN$ such that, for all
$\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$,
\[
e\bigl(J,\Mbar\bigr)-\Delta_J(\uf;M)\ \le\ \ea\bigl(J,\Mp\bigr)\ \le\ e\bigl(J,\Mbar\bigr).
\]
Here
\[
\Delta_J(\uf;M)=\sum_{\fkp}e(J,R/\fkp)\,\chi_1(\uf;M_\fkp),
\]
where the sum is over the primes $\fkp\in\Supp(\Mbar)$ with $\dim R/\fkp=a$. The lower bound is attained by every
perturbation $\ufe$ in this range which is filter-regular on $M$.
\end{corollary}

\begin{proof}
This is immediate from \cref{thm:HSformula} and \cref{lem:Delta}.
\end{proof}

For instance, in \cref{ex:intro} the only prime in the sum is $\fkp=(x,u)$, and
$\chi_1(x;R_\fkp)=\len((0:_Rx)_\fkp)=1$. So the multiplicities of the small perturbations of $R/(x)$ lie between
$1$ and $2$, and both values occur: the perturbation $x+t^{N}$ gives $1$, and $x$ itself gives $2$.

\begin{remark}\label{rem:HS-thesis}
\begin{alphlist}
\item In \cite[Theorem~4.1.5]{CS21} the multiplicities are computed in dimension $\dim R/I$, and the assumption is
that $\dim\KH_1(I;M)<\dim R/I$. If $\dim\Mbar=\dim R/I$, this is the implication
\ref{thm:HS:1}$\Rightarrow$\ref{thm:HS:3} of \cref{thm:HS}. If $\dim\Mbar<\dim R/I$, the statement is that the
multiplicity of $\Mp$ in dimension $\dim R/I$ is zero for small perturbations, which is part of \cref{lem:ST}.
\item The proof in \cite{CS21} goes as follows. After completing and enlarging the residue field one chooses the
parameters $\ux$ as above and forms $A=\kappa[[x_1,\dots,x_a]]$ as in \cref{con:cohen}. Then
$e(J,\Mp)=\rank_A(\Mp)$ for small perturbations, and the ranks are equal by \cref{cor:rank}. The construction of $A$
uses the equicharacteristic form of the Cohen structure theorem. The proof of \cref{thm:HSformula} given above does
not need it, and it gives the converse and the formula of \cref{cor:decrease} at the same time.
\end{alphlist}
\end{remark}

%% file: 05-hilbert-kunz.tex
\section{Hilbert--Kunz multiplicity}\label{sec:HK}

From now on all rings have characteristic $p>0$, and $q$ always denotes a power of $p$. Our goal in this section is
to prove \cref{thm:B}. Here is the statement again, in a slightly more complete form.

\begin{theorem}\label{thm:HK}
Let $(R,\mR)$ be a Noetherian local ring of characteristic $p>0$, let $I\subset R$ be an ideal, and let $M$ be a
finite $R$-module such that $a:=\dim\Mbar\ge1$. Assume that
\[
\dim \KH_1(I;M)<a .
\]
Let $J_0\subset R$ be an ideal such that $\Mbar/J_0\Mbar$ has finite length. Then there are a $T_0\in\NN$ and a
constant $C$ such that, for all minimal generators $(f_1,\dots,f_c)=I$, all
$\varepsilon_1,\dots,\varepsilon_c,\varepsilon_1',\dots,\varepsilon_c'\in \mR^{T_0}$, all proper ideals $J\supset J_0$ and all $q=p^{e}$:
\begin{romlist}
\item\label{thm:HK:a} $\dim\Mp=a$, and $\Mp/J\Mp$ has finite length;
\item\label{thm:HK:b} $\displaystyle\left|\,\frac{\HK_q\bigl(J,\Mp\bigr)}{q^{a}}-\eHK\bigl(J,\Mp\bigr)\right|\le\frac Cq$\,;
\item\label{thm:HK:c} if $\varepsilon_i-\varepsilon_i'\in\mR^{T}$ for all $i$ and some $T\ge1$, then
\begin{gather*}
\left|\,\frac{\HK_q\bigl(J,\Mp\bigr)}{q^{a}}-\frac{\HK_q\bigl(J,\Mp[\varepsilon']\bigr)}{q^{a}}\right|\le\frac CT
\shortintertext{and}
\bigl|\eHK\bigl(J,\Mp\bigr)-\eHK\bigl(J,\Mp[\varepsilon']\bigr)\bigr|\le\frac CT\,.
\end{gather*}
\end{romlist}
\end{theorem}

Note that $T_0$ and $C$ are chosen before the perturbations, the ideal $J$ and $q$. Statement \ref{thm:HK:b} says
that the Hilbert--Kunz functions of all sufficiently small perturbations converge to their limits at a common rate,
and simultaneously for all ideals $J$ containing $J_0$. In \cite{CS21} this kind of uniform convergence was proved
for ideals $J$ containing a fixed Frobenius power of $\mR$, under the additional assumptions mentioned in the
introduction \cite[Proposition~4.2.11 and Corollary~4.2.13]{CS21}; the passage from \ref{thm:HK:b} to
\ref{thm:HK:c} in \cref{ss:proofHK} is the same as in the proof of \cite[Theorem~4.2.14]{CS21}.

\begin{corollary}\label{cor:domain}
Let $(R,\mR)$ be a local domain of characteristic $p>0$, let $f\in\mR$ be a nonzero element, and let $J$ be an
$\mR$-primary ideal. Then there are $T_0$ and $C$ such that
\[
\bigl|\eHK\bigl(J,R/(f+\varepsilon)\bigr)-\eHK\bigl(J,R/(f+\varepsilon')\bigr)\bigr|\le C/T
\]
whenever $\varepsilon,\varepsilon'\in\mR^{T_0}$ and $\varepsilon-\varepsilon'\in\mR^{T}$.
\end{corollary}

\begin{proof}
If $\dim R\ge2$, apply \cref{thm:HK} with $M=R$, $I=(f)$ and $J_0=J$; here $\KH_1(I;R)=(0:_Rf)=0$. If $\dim R=1$, the
ideal $(f)$ is $\mR$-primary and $(f+\varepsilon)=(f)$ for all small $\varepsilon$, by \cref{cor:primary}.
\end{proof}

There is no assumption on the generic points of $R/(f)$ in \cref{cor:domain}; for example, $R/(f)$ need not be
reduced.

The proof of \cref{thm:HK} occupies the rest of this section. The main point is to show that there is a constant $C$
such that
\begin{equation}\label{eq:step}
\bigl|\HK_{pq}\bigl(J,\Mp\bigr)-p^{a}\HK_q\bigl(J,\Mp\bigr)\bigr|\le C\,q^{a-1}
\end{equation}
for all small perturbations, all $J\supset J_0$ and all $q$. For a single module this is a well known step in the
proof that the Hilbert--Kunz multiplicity exists; the difficulty is to find a bound which works for all the
perturbations at once. By \cref{thm:free,lem:ann}, all small perturbations $\Mp$ contain a free module over a power
series ring $A$, on the same basis, with a cokernel which is under control. The remaining problem is that the ideals
$\bracket{J}{q}$ are ideals of $R$ and not of $A$. We deal with this in three steps. In \cref{ss:coordinate} we show
that, after raising to a fixed power $Q$ of $p$, every element of $R$ acts on $\Mbar$ like a polynomial in one
element $z\in R$, with coefficients in $A$. This reduces the problem to modules over the power series ring $A[[Z]]$
which are free of finite rank over $A$, that is, to cokernels of matrices $Z-\Theta$ with entries in $A$. In
\cref{ss:matrices} we show that the lengths in question are the same, up to an error of the size allowed in
\eqref{eq:step}, for the cokernel of $Z-\Theta$ and for the hypersurface defined by the characteristic polynomial of
$\Theta$. For hypersurfaces $A[[Z]]/(h)$ the estimate \eqref{eq:step} is elementary, and this is done in
\cref{ss:polynomials}.

\subsection{A primitive element}\label{ss:coordinate}

\begin{lemma}\label{lem:coord}
Let $(R,\mR)$ be a Noetherian local ring of characteristic $p>0$, and let $A=\kappa[[x_1,\dots,x_a]]\subset R$ be a
subring which is a power series ring in $a\ge1$ variables over a field, with $\mA\subset\mR$ and field of
fractions $K$. Let $\fkc\subset R$ be an ideal such that $R/\fkc$ is a finite $A$-module. Then there exist
\[
z\in\mR,\qquad 0\ne b\in A,\qquad\text{a power $Q$ of $p$},\qquad\text{an integer }\delta\ge0,
\]
and, for every $u\in R$, a polynomial $P_u(Z)\in A[Z]$ of degree at most $\delta$, such that
\begin{equation}\label{eq:coord}
b\,u^{Q}-P_u(z)\in\fkc\qquad\text{for every }u\in R .
\end{equation}
\end{lemma}

\begin{proof}
Let $C=R/\fkc$. If $C\otimes_AK=0$, then $bC=0$ for some nonzero $b\in A$, and we can take $z=0$, $Q=1$ and
$P_u=0$. So assume that $C\otimes_AK\ne0$. Then
\[
E:=(C\otimes_AK)_{\red}=K_1\times\dots\times K_m
\]
is a product of finite field extensions of $K$. Let $K_j^{\sep}$ be the separable closure of $K$ in $K_j$, and put
$E_{\sep}=K_1^{\sep}\times\dots\times K_m^{\sep}$. Each $K_j$ is purely inseparable of finite degree over
$K_j^{\sep}$, so there is a power $Q_0$ of $p$ such that $y^{Q_0}\in E_{\sep}$ for all $y\in E$.

\emph{A primitive element of $E_{\sep}$.} Let $\nu=\dim_KE_{\sep}$. Since $E_{\sep}$ is a finite \'etale $K$-algebra, there
are exactly $\nu$ homomorphisms of $K$-algebras $\varphi_1,\dots,\varphi_\nu$ from $E_{\sep}$ to a separable closure
of $K$, and an element $y\in E_{\sep}$ generates $E_{\sep}$ as a $K$-algebra if and only if
$\varphi_1(y),\dots,\varphi_\nu(y)$ are pairwise distinct. For $i\ne j$ the elements $y$ with
$\varphi_i(y)=\varphi_j(y)$ form a proper $K$-subspace of $E_{\sep}$, and $K$ is an infinite field; hence $E_{\sep}$
has such a generator $y$. The image of $R$ spans $E$ as a $K$-vector space, so $b_1y$ is the image of an element $u_1\in R$
for some nonzero $b_1\in A$. Put $z=x_1u_1\in\mR$. The image $\bar z=x_1b_1y$ of $z$ in $E$ lies in $E_{\sep}$ and
generates it, so
\[
E_{\sep}=K\oplus K\bar z\oplus\dots\oplus K\bar z^{\,\nu-1}.
\]

\emph{Polynomials.} Let $\overline C$ be the image of $R$ in $E$. It is a finite $A$-module, hence so is
$\overline C\cap E_{\sep}$, and there is a nonzero $b_0\in A$ with
$b_0(\overline C\cap E_{\sep})\subset A\oplus A\bar z\oplus\dots\oplus A\bar z^{\,\nu-1}$. For $u\in R$ with image
$\bar u\in E$ we have $\bar u^{Q_0}\in\overline C\cap E_{\sep}$, so there is a polynomial $P_u^{0}\in A[Z]$ of degree
less than $\nu$ with
\[
b_0\,\bar u^{Q_0}=P_u^{0}(\bar z)\qquad\text{in }E.
\]

\emph{Nilpotents and torsion.} The image of the element $b_0u^{Q_0}-P_u^{0}(z)$ in $C\otimes_AK$ is nilpotent,
because it maps to zero in $E$. Let $Q_1$ be a power of $p$ such that the $Q_1$-th power of the nilradical of
$C\otimes_AK$ is zero, and let $b_2\in A$ be a nonzero element which annihilates the kernel of $C\to C\otimes_AK$.
Then
\[
b_2\bigl(b_0u^{Q_0}-P_u^{0}(z)\bigr)^{Q_1}=b_2b_0^{Q_1}u^{Q_0Q_1}-b_2P_u^{0}(z)^{Q_1}
\]
is zero in $C$. So \eqref{eq:coord} holds with $Q=Q_0Q_1$, $b=b_2b_0^{Q_1}$, $P_u=b_2(P_u^{0})^{Q_1}$ and
$\delta=(\nu-1)Q_1$.
\end{proof}

\begin{remark}\label{rem:coord}
The power $Q$ has two jobs in \cref{lem:coord}: it removes the inseparable part of the residue fields of
$C\otimes_AK$, so that one element $z$ suffices, and it kills the nilpotent elements. A simple example to keep in
mind is $R=A[[t]]$ and $\fkc=(t^{n})$. Here $C\otimes_AK=K[t]/(t^{n})$, and for $Q\ge n$ we have
$u^{Q}-u_0^{Q}\in(t^{n})$, where $u_0\in A$ is the constant term of $u\in A[[t]]$; so every $Q$-th power is congruent
to an element of $A$. This example also shows what the lemma does not see: the element $z$ only knows about the
reduced ring $E$, while the lengths we are interested in depend on the rank of $C$ over $A$, which is $n$. For this
reason the element $z$ will always be used together with a free $A$-module of full rank on which it acts.
\end{remark}

In the situation of \cref{lem:coord} let $D:=A[[Z]]$. If $V$ is an $R$-module which is finite over $A$, and
$\zeta\in R$ is an element with $\zeta^{k}V\subset\mA V$ for some $k$, then $V$ is a $D$-module, with $Z$ acting as
multiplication by $\zeta$. When $A\to R$ induces an isomorphism of residue fields, as will always be the case below,
the length of a quotient of $V$ of finite length is the same over $A$, over $D$ and over $R$. For an ideal
$\fkb\subset D$ we write $\HK_q(\fkb,V)=\len(V/\bracket{\fkb}{q}V)$, as for ideals of $R$. The next lemma expresses
the lengths $\HK_q(J,V)$ through the $D$-module structure of $V$.

\begin{lemma}\label{lem:transfer}
Let $(R,\mR)$ and $A=\kappa[[x_1,\dots,x_a]]\subset R$ be as in \cref{lem:coord}, and assume that $A\to R$ induces
an isomorphism of residue fields. Let $V$ be an $R$-module which is finite over $A$, let $N\subset V$ be a free
$A$-submodule, and let $\alpha\in A$ be a nonzero element with $\alpha V\subset N$. Let $\zeta\in R$ be an element with
$\zeta^{k}V\subset\mA V$ for some $k$, and regard $V$ as a module over $D=A[[Z]]$ with $Z$ acting as $\zeta$.

Let $J\subset R$ be an ideal with $x_1,\dots,x_a\in J$. Let $Q$ be a power of $p$, let $b\in A$ be nonzero, and let
$v\ge aQ+\ord_A(b)$ be an integer. Suppose that for every $u\in J$ there is a polynomial $P_u\in A[Z]$ such that
\begin{equation}\label{eq:deep}
\bigl(b\,u^{Q}-P_u(\zeta)\bigr)^{q}\,V\subset(x_1^{vq},\dots,x_a^{vq})V\qquad\text{for all }q .
\end{equation}
Put $\fka=(x_1^{v},\dots,x_a^{v})D+(P_u(Z)\mid u\in J)D$. Then, for all $q$,
\[
\HK_{Qq}(J,V)=\HK_q(\fka,V)-\HK_q(\fka+bD,V)+k_q,
\qquad0\le k_q\le\mu_A(V)\ord_A(\alpha)\,(Qq)^{a-1}.
\]
\end{lemma}

\begin{proof}
Write $(\ux^{[n]})$ for the ideal $(x_1^{n},\dots,x_a^{n})$ of $A$. The ideal $\bracket{\fka}{q}$ is generated by
the elements $x_i^{vq}$ and $P_u(Z)^{q}$, $u\in J$. Since $(bu^{Q}-P_u(\zeta))^{q}=b^{q}u^{Qq}-P_u(\zeta)^{q}$,
assumption \eqref{eq:deep} gives
\[
\bracket{\fka}{q}V=b^{q}\,\bracket{J}{Qq}V+(\ux^{[vq]})V\qquad\text{and}\qquad
\bracket{(\fka+bD)}{q}V=b^{q}V+(\ux^{[vq]})V .
\]
Hence multiplication by $b^{q}$ induces an exact sequence
\[
0\lra\mathcal K_q\lra\frac{V}{\bracket{J}{Qq}V}\xrightarrow{\ b^{q}\ }\frac{V}{\bracket{\fka}{q}V}\lra\frac{V}{\bracket{(\fka+bD)}{q}V}\lra0 ,
\]
and the formula holds with $k_q=\len(\mathcal K_q)$. To bound $k_q$, let $y\in V$ represent an element of
$\mathcal K_q$, so that $b^{q}y\in\bracket{\fka}{q}V$. After subtracting an element of $\bracket{J}{Qq}V$ from $y$ we
may assume that $b^{q}y\in(\ux^{[vq]})V$. Then $b^{q}\alpha y\in(\ux^{[vq]})N$. Let $y_1,\dots,y_r\in A$ be the
coordinates of $\alpha y$ in a basis of the free module $N$. Each $b^{q}y_l$ lies in
$(\ux^{[vq]})A\subset\mA^{vq}$, so
\[
\ord_A(y_l)\ge vq-q\ord_A(b)\ge aQq,\qquad\text{and hence}\qquad y_l\in\mA^{aQq}\subset(\ux^{[Qq]})A.
\]
Because $x_1,\dots,x_a\in J$, this shows that $\alpha y\in(\ux^{[Qq]})N\subset\bracket{J}{Qq}V$. Thus
$\alpha\mathcal K_q=0$. The module $V/\bracket{J}{Qq}V$ is generated by $\mu_A(V)$ elements over $A$ and annihilated by
$x_1^{Qq},\dots,x_a^{Qq}$, and \cref{lem:count} gives the bound for $k_q$.
\end{proof}

\subsection{Lengths modulo a polynomial}\label{ss:polynomials}

In this subsection and the next one we fix the following data:
\begin{equation}\label{eq:setD}
\begin{gathered}
A=\kappa[[x_1,\dots,x_a]]\ \text{ with $\kappa$ a field of characteristic $p$ and $a\ge1$},\qquad D=A[[Z]],\\
\text{an integer }v\ge1,\qquad\text{an ideal }\fka\subset D\text{ with }(x_1^{v},\dots,x_a^{v})\subset\fka .
\end{gathered}
\end{equation}
For an $m\times m$ matrix $F$ with entries in $D$ we put
\[
\Lq_q(F):=\HK_q\bigl(\fka,\coker(F)\bigr)=\len_D\bigl(\coker(F)\otimes_DD/\bracket{\fka}{q}\bigr),
\]
and for an element $h\in D$, regarded as a $1\times1$ matrix, $\Lq_q(h)=\HK_q(\fka,D/(h))$. All of
the bounds below depend only on the integers which appear in them; they do not depend on $\kappa$, on the ideal
$\fka$, or on $q$.

We say that $h\in D$ has \emph{Weierstrass degree} $n$ if its image in $\kappa[[Z]]$ is nonzero of order $n$. By
the Weierstrass preparation theorem (see \cite[Chapter~IV, \S9]{Lan02}), $h$ is then the product of a unit of $D$
and a distinguished polynomial of degree $n$, that is, a monic polynomial in $A[Z]$ of degree $n$ whose lower
coefficients are in $\mA$; and $D/(h)$ is a free $A$-module with basis $1,Z,\dots,Z^{n-1}$. The Weierstrass degree
of a product is the sum of the Weierstrass degrees of the factors. We record two simple consequences.

\begin{lemma}\label{lem:crude}
Let $F$ be an $m\times m$ matrix over $D$ whose determinant has Weierstrass degree $n$. Then, for all $q$, the
element $Z^{navq}$ annihilates $\coker(F)\otimes_DD/\bracket{\fka}{q}$, and $\Lq_q(F)\le mn(vq)^{a}$.
\end{lemma}

\begin{proof}
Let $h=\det F$, and write $\fkb_q$ for the ideal $(x_1^{vq},\dots,x_a^{vq})$ of $A$. In $D/(h)$ we have
$Z^{n}\in\mA\cdot D/(h)$, hence $Z^{navq}\in\mA^{avq}\cdot D/(h)$, and
$\mA^{avq}\subset\fkb_q\subset\bracket{\fka}{q}$. Moreover, $D/(hD+\fkb_qD)$ is free of rank $n$ over
$A/\fkb_q$, so it has length $n(vq)^{a}$. Finally, $h$ annihilates $\coker(F)$, which is generated by $m$
elements; so $\coker(F)\otimes_DD/\bracket{\fka}{q}$ is a quotient of the direct sum of $m$ copies of
$D/(hD+\bracket{\fka}{q})$.
\end{proof}

It is convenient to do the computations in a ring of finite length. For fixed $q$ and an integer $N\ge1$ let
\[
U=U_{q,N}:=D/\bigl(\bracket{\fka}{q}+Z^{Nq}D\bigr),\qquad\Lq^{U}(F):=\len\bigl(\coker(F\colon U^{m}\to U^{m})\bigr).
\]
Then $\Lq^{U}(F)\le\Lq_q(F)$, and by \cref{lem:crude} equality holds if $\det F$ has Weierstrass degree at most
$N/av$. We use $Z^{Nq}$, and not some other power of $Z$, so that the ideal $\bracket{\fka}{q}+Z^{Nq}D$ is still
generated by elements of the subring $A[[Z^{q}]]$; recall that $(\sum_ic_iZ^{i})^{q}=\sum_ic_i^{q}Z^{iq}$.

\begin{lemma}\label{lem:product}
Let $G$ and $F$ be $m\times m$ matrices over $D$, and let
\[
\delta^{U}(G,F):=\len\bigl(\im\bigl(\ker(G\colon U^{m}\to U^{m})\lra\coker(F\colon U^{m}\to U^{m})\bigr)\bigr).
\]
Then
\[
\Lq^{U}(GF)=\Lq^{U}(G)+\Lq^{U}(F)-\delta^{U}(G,F).
\]
In particular, $\Lq^{U}(GF)\le\Lq^{U}(G)+\Lq^{U}(F)$. Moreover, $\delta^{U}(G,F)=\delta^{U}(F,G)$ if $G$ and $F$
commute, and $\delta^{U}(G,F)\le\delta^{U}(G',F)$ if $\ker(G)\subset\ker(G')$ on $U^{m}$.
\end{lemma}

\begin{proof}
Multiplication by $G$ induces a map $\coker(F)\to\coker(GF)$. Its cokernel is $\coker(G)$, and its kernel is the
image of $\ker(G)$ in $\coker(F)$.
\end{proof}

To use this we will factor polynomials into linear factors, and for this we have to enlarge the ring $A$. By a
\emph{finite free extension} of $A$ of rank $\rho$ we mean an $A$-algebra $\Omega$ which is free of rank $\rho$ as
an $A$-module and which is a local ring with residue field $\kappa$. Then $\Omega$ is complete, and we put
\[
D_\Omega:=\Omega[[Z]]=D\otimes_A\Omega,\qquad U_\Omega:=U\otimes_A\Omega=D_\Omega/\bigl(\bracket{\fka}{q}D_\Omega+Z^{Nq}D_\Omega\bigr).
\]
For a matrix $F$ over $D$ the cokernel of $F$ on $U_\Omega^{m}$ is $\coker(F\colon U^{m}\to U^{m})\otimes_A\Omega$, so
\begin{equation}\label{eq:rho}
\Lq^{U_\Omega}(F)=\rho\cdot\Lq^{U}(F).
\end{equation}
\Cref{lem:product} holds for matrices over $D_\Omega$ acting on $U_\Omega^{m}$, with the same proof.

\begin{lemma}\label{lem:split}
Let $h\in A[Z]$ be a monic polynomial of degree $n\ge1$ whose lower coefficients are in $\mA$. Then there are a
finite free extension $\Omega$ of $A$ of rank $n!$ and elements $\theta_1,\dots,\theta_n$ in the maximal ideal of $\Omega$
such that $h=\prod_{i=1}^{n}(Z-\theta_i)$ in $\Omega[Z]$.
\end{lemma}

\begin{proof}
We adjoin the roots one at a time. The ring $A_1=A[X]/(h(X))$ is free of rank $n$ over $A$, and
$A_1/\mA A_1=\kappa[X]/(X^{n})$ is local with residue field $\kappa$; so $A_1$ is a local ring with residue field
$\kappa$, and the class $\theta_1$ of $X$ lies in its maximal ideal. In $A_1[Z]$ we have $h=(Z-\theta_1)h_1$ with
$h_1$ monic of degree $n-1$, and reducing modulo the maximal ideal of $A_1$ shows that the lower coefficients of
$h_1$ are in this maximal ideal. Now repeat the construction with $h_1$ over $A_1$.
\end{proof}

\begin{lemma}\label{lem:shift}
Let $\Omega$ be a finite free extension of $A$, let $\theta$ be an element of the maximal ideal of $\Omega$, and let
$w=Z-\theta\in D_\Omega$. Let $1\le j\le q$, and let $F$ be an $m\times m$ matrix over $D_\Omega$. Then, on
$U_\Omega$,
\begin{romlist}
\item\label{lem:shift:a} $\Lq^{U_\Omega}(w^{j})=j\,\Lq^{U_\Omega}(w)$;
\item\label{lem:shift:b} $\delta^{U_\Omega}(w^{j}\cdot\mathrm{id},F)\le\dfrac jq\,\Lq^{U_\Omega}(F)$.
\end{romlist}
\end{lemma}

\begin{proof}
Since $w^{q}=Z^{q}-\theta^{q}$, the subrings $\Omega[[Z^{q}]]$ and $\Omega[[w^{q}]]$ of $D_\Omega=\Omega[[w]]$ are
equal, and $D_\Omega$ is a free module over this subring with basis $1,w,\dots,w^{q-1}$. The ideal which defines
$U_\Omega$ is generated by elements of $\Omega[[w^{q}]]$; let $U_0$ be the quotient of $\Omega[[w^{q}]]$ by the
ideal generated by these elements. Then
\[
U_\Omega=U_0\oplus wU_0\oplus\dots\oplus w^{q-1}U_0 ,
\]
and multiplication by $w$ maps each summand isomorphically onto the next one, except for the last, which is mapped
to the first by multiplication with $w^{q}\in U_0$. From this description we read off, for $1\le j\le q$,
\begin{equation}\label{eq:shift}
U_\Omega/w^{j}U_\Omega\cong(U_0/w^{q}U_0)^{\oplus j}\qquad\text{and}\qquad
(0:_{U_\Omega}w^{j})=w^{q-j}\,(0:_{U_\Omega}w^{q}).
\end{equation}
The first statement of \eqref{eq:shift} gives \ref{lem:shift:a}. For \ref{lem:shift:b}, let
$\mathcal E=(0:_{U_\Omega^{m}}w^{q})$. By \eqref{eq:shift} the kernel of $w^{j}$ on $U_\Omega^{m}$ is
$w^{q-j}\mathcal E$. The submodule $\mathcal E$ is mapped into itself by $F$, and the image of $w^{q-j}\mathcal E$ in
$\coker(F)$ is a quotient of $w^{q-j}\mathcal G$, where $\mathcal G=\mathcal E/F\mathcal E$. Now $w^{q}\mathcal G=0$,
and in the filtration $\mathcal G\supset w\mathcal G\supset\dots\supset w^{q}\mathcal G=0$ each quotient
$w^{i}\mathcal G/w^{i+1}\mathcal G$ maps onto the next one. So the lengths of these quotients are non-increasing, and
the last $j$ of them make up at most $j/q$ of the total: $\len(w^{q-j}\mathcal G)\le\frac jq\len(\mathcal G)$.
Finally,
\[
\len(\mathcal G)=\len\bigl(\mathcal E/F\mathcal E\bigr)=\len\bigl(\ker(F|_{\mathcal E})\bigr)\le\len\bigl(\ker(F|_{U_\Omega^{m}})\bigr)=\Lq^{U_\Omega}(F).\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:powers}
In the situation \eqref{eq:setD}, let $h\in D$ have Weierstrass degree $n$. Then, for all $q$ and all integers
$1\le j\le q$,
\[
0\ \le\ j\,\Lq_q(h)-\Lq_q(h^{j})\ \le\ \binom n2\,j^{2}\,v^{a}\,q^{a-1}.
\]
\end{proposition}

\begin{proof}
We may assume that $n\ge1$ and that $h$ is a monic polynomial with lower coefficients in $\mA$. Let $\Omega$ be a
finite free extension of $A$ as in \cref{lem:split}, so that $h=w_1\cdots w_n$ with $w_i=Z-\theta_i$, and let $U=U_{q,N}$ with
$N=jnav$. Then $\Lq^{U}(h)=\Lq_q(h)$ and $\Lq^{U}(h^{j})=\Lq_q(h^{j})$ by \cref{lem:crude}, and by \eqref{eq:rho} it is
enough to show that
\begin{equation}\label{eq:powersOmega}
0\ \le\ j\,\Lq^{U_\Omega}(h)-\Lq^{U_\Omega}(h^{j})\ \le\ n!\binom n2\,j^{2}\,v^{a}\,q^{a-1}.
\end{equation}
The lower bound holds because $\Lq^{U_\Omega}$ is subadditive on products (\cref{lem:product}). For the upper
bound, note first that $D_\Omega/(w_i)\cong\Omega$, so that
\begin{equation}\label{eq:linear}
\Lq^{U_\Omega}(w_i)\le\len\bigl(\Omega/(x_1^{vq},\dots,x_a^{vq})\Omega\bigr)=n!\,(vq)^{a}.
\end{equation}
Let $g_i=w_1^{j}\cdots w_i^{j}$ for $0\le i\le n$. By \cref{lem:product,lem:shift},
\[
\Lq^{U_\Omega}(g_i)=j\,\Lq^{U_\Omega}(w_i)+\Lq^{U_\Omega}(g_{i-1})-\delta_i,\qquad
0\le\delta_i\le\frac jq\,\Lq^{U_\Omega}(g_{i-1})\le\frac{j^{2}}{q}\sum_{l<i}\Lq^{U_\Omega}(w_l),
\]
where the last inequality uses subadditivity and \cref{lem:shift}\ref{lem:shift:a}. Summing over $i$ we get
$\Lq^{U_\Omega}(h^{j})=j\sum_i\Lq^{U_\Omega}(w_i)-\sum_i\delta_i$. Since
$\Lq^{U_\Omega}(h)\le\sum_i\Lq^{U_\Omega}(w_i)$ by subadditivity, it follows from \eqref{eq:linear} that
\[
j\,\Lq^{U_\Omega}(h)-\Lq^{U_\Omega}(h^{j})\le\sum_{i=1}^{n}\delta_i\le\frac{j^{2}}{q}\sum_{i=1}^{n}(i-1)\,n!\,(vq)^{a}
=n!\binom n2j^{2}v^{a}q^{a-1}.\qedhere
\]
\end{proof}

The restriction $j\le q$ in \cref{prop:powers} cannot be dropped: if $Z\in\fka$ then $\Lq_q(Z^{j})=\Lq_q(Z^{q})$ for
all $j\ge q$.

\begin{corollary}\label{cor:frob}
In the situation \eqref{eq:setD}, let $h\in D$ have Weierstrass degree $n\ge1$. Then, for all $q$,
\[
0\ \le\ \Lq_{pq}(h)-p^{a}\,\Lq_q(h)\ \le\ p^{a}\binom n2v^{a}q^{a-1}
\]
and
\[
0\ \le\ \eHK\bigl(\fka,D/(h)\bigr)-\frac{\Lq_q(h)}{q^{a}}\ \le\ \frac{p}{p-1}\binom n2\frac{v^{a}}{q}.
\]
\end{corollary}

\begin{proof}
The Frobenius endomorphism of the regular local ring $D$ is flat \cite{Kun69}, and $D/\bracket{\fkm_D}{p}$ has
length $p^{a+1}$. Therefore $\HK_p(\fkb,D)=p^{a+1}\len(D/\fkb)$ for every ideal $\fkb$ such that $D/\fkb$
has finite length. For $\fkb=\bracket{\fka}{q}+hD$ this says that $\Lq_{pq}(h^{p})=p^{a+1}\Lq_q(h)$. On the other
hand, \cref{prop:powers} with $j=p$ and with $pq$ in place of $q$ gives
$0\le p\,\Lq_{pq}(h)-\Lq_{pq}(h^{p})\le\binom n2p^{2}v^{a}(pq)^{a-1}$. Dividing by $p$ we get the first statement.
Dividing it by $(pq)^{a}$ and summing the resulting inequalities for $q,pq,p^{2}q,\dots$ gives the second one; note
that $\dim D/(h)=a$, so that $\eHK(\fka,D/(h))=\lim_q\Lq_q(h)/q^{a}$.
\end{proof}

The next estimate compares two polynomials whose coefficients are close. It will be used in \cref{sec:chi}.

\begin{lemma}\label{lem:close}
In the situation \eqref{eq:setD}, let $h,h'\in A[Z]$ be monic polynomials of degree $n\ge1$ whose lower coefficients
are in $\mA$, and suppose that $h-h'\in\mA^{L}A[Z]$ for an integer $L\ge av$. Then, for all $q$,
\[
\frac{1}{q^{a}}\,\bigl|\Lq_q(h)-\Lq_q(h')\bigr|\le\frac{p\,a\binom n2v^{a+1}}{L},
\]
and hence
\[
\bigl|\eHK\bigl(\fka,D/(h)\bigr)-\eHK\bigl(\fka,D/(h')\bigr)\bigr|\le\frac{p\,a\binom n2v^{a+1}}{L}.
\]
\end{lemma}

\begin{proof}
Let $j$ be the smallest power of $p$ with $jL\ge avq$. Then $j\le q$, because $L\ge av$, and
\[
h^{j}-(h')^{j}=(h-h')^{j}\in\mA^{jL}D\subset\mA^{avq}D\subset(x_1^{vq},\dots,x_a^{vq})D\subset\bracket{\fka}{q}.
\]
Hence $\Lq_q(h^{j})=\Lq_q((h')^{j})$. If $j=1$ we are done. Otherwise $j<p\,avq/L$, and by \cref{prop:powers} both
$j\Lq_q(h)$ and $j\Lq_q(h')$ lie in the interval $[\Lq_q(h^{j}),\,\Lq_q(h^{j})+\binom n2j^{2}v^{a}q^{a-1}]$. Dividing by
$jq^{a}$ gives the claim.
\end{proof}

\subsection{Matrices}\label{ss:matrices}

We continue to use the notation \eqref{eq:setD}. The modules we have to deal with are not hypersurfaces
$D/(h)$ but cokernels of square matrices over $D$. The following theorem says that, as far as the lengths
$\Lq_q$ are concerned, a matrix can be replaced by its determinant.

\begin{theorem}\label{thm:matdet}
For all integers $m\ge1$ and $n\ge0$ there is a number $E(m,n)$, depending only on $m$ and $n$, with the following
property. In the situation \eqref{eq:setD}, let $F$ be an $m\times m$ matrix over $D$ whose determinant has
Weierstrass degree $n$. Then, for all $q$,
\[
\bigl|\Lq_q(F)-\Lq_q(\det F)\bigr|\ \le\ E(m,n)\,v^{a}\,q^{a-1}.
\]
One can take $E(1,n)=0$ and $E(m,n)=E(m-1,(m-1)n)+4m^{2}n^{2}$ for $m\ge2$.
\end{theorem}

The proof is by elimination. It uses the following consequence of \cref{lem:product,lem:shift}.

\begin{lemma}\label{lem:scalar}
Let $U=U_{q,N}$ for some $q$ and $N\ge1$. Let $u\in D$ have Weierstrass degree $n_1$, let $F$ be an $m\times m$
matrix over $D$ whose determinant has Weierstrass degree $n$, and let $j\ge1$. Then
\[
0\ \le\ jm\,\Lq^{U}(u)+\Lq^{U}(F)-\Lq^{U}(u^{j}F)\ \le\ m\Bigl(jn_1n+\binom{jn_1}{2}\Bigr)v^{a}q^{a-1}.
\]
\end{lemma}

\begin{proof}
The lower bound follows from subadditivity:
$\Lq^{U}(u^{j}F)\le\Lq^{U}(u^{j}\cdot\mathrm{id})+\Lq^{U}(F)\le jm\Lq^{U}(u)+\Lq^{U}(F)$. For the upper bound we
may assume that $n_1\ge1$ and that $u$ is a monic polynomial with lower coefficients in $\mA$. Let $\Omega$ be a
finite free extension of $A$ of rank $n_1!$ over which $u$ is a product of linear factors, and write
$u^{j}=w_{(1)}w_{(2)}\cdots w_{(jn_1)}$, where each linear factor of $u$ occurs $j$ times. Put $F_0=F$ and
$F_i=w_{(i)}F_{i-1}$. By \cref{lem:product} and \cref{lem:shift}\ref{lem:shift:b} (with $j=1$),
\[
\Lq^{U_\Omega}(F_i)=m\,\Lq^{U_\Omega}(w_{(i)})+\Lq^{U_\Omega}(F_{i-1})-\delta_i,\qquad0\le\delta_i\le\frac1q\,\Lq^{U_\Omega}(F_{i-1}).
\]
By subadditivity, \cref{lem:crude}, \eqref{eq:rho} and \eqref{eq:linear},
\[
\Lq^{U_\Omega}(F_{i-1})\le\Lq^{U_\Omega}(F)+m\sum_{l<i}\Lq^{U_\Omega}(w_{(l)})\le n_1!\,m\,(n+i-1)\,(vq)^{a}.
\]
Since $\Lq^{U_\Omega}(u)\le\sum_l\Lq^{U_\Omega}(w_l)$, where $w_1,\dots,w_{n_1}$ are the linear factors of $u$, we get
\[
jm\,\Lq^{U_\Omega}(u)+\Lq^{U_\Omega}(F)-\Lq^{U_\Omega}(u^{j}F)\le\sum_{i=1}^{jn_1}\delta_i
\le n_1!\,m\Bigl(jn_1n+\binom{jn_1}{2}\Bigr)v^{a}q^{a-1}.
\]
Now divide by $n_1!$ and use \eqref{eq:rho}.
\end{proof}

\begin{proof}[Proof of \cref{thm:matdet}]
We prove the following statement by induction on $m$: \emph{for all $q$ and $N$, and all $m\times m$ matrices $F$
over $D$ whose determinant has Weierstrass degree $n$, we have
$|\Lq^{U}(F)-\Lq^{U}(\det F)|\le E(m,n)v^{a}q^{a-1}$ on $U=U_{q,N}$.} The theorem follows by taking $N\ge nav$,
because then $\Lq^{U}=\Lq_q$ for both $F$ and $\det F$ (\cref{lem:crude}). For $m=1$ there is nothing to prove, and
if $n=0$ then $F$ is invertible and both lengths are zero. So let $m\ge2$ and $n\ge1$, and fix $q$ and $N$.
Throughout the proof we write $\Lq$ for $\Lq^{U}$ and $\delta$ for $\delta^{U}$.

\emph{The pivot.} The image of $\det F$ in $\kappa[[Z]]$ has order $n$. Hence in the expansion of the determinant as
a sum of products of entries, at least one product has an image in $\kappa[[Z]]$ of order at most $n$, and every
entry which occurs in this product has Weierstrass degree at most $n$. After permuting rows and columns, which
does not change $\coker(F)$ up to isomorphism or $\det F$ up to sign, we may assume that the entry $u$ in the upper
left corner of $F$ has Weierstrass degree $n_1\le n$. Write
\[
F=\begin{pmatrix}u&\rho\\ \sigma&F_1\end{pmatrix},\qquad
P=\begin{pmatrix}1&0\\ -\sigma&u\cdot\mathrm{id}\end{pmatrix},\qquad
PF=\begin{pmatrix}u&\rho\\ 0&G\end{pmatrix},\qquad G=uF_1-\sigma\rho ,
\]
where $\rho$ is a row and $\sigma$ is a column of length $m-1$. Taking determinants gives
$u^{m-1}\det F=u\det G$, so
\[
\det G=u^{m-2}\det F .
\]
This element has Weierstrass degree $n'=(m-2)n_1+n\le(m-1)n$.

\emph{First step: from $F$ to $PF$.} The cokernel of $P$ on $U^{m}$ is $(U/uU)^{m-1}$, so $\Lq(P)=(m-1)\Lq(u)$, and
the kernel of $P$ is contained in the kernel of $u\cdot\mathrm{id}$. By \cref{lem:product},
\[
\Lq(PF)=(m-1)\Lq(u)+\Lq(F)-\delta(P,F),\qquad0\le\delta(P,F)\le\delta(u\cdot\mathrm{id},F),
\]
and $\delta(u\cdot\mathrm{id},F)=m\Lq(u)+\Lq(F)-\Lq(uF)\le m\bigl(n_1n+\binom{n_1}{2}\bigr)v^{a}q^{a-1}$ by
\cref{lem:scalar}.

\emph{Second step: from $PF$ to $G$.} Projection onto the last $m-1$ coordinates maps $\coker(PF)$ onto $\coker(G)$,
and the kernel of this map is isomorphic to $U/(uU+\rho\ker G)$, where $\ker G$ is the kernel of $G$ on $U^{m-1}$.
Hence
\[
\Lq(PF)=\Lq(G)+\Lq(u)-\len\bigl((uU+\rho\ker G)/uU\bigr).
\]
By the adjugate formula $\det G$ annihilates $\ker G$, so $\rho\ker G\subset(0:_U\det G)$, and the last term is
at most
\[
\delta(\det G,u)=\delta(u,\det G)=\Lq(u)+\Lq(\det G)-\Lq(u\det G)\le\Bigl(n_1n'+\binom{n_1}{2}\Bigr)v^{a}q^{a-1},
\]
by \cref{lem:product} and \cref{lem:scalar} for $1\times1$ matrices.

\emph{Third step: from $\det G$ to $\det F$.} If $m=2$ then $\det G=\det F$. If $m\ge3$, then
\cref{lem:scalar}, for the $1\times1$ matrix $\det F$ and with $j=m-2$, gives
\[
0\le(m-2)\Lq(u)+\Lq(\det F)-\Lq(\det G)\le\Bigl((m-2)n_1n+\binom{(m-2)n_1}{2}\Bigr)v^{a}q^{a-1}.
\]

\emph{Conclusion.} Combining the three steps we find that
\[
\bigl(\Lq(F)-\Lq(\det F)\bigr)-\bigl(\Lq(G)-\Lq(\det G)\bigr)
\]
is bounded in absolute value by the sum of the three error terms. Since $n_1\le n$ and $n'\le(m-1)n$, this sum
is at most $4m^{2}n^{2}v^{a}q^{a-1}$. The matrix $G$ has size $m-1$ and its determinant has Weierstrass degree
$n'\le(m-1)n$. So by induction, and because $E(m-1,n)$ is non-decreasing in $n$,
\[
\bigl|\Lq(G)-\Lq(\det G)\bigr|\le E(m-1,(m-1)n)\,v^{a}q^{a-1}.\qedhere
\]
\end{proof}

\begin{example}\label{ex:matdet}
The two lengths in \cref{thm:matdet} are not equal in general. Let $a=1$, $A=\kappa[[x]]$,
$F=\bigl(\begin{smallmatrix}Z&0\\0&Z-x\end{smallmatrix}\bigr)$ and $\fka=(x,Z)$. Then
$\coker(F)\cong A\oplus A$, with $Z$ acting as $0$ on the first summand and as $x$ on the second, and
$\Lq_q(F)=2q$. In $D/(\det F)=D/(Z^{2}-xZ)$, which is free over $A$ with basis $1,Z$, we have $Z^{q}=x^{q-1}Z$,
so $\Lq_q(\det F)=q+(q-1)$.
\end{example}

For a square matrix $\Theta$ with entries in $A$ whose image in $\Mat_r(\kappa)$ is nilpotent, the characteristic
polynomial $\det(Z-\Theta)$ is a monic polynomial of degree $r$ with lower coefficients in $\mA$, and
$\coker(Z-\Theta)$ is the free $A$-module $A^{r}$ with $Z$ acting through $\Theta$.

\begin{corollary}\label{cor:matstep}
In the situation \eqref{eq:setD}, let $\Theta$ be an $r\times r$ matrix over $A$ whose image in $\Mat_r(\kappa)$ is
nilpotent. Then, for all $q$,
\[
\bigl|\Lq_{pq}(Z-\Theta)-p^{a}\,\Lq_q(Z-\Theta)\bigr|\le C_1\,q^{a-1},\qquad
C_1=\Bigl[(p^{a-1}+p^{a})E(r,r)+p^{a}\binom r2\Bigr]v^{a}.
\]
\end{corollary}

\begin{proof}
Apply \cref{thm:matdet} to $F=Z-\Theta$ for $q$ and for $pq$, and \cref{cor:frob} to $h=\det(Z-\Theta)$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:HK}}{the theorem}}\label{ss:proofHK}

We now put the pieces together. By \cref{lem:mingens}\ref{lem:mingens:a} it is enough to prove the theorem for one
choice of minimal generators $(f_1,\dots,f_c)=I$, which we fix.

\emph{Reductions.} Completion does not change lengths, dimensions or Koszul homology, and it preserves the order of
a perturbation; so we may assume that $R$ is complete. Replacing $R$ by $R/\Ann_R(M)$ changes neither the
modules $\Mp$ nor the Koszul homology of the sequence $\uf$ on $M$; so we may also assume that $\Ann_R(M)=0$. After
this step $\uf$ may no longer be a minimal generating set of the ideal $I$ it generates. This is the reason why the
results of \cref{sec:tools} were proved for an arbitrary sequence of generators, and from now on we work with the
module $\KH_1(\uf;M)$, which has not changed. Now $\Supp(\Mbar)$ is the set of primes containing $I$, $\dim R/I=a$,
and $I+J_0$ is $\mR$-primary.

\emph{The data.} Fix a coefficient field $\kappa\subset R$ and elements $x_1,\dots,x_a\in J_0$ whose images are a
system of parameters of $R/I$; this is possible because $I+J_0$ is $\mR$-primary. Let
$A=\kappa[[x_1,\dots,x_a]]\subset R$, as in \cref{con:cohen}, and let $K$ be its field of fractions. We are in
the setup of \cref{sec:perturbations,sec:tools}; let $\fkl=I+\mA R$ and $s_0$ be as in \cref{lem:finite}. Since
$\KH_1(\uf;M)$ is a finite $A$-module of dimension less than $a=\dim A$, there is a nonzero $d\in A$ with
$d\,\KH_1(\uf;M)=0$. Choose:
\begin{itemize}
\item elements $m_1,\dots,m_\mu\in M$ whose images are minimal generators of the $A$-module $\Mbar$; so
$\mu=\mu_A(\Mbar)$;
\item elements $n_1,\dots,n_r\in M$ whose images in $\Mbar$ are a basis of a free $A$-submodule $\Nbar\subset\Mbar$
of rank $r=\rank_A(\Mbar)$, and put
\[
N:=An_1+\dots+An_r\subset M ;
\]
note that $r\ge1$, because $\dim\Mbar=\dim A$;
\item a nonzero element $\alpha\in A$ with $\alpha\Mbar\subset\Nbar$, which exists because $\Mbar/\Nbar$ is a
torsion $A$-module, and put $h:=\mu\cdot\ord_A(\alpha)=\ord_A(\alpha^{\mu})$;
\item an integer $T_1=T(\cD,M,N)$ as in \cref{thm:free}, for the sequence $\uf$ and the elements $n_1,\dots,n_r$;
\item $z\in\mR$, $b\in A$, $Q$, $\delta$ and the polynomials $P_u$ as in \cref{lem:coord}, for the ideal
$\fkc=I$;
\item an integer $s\ge1$ with $\mR^{s}\subset I+J_0$.
\end{itemize}
Finally let
\[
v:=aQ+\ord_A(b)+\delta h\qquad\text{and}\qquad T_0:=\max\{T_1,\ s_0(h+1)+1,\ s_0av,\ s+1\}.
\]
From now on $\varepsilon_1,\dots,\varepsilon_c$ and $\varepsilon_1',\dots,\varepsilon_c'$ denote elements of
$\mR^{T_0}$, and $J\supset J_0$ is a proper ideal. We know the following for all such $\varepsilon$'s:
\begin{alphlist}
\item\label{it:gen} $\Mp$ is generated by the images of $m_1,\dots,m_\mu$ as an $A$-module, and
$\mR^{s_0t}\Mp\subset\mA^{t}\Mp$ for all $t\ge1$;
\item\label{it:free} the images of $n_1,\dots,n_r$ in $\Mp$ are a basis of a free $A$-submodule $\Np$, and there is
an element $\alpha_{\ue}\in A$ with
\[
\ord_A(\alpha_{\ue})=h\qquad\text{and}\qquad\alpha_{\ue}\,\Mp\subset\Np .
\]
\end{alphlist}
Indeed, \ref{it:gen} is \cref{lem:finite}, and the first half of \ref{it:free} is \cref{thm:free}. For the second
half, note that $\mR^{s_0(h+1)}\subset\fkl^{h+1}\subset I+\mA^{h+1}R$, so that
$\varepsilon_1,\dots,\varepsilon_c\in\mR\bigl(I+\mA^{h+1}R\bigr)$. By \cref{lem:ann}, with $H=h+1$, there is an
$\alpha_{\ue}\in A$ with $\alpha_{\ue}\Mp\subset\Np$ and $\alpha_{\ue}-\alpha^{\mu}\in\mA^{h+1}$; since
$\ord_A(\alpha^{\mu})=h$, this element has order $h$.

\emph{Step 1: statement \ref{thm:HK:a} and a crude bound.} By \ref{it:free}, $\Mp$ is a finite $A$-module of
positive rank, so $\dim\Mp=\dim A=a$. Since $x_1,\dots,x_a\in J$, the module $\Mp/\bracket{J}{q}\Mp$ is generated by
$\mu$ elements over $A$ and is annihilated by $x_1^{q},\dots,x_a^{q}$. Hence it has finite length, and
\begin{equation}\label{eq:crudeHK}
\HK_q\bigl(J,\Mp\bigr)\le\mu\,q^{a}.
\end{equation}

\emph{Step 2: the estimate \eqref{eq:step}.} Fix $\varepsilon_1,\dots,\varepsilon_c$ and $J$, and write $V=\Mp$. By \ref{it:free} the
map $N\to\Np$ is an isomorphism, and we identify $N$ with its image $\Np\subset V$. We apply \cref{lem:transfer} to
$N\subset V$, with the element $\alpha_{\ue}$ in the role of $\alpha$, and with
\[
\zeta:=\alpha_{\ue}z,\qquad b':=\alpha_{\ue}^{\delta}b,\qquad P_u'(Z):=\alpha_{\ue}^{\delta}P_u(Z/\alpha_{\ue})\in A[Z]
\]
in the roles of $\zeta$, $b$ and $P_u$,
where $P_u'$ is a polynomial with coefficients in $A$ because $P_u$ has degree at most $\delta$. Let us check the
assumptions. We have $z^{s_0}V\subset\mA V$ by \ref{it:gen}, so $V$ is a module over $D=A[[Z]]$ with $Z$ acting as
$\zeta$. The elements $x_i$ are in $J$, and $v\ge aQ+\ord_A(b')$ because $\ord_A(\alpha_{\ue})=h$. For $u\in J$,
\[
b'u^{Q}-P_u'(\zeta)=\alpha_{\ue}^{\delta}\bigl(bu^{Q}-P_u(z)\bigr)\in I\subset\fe+\mR^{T_0},
\]
so this element maps $V$ into $\mR^{T_0}V$, and its $q$-th power maps $V$ into
\[
\mR^{T_0q}V\subset\mA^{avq}V\subset(x_1^{vq},\dots,x_a^{vq})V ,
\]
by \ref{it:gen} and because $T_0\ge s_0av$. This is \eqref{eq:deep}. So \cref{lem:transfer} applies, and with
$\fka=(x_1^{v},\dots,x_a^{v})D+(P_u'(Z)\mid u\in J)D$ we get, for all $q$,
\begin{equation}\label{eq:VJ}
\HK_{Qq}(J,V)=\HK_q(\fka,V)-\HK_q(\fka+b'D,V)+k_q,
\qquad0\le k_q\le\mu h(Qq)^{a-1}.
\end{equation}

Next we replace $V$ by $N$. Since $\zeta N\subset \alpha_{\ue}V\subset N$, the submodule $N$ is a $D$-submodule of $V$. Let
$\fkb\subset D$ be an ideal which contains $x_1^{w},\dots,x_a^{w}$ for some $w\ge1$. The inclusion $N\subset V$
and multiplication by $\alpha_{\ue}$ induce maps
\[
N/\fkb N\lra V/\fkb V\qquad\text{and}\qquad V/\fkb V\xrightarrow{\ \alpha_{\ue}\ }N/\fkb N
\]
whose composites, in either order, are multiplication by $\alpha_{\ue}$. So the cokernel of each of these maps is a quotient
of its target modulo $\alpha_{\ue}$, and \cref{lem:count} shows that
\begin{equation}\label{eq:VN}
\bigl|\len(V/\fkb V)-\len(N/\fkb N)\bigr|\le\mu h\,w^{a-1}.
\end{equation}

Now we describe $N$ as a $D$-module. Let $\Theta$ be the $r\times r$ matrix over $A$ which describes multiplication
by $\zeta$ on the basis of $N$ given by $n_1,\dots,n_r$. Since
$\zeta^{s_0+1}N\subset \alpha_{\ue}^{s_0+1}\mA V\subset\mA N$, the image of $\Theta$ in $\Mat_r(\kappa)$ is nilpotent, and $N$
is isomorphic, as a $D$-module, to $\coker(Z-\Theta)$. Thus $\HK_q(\fkb,N)$ is the number
$\Lq_q(Z-\Theta)$ of \cref{ss:polynomials}, formed with the ideal $\fkb$ in place of $\fka$. Both ideals $\fka$ and
$\fka+b'D$ contain $x_1^{v},\dots,x_a^{v}$, so \cref{cor:matstep} applies to them and gives
\[
\bigl|\HK_{pq}(\fkb,N)-p^{a}\HK_q(\fkb,N)\bigr|\le C_1q^{a-1}\qquad\text{for }\fkb=\fka\text{ and }\fkb=\fka+b'D .
\]
Combining this with \eqref{eq:VJ} and with \eqref{eq:VN}, applied to the four ideals $\bracket{\fka}{q}$,
$\bracket{(\fka+b'D)}{q}$, $\bracket{\fka}{pq}$ and $\bracket{(\fka+b'D)}{pq}$, we obtain
\[
\bigl|\HK_{Qpq}(J,V)-p^{a}\HK_{Qq}(J,V)\bigr|\le\bigl[2C_1+3\mu hv^{a-1}(p^{a-1}+p^{a})\bigr]q^{a-1}
\]
for all $q$; here we used $Q\le v$. This is \eqref{eq:step} for the powers $Qq$ of $p$. For powers $q<Q$ of $p$, the
left hand side of \eqref{eq:step} is at most $\mu p^{a}q^{a}\le\mu p^{a}Q\,q^{a-1}$ by \eqref{eq:crudeHK}. Hence
\eqref{eq:step} holds for all $q$ with the constant
\[
C_2:=\max\bigl\{2C_1+3\mu hv^{a-1}(p^{a-1}+p^{a}),\ \mu p^{a}Q\bigr\},
\]
where $C_1$ is the constant of \cref{cor:matstep}. Note that $C_2$ depends only on $p$, $a$, $r$, $\mu$, $h$, $Q$
and $v$, and not on $\varepsilon_1,\dots,\varepsilon_c$ or $J$.

\emph{Step 3: statement \ref{thm:HK:b}.} Dividing \eqref{eq:step} by $(pq)^{a}$ gives
\[
\left|\,\frac{\HK_{pq}\bigl(J,\Mp\bigr)}{(pq)^{a}}-\frac{\HK_q\bigl(J,\Mp\bigr)}{q^{a}}\right|\le\frac{C_2}{p^{a}q}.
\]
The limit of $\HK_{p^{k}q}(J,\Mp)/(p^{k}q)^{a}$ as $k\to\infty$ is $\eHK(J,\Mp)$, because $\dim\Mp=a$, and summing a
geometric series we get
\[
\left|\,\frac{\HK_q\bigl(J,\Mp\bigr)}{q^{a}}-\eHK\bigl(J,\Mp\bigr)\right|\le\frac{C_3}{q},\qquad C_3:=\frac{C_2}{p^{a-1}(p-1)}.
\]

\emph{Step 4: small powers of $p$.} Let $k_0=s+\mu_R(\mR)-1$. We claim that $\mR^{k_0q}\subset\bracket{(\mR^{s})}{q}$
for all $q$. Indeed, let $\xi_1,\dots,\xi_w$ be generators of $\mR$ and consider a monomial $\prod_i\xi_i^{e_i}$ of
degree $k_0q$. If $\sum_i\floor{e_i/q}\le s-1$, then $\sum_ie_i\le(s-1)q+w(q-1)<k_0q$; so
$\sum_i\floor{e_i/q}\ge s$, and the monomial is a multiple of the $q$-th power of a monomial of degree $s$. Now
$\mR^{s}\subset I+J_0=\fe+J_0$ by \cref{lem:nak}, because $T_0\ge s+1$. Therefore
\[
\mR^{k_0q}\subset\bracket{\bigl(\fe+J_0\bigr)}{q}\subset\fe+\bracket{J}{q}.
\]
Suppose that $\varepsilon_i-\varepsilon_i'\in\mR^{T}$ for all $i$, and that $k_0q\le T$. Then
$(\ufe[\varepsilon'])\subset\fe+\mR^{T}\subset\fe+\bracket{J}{q}$, and symmetrically; so
$\fe+\bracket{J}{q}=(\ufe[\varepsilon'])+\bracket{J}{q}$ and
\begin{equation}\label{eq:match}
\HK_q\bigl(J,\Mp\bigr)=\HK_q\bigl(J,\Mp[\varepsilon']\bigr)\qquad\text{whenever }k_0q\le T .
\end{equation}

\emph{Step 5: statement \ref{thm:HK:c}.} Suppose that $\varepsilon_i-\varepsilon_i'\in\mR^{T}$ for all $i$. Assume
first that $T\ge k_0$, and let $q_0$ be the largest power of $p$ with $k_0q_0\le T$; then $q_0>T/(pk_0)$. By
\eqref{eq:match} and Step 3,
\[
\bigl|\eHK\bigl(J,\Mp\bigr)-\eHK\bigl(J,\Mp[\varepsilon']\bigr)\bigr|\le\frac{2C_3}{q_0}<\frac{2pk_0C_3}{T}.
\]
For an arbitrary $q$, either $k_0q\le T$ and $\HK_q(J,\Mp)=\HK_q(J,\Mp[\varepsilon'])$, or $q>T/k_0$ and, by Step 3
again,
\[
\left|\,\frac{\HK_q\bigl(J,\Mp\bigr)}{q^{a}}-\frac{\HK_q\bigl(J,\Mp[\varepsilon']\bigr)}{q^{a}}\right|\le\frac{2C_3}{q}+\frac{2pk_0C_3}{T}<\frac{2(p+1)k_0C_3}{T}.
\]
If $T<k_0$, then both differences are at most $\mu<\mu k_0/T$ by \eqref{eq:crudeHK}. So \cref{thm:HK} holds with
$T_0$ as above and $C=\max\{C_3,\ 2(p+1)k_0C_3,\ \mu k_0\}$. \qed

\begin{remark}\label{rem:HKproof}
\begin{alphlist}
\item Step 5 uses only the uniform convergence \ref{thm:HK:b} and the fact that two perturbations which agree to a
high order have the same Hilbert--Kunz function for small $q$. For the multiplicities themselves, the estimate in
\ref{thm:HK:c} also follows from \cref{thm:chi} below, whose proof does not use \cref{thm:matdet}.
\item In Step 2 the isomorphism $N\cong\coker(Z-\Theta)$ can be seen as follows. The $D$-linear map $D^{r}\to N$
which sends the standard basis to the images of $n_1,\dots,n_r$ is surjective and vanishes on $(Z-\Theta)D^{r}$.
Since the image of $\Theta$ in $\Mat_r(\kappa)$ is nilpotent, every element of $D^{r}$ is congruent modulo
$(Z-\Theta)D^{r}$ to an element of $A^{r}$, and $A^{r}\to N$ is bijective.
\end{alphlist}
\end{remark}

%% file: 06-euler-characteristic.tex
\section{The Hilbert--Kunz Euler characteristic}\label{sec:chi}

In this section we drop the assumption on $\KH_1(I;M)$. \Cref{ex:intro} shows that the Hilbert--Kunz multiplicities
of the small perturbations of $\Mbar$ are then no longer close to the Hilbert--Kunz multiplicity of $\Mbar$. We will
see that there is a natural replacement for which the estimate of \cref{thm:HK}\ref{thm:HK:c} holds without any
assumptions: the alternating sum of the Hilbert--Kunz multiplicities of all the Koszul homology modules. From this we
get a formula for the smallest Hilbert--Kunz multiplicity that occurs among the perturbations of $\Mbar$ of high
order, and the converse of \cref{thm:HK}.

\subsection{Statements}\label{ss:chi}

Throughout this section $(R,\mR)$ is a Noetherian local ring of characteristic $p>0$, $M$ is a finite $R$-module,
$I=(f_1,\dots,f_c)\subset R$ is an ideal with a fixed set of minimal generators,
\[
a:=\dim\Mbar\ge1,
\]
and $J_0\subset R$ is an ideal such that $\Mbar/J_0\Mbar$ has finite length. By \cref{lem:ST,lem:nak} there is a
$T_1\in\NN$ such that, for all $\varepsilon_1,\dots,\varepsilon_c\in \mR^{T_1}$,
\begin{equation}\label{eq:T1}
\dim\Mp\le a\qquad\text{and}\qquad\fe+J_0+\Ann_R(M)=I+J_0+\Ann_R(M).
\end{equation}
The ideal on the right is $\mR$-primary. Let $\varepsilon_1,\dots,\varepsilon_c\in \mR^{T_1}$ and let $J\supset J_0$ be a proper
ideal. Each Koszul homology module $\KH_i(\ufe;M)$ is a finite module over $R/(\fe+\Ann_R(M))$; so its dimension is
at most $a$, and its quotient by $J$ has finite length. Therefore the following definition makes sense.

\begin{definition}\label{def:chiHK}
The \emph{Hilbert--Kunz Euler characteristic} of $\ufe$ on $M$, with respect to $J$, is
\[
\chiHK(\ufe;M,J):=\sum_{i=0}^{c}(-1)^{i}\,\eHKa\bigl(J,\KH_i(\ufe;M)\bigr).
\]
\end{definition}

It is important here that the same $a=\dim\Mbar$ is used for all perturbations and for all $i$. For example, if
$\dim\Mp<a$ then the term with $i=0$ is zero.

\begin{theorem}\label{thm:chi}
In the situation described above, there are a $T_0\ge T_1$ and a constant $C$ such that
\[
\bigl|\chiHK(\ufe;M,J)-\chiHK(\ufe[\varepsilon'];M,J)\bigr|\le\frac CT
\]
for all proper ideals $J\supset J_0$ and all $\varepsilon_1,\dots,\varepsilon_c,\varepsilon_1',\dots,\varepsilon_c'\in \mR^{T_0}$ such that
$\varepsilon_i-\varepsilon_i'\in\mR^{T}$ for all $i$. There is no restriction on $c$, and no assumption on
$\KH_1(I;M)$.
\end{theorem}

\begin{corollary}\label{cor:single}
In the situation described above, let $T_0$ and $C$ be as in \cref{thm:chi}, and let $J\supset J_0$ be a proper
ideal.
\begin{romlist}
\item\label{cor:single:a} For all $T\ge T_0$ and all $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$,
\[
\eHKa\bigl(J,\Mp\bigr)\ \ge\ \chiHK(\uf;M,J)-\frac CT ,
\]
and
\[
\bigl|\eHKa\bigl(J,\Mp\bigr)-\chiHK(\uf;M,J)\bigr|\le\frac CT\qquad\text{if }\dim\KH_1(\ufe;M)<a .
\]
The last condition holds if the sequence $f_1+\varepsilon_1,\dots,f_c+\varepsilon_c$ is filter-regular on $M$, and
there are such $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$ for every $T$.
\item\label{cor:single:b} The difference between the Hilbert--Kunz multiplicity of $\Mbar$ and the Euler
characteristic is
\[
\eHK\bigl(J,\Mbar\bigr)-\chiHK(\uf;M,J)=\sum_{\fkp}\eHK(J,R/\fkp)\,\chi_1(\uf;M_\fkp),
\]
where the sum is over the primes $\fkp\in\Supp(\Mbar)$ with $\dim R/\fkp=a$, and $\chi_1$ is as in \cref{ss:euler}.
\item\label{cor:single:c} The following are equivalent:
\begin{enumerate}[label=\textup{(\arabic*)},ref=\textup{(\arabic*)}]
\item\label{cor:single:c1} $\dim \KH_1(I;M)<a$;
\item\label{cor:single:c2} for every $\delta>0$ there is a $T\in\NN$ such that
\[
\bigl|\eHKa\bigl(J,\Mp\bigr)-\eHK\bigl(J,\Mbar\bigr)\bigr|<\delta\qquad\text{for all }\varepsilon_1,\dots,\varepsilon_c\in\mR^{T};
\]
\item\label{cor:single:c3} there is a $T\in\NN$ such that $\dim\Mp=a$ and
\[
\bigl|\eHK\bigl(J,\Mp\bigr)-\eHK\bigl(J,\Mbar\bigr)\bigr|\le\frac C{T'}\qquad\text{for all }T'\ge T\text{ and all }\varepsilon_1,\dots,\varepsilon_c\in\mR^{T'}.
\]
\end{enumerate}
\item\label{cor:single:d} If $\dim \KH_1(I;M)<a$, then there is a $T_0'\ge T_0$ such that
\[
\bigl|\eHK\bigl(J,\Mp\bigr)-\eHK\bigl(J,\Mp[\varepsilon']\bigr)\bigr|\le\frac CT
\]
for all proper ideals $J\supset J_0$ and all $\varepsilon_1,\dots,\varepsilon_c,\varepsilon_1',\dots,\varepsilon_c'\in \mR^{T_0'}$ with
$\varepsilon_i-\varepsilon_i'\in\mR^{T}$ for all $i$.
\end{romlist}
\end{corollary}

Statement \ref{cor:single:c} contains \cref{thm:C}\ref{thm:C:2}: already for a single ideal $J$, for example
$J=\mR$, the condition on $\KH_1(I;M)$ is necessary and sufficient for the Hilbert--Kunz multiplicities of the small
perturbations to be close to that of $\Mbar$. Statement \ref{cor:single:d} recovers the estimate for the
multiplicities in \cref{thm:HK}\ref{thm:HK:c}.

\begin{remark}\label{rem:chi}
\begin{alphlist}
\item For one element $f$ the Euler characteristic has only two terms, and
$\chiHK(f;M,J)=\eHK(J,M/fM)-\eHKa(J,(0:_Mf))$. So if $f+\varepsilon_j$ is a sequence of perturbations of $f$ whose
order goes to infinity, and $\dim\,(0:_M(f+\varepsilon_j))<a$ for all $j$, then
\[
\lim_{j\to\infty}\eHKa\bigl(J,M/(f+\varepsilon_j)M\bigr)=\eHK\bigl(J,M/fM\bigr)-\eHKa\bigl(J,(0:_Mf)\bigr).
\]
In \cref{ex:intro} this is $2-1=1$.
\item If $J$ is $\mR$-primary, then $\eHK(J,R/\fkp)\ge e(J,R/\fkp)/a!$ for the primes in \ref{cor:single:b}, so the
difference in \ref{cor:single:b} is at least $\Delta_J(\uf;M)/a!$, where $\Delta_J(\uf;M)$ is the integer of
\cref{cor:decrease}. In particular, when the condition on $\KH_1(I;M)$ fails, then by \ref{cor:single:a} there are, for
every $T\ge T_0$, elements $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$ with
$\eHKa(J,\Mp)\le\eHK(J,\Mbar)-1/a!+C/T$.
\item \Cref{thm:chi} is a statement about limits. We do not know whether there is a version of \cref{thm:HK}\ref{thm:HK:b}
for the Koszul homology modules, that is, whether the functions $q\mapsto q^{-a}\HK_q\bigl(J,\KH_i(\ufe;M)\bigr)$
converge at a rate which does not depend on the perturbation.
\end{alphlist}
\end{remark}

\subsection{Reduction to a domain}\label{ss:reduction}

Let $V$ be a finite $R$-module with $\Supp(V)\subset\Supp(M)$. For $\varepsilon_1,\dots,\varepsilon_c\in \mR^{T_1}$ and a proper ideal
$J\supset J_0$ we define $\chiHK(\ufe;V,J)$ by the formula of \cref{def:chiHK}, with the same $a$. This makes
sense for the same reasons as before: the support of $\KH_i(\ufe;V)$ is contained in the support of $\Mp$, and the
support of its quotient by $J$ is contained in $\{\mR\}$.

\begin{lemma}\label{lem:cycle}
Let $\varepsilon_1,\dots,\varepsilon_c\in \mR^{T_1}$, write $\ug=\ufe$, and let $J\supset J_0$ be a proper ideal. Let
$\mathcal P_{\ug}$ be the set of primes $\fkp\in\Supp(M/(\ug)M)$ with $\dim R/\fkp=a$.
\begin{romlist}
\item\label{lem:cycle:a} $\displaystyle\chiHK(\ug;M,J)=\sum_{\fkp\in\mathcal P_{\ug}}\chi(\ug;M_\fkp)\,\eHK(J,R/\fkp)$.
\item\label{lem:cycle:b}
$\displaystyle\eHKa\bigl(J,M/(\ug)M\bigr)-\chiHK(\ug;M,J)=\sum_{\fkp\in\mathcal P_{\ug}}\chi_1(\ug;M_\fkp)\,\eHK(J,R/\fkp)\ \ge0$,
with equality if and only if $\dim \KH_1(\ug;M)<a$.
\item\label{lem:cycle:c} $\displaystyle\chiHK(\ug;M,J)=\sum_{\fkq}\len_{R_\fkq}(M_\fkq)\,\chiHK(\ug;R/\fkq,J)$, where the
sum is over the primes $\fkq\in\Supp(M)$ with $\dim R/\fkq=c+a$.
\end{romlist}
\end{lemma}

\begin{proof}
The primes in $\mathcal P_{\ug}$ are minimal in the support of $M/(\ug)M$, so for $\fkp\in\mathcal P_{\ug}$ the module
$M_\fkp/(\ug)M_\fkp$ has finite length, and $\chi(\ug;M_\fkp)$ and $\chi_1(\ug;M_\fkp)$ are defined.

\ref{lem:cycle:a} Apply the associativity formula \eqref{eq:assoc} to each $\KH_i(\ug;M)$, and use that
$\KH_i(\ug;M)_\fkp=\KH_i(\ug;M_\fkp)$.

\ref{lem:cycle:b} By \eqref{eq:assoc},
$\eHKa(J,M/(\ug)M)=\sum_{\fkp\in\mathcal P_{\ug}}\len(M_\fkp/(\ug)M_\fkp)\,\eHK(J,R/\fkp)$. Subtracting
\ref{lem:cycle:a} gives the formula. The rest is proved in the same way as \cref{lem:Delta}: all the numbers
$\eHK(J,R/\fkp)$ are positive, and by \cref{lem:serre}\ref{lem:serre:b} the number $\chi_1(\ug;M_\fkp)$ is
non-negative, and it is zero if and only if $\KH_1(\ug;M)_\fkp=0$.

\ref{lem:cycle:c} Let $V$ be a finite $R$-module with $\Supp(V)\subset\Supp(M)$. As in \ref{lem:cycle:a},
\[
\chiHK(\ug;V,J)=\sum_{\fkp\in\mathcal P_{\ug}}\chi(\ug;V_\fkp)\,\eHK(J,R/\fkp).
\]
The right hand side is additive on short exact sequences, because the Euler characteristic of the Koszul complex
is. It vanishes if $\dim V<c+a$: in this case $\dim V_\fkp\le\dim V-\dim R/\fkp<c$ for $\fkp\in\mathcal P_{\ug}$,
and $\chi(\ug;V_\fkp)=0$ by \cref{lem:serre}\ref{lem:serre:a}. Now $\dim M\le c+a$. In a filtration of $M$ whose
quotients are of the form $R/\fkq$ with $\fkq\in\Supp(M)$, the primes $\fkq$ with $\dim R/\fkq=c+a$ are minimal in
$\Supp(M)$, and $R/\fkq$ occurs $\len(M_\fkq)$ times. This gives the formula.
\end{proof}

Completion preserves lengths, dimensions, Koszul homology and the order of a perturbation, so to prove \cref{thm:chi}
we may assume that $R$ is complete. By \cref{lem:cycle}\ref{lem:cycle:c} it is then enough to prove the theorem for
each of the finitely many modules $R/\fkq$, where $\fkq\in\Supp(M)$ and $\dim R/\fkq=c+a$: the constants are added
up, with the weights $\len(M_\fkq)$, and $T_0$ is the largest of the integers obtained. For such a prime, $B=R/\fkq$
is a complete local domain of dimension $c+a$, and $\dim B/\fe B=a$ for all $\varepsilon_1,\dots,\varepsilon_c\in \mR^{T_1}$: the
dimension is at most $a$ because the support of $B/\fe B$ is contained in that of $\Mp$, and at least
$\dim B-c=a$ by Krull's height theorem. Thus \cref{thm:chi} follows from the next proposition, applied to the images
in $B$ of the elements $f_i$, $\varepsilon_i$, $\varepsilon_i'$ and of the ideals $J$.

\begin{proposition}\label{prop:domain}
Let $(B,\fkm_B)$ be a complete local domain of characteristic $p>0$, and let $f_1,\dots,f_c\in\fkm_B$ be elements
such that
\[
\dim B=c+a\qquad\text{and}\qquad\dim B/(\uf)B=a\ge1 .
\]
Let $J_0\subset B$ be an ideal such that $B/((\uf)+J_0)$ has finite length. Then there are a $T_0\in\NN$ and a
constant $C$ such that
\[
\bigl|\chiHK(\ufe;B,J)-\chiHK(\ufe[\varepsilon'];B,J)\bigr|\le\frac CT
\]
for all proper ideals $J\supset J_0$ and all $\varepsilon_1,\dots,\varepsilon_c,\varepsilon_1',\dots,\varepsilon_c'\in \fkm_B^{T_0}$ with
$\varepsilon_i-\varepsilon_i'\in\fkm_B^{T}$ for all $i$.
\end{proposition}

The proof of \cref{prop:domain} is given in the next three subsections. The idea is the following. After a finite
projection, the domain $B$ can be replaced by a hypersurface with the same cycle, in such a way that the Euler
characteristic of the sequence $\ufe$ on $B$ is the Hilbert--Kunz multiplicity of a hypersurface $D/(h_{\ue})$ over a
power series ring $D$. The polynomial $h_{\ue}$ depends on the perturbation, but its coefficients change very little when
the perturbation changes very little, and for such polynomials we have \cref{lem:close}.

\subsection{The setting for the proof of \texorpdfstring{\cref{prop:domain}}{the proposition}}\label{ss:setting}

We use the notation of \cref{prop:domain}. Note that $f_1,\dots,f_c$ are minimal generators of the ideal $(\uf)B$:
an ideal of $B$ which is generated by fewer than $c$ elements has height less than $c$, and then its quotient has
dimension greater than $a$.

Fix a coefficient field $\kappa\subset B$ and elements $x_1,\dots,x_a\in J_0$ whose images are a system of
parameters of $B/(\uf)B$, and let
\[
A=\kappa[[x_1,\dots,x_a]]\subset B,\qquad D=A[[Z]],
\]
as in \cref{con:cohen}. We are in the situation of diagram $\cD$, with $R=B$, $I=(\uf)B$ and $M=B$. As in
\cref{lem:finite} let $\fkl=(\uf,\ux)B$, and let $s_0$ be an integer with $\fkm_B^{s_0}\subset\fkl$.

Without the condition on $\KH_1$ the perturbations of $B/(\uf)B$ can no longer be compared with each other as
$A$-modules, as in \cref{sec:tools}. They are all quotients of $B$, but $B$ itself is not finite over $A$. We can
repair this by adjoining to $A$ one variable for each generator of the perturbed ideal. Let
\[
S:=A[[Y_1,\dots,Y_c]],\qquad\mS=(\mA,Y_1,\dots,Y_c)S,\qquad L:=\Frac(S).
\]
This is a complete regular local ring with $S/(\uY)S=A$; as for $A$, we write $\ord_S(u)$ for the largest integer $j$
with $u\in\mS^{\,j}$. Let $\varepsilon_1,\dots,\varepsilon_c\in\fkm_B^{s_0+1}$. Since $B$ is complete, we may
substitute $f_i+\varepsilon_i$ for $Y_i$ in any power series $u\in S$, and we write
\[
u(\ufe)\in B
\]
for the result. In this way $B$ becomes an $S$-module, on which $u\in S$ acts as multiplication by $u(\ufe)$; in
particular $Y_i$ acts as multiplication by $f_i+\varepsilon_i$. We write
\[
B_{\ue}
\]
for $B$ with this $S$-module structure, and $B_0$ when $\varepsilon_1=\dots=\varepsilon_c=0$. So the $B_{\ue}$ are
all the same ring, with the same ideals; only the action of $S$ depends on the perturbation. By construction
\[
B_{\ue}/(\uY)B_{\ue}=B/\fe B\qquad\text{and}\qquad \KK(\uY;B_{\ue})=\KK(\ufe;B).
\]

\begin{lemma}\label{lem:Bs}
Let $\varepsilon_1,\dots,\varepsilon_c\in\fkm_B^{s_0+1}$.
\begin{romlist}
\item\label{lem:Bs:a} $\mS^{\,k}B_{\ue}=\fkl^{k}$ for all $k\ge1$, and $B_{\ue}$ is a finite $S$-module. Any elements
$m_1,\dots,m_\mu\in B$ whose images generate $B/(\uf)B$ as an $A$-module generate $B_{\ue}$ as an $S$-module.
\item\label{lem:Bs:b} The map $S\to B$, $u\mapsto u(\ufe)$, is injective, and the rank
\[
n:=\rank_S(B_{\ue})\ge1
\]
does not depend on $\varepsilon_1,\dots,\varepsilon_c$.
\item\label{lem:Bs:c} If $\varepsilon_1',\dots,\varepsilon_c'\in\fkm_B^{s_0+1}$ and
$\varepsilon_i-\varepsilon_i'\in\fkm_B^{T}$ for all $i$, then for every $u\in S$
\[
u(\ufe)-u(\ufe[\varepsilon'])\in\fkm_B^{T}\subset\fkl^{t},\qquad\text{where }t=\floor{T/s_0}.
\]
\end{romlist}
\end{lemma}

\begin{proof}
\ref{lem:Bs:a} The ideal $\mS B_{\ue}$ of $B$ is generated by $\mA$ and the elements $f_i+\varepsilon_i$, so it is
$\fe B+\mA B=\fkl$ by \cref{lem:finite}\ref{lem:finite:a}, and hence $\mS^{\,k}B_{\ue}=\fkl^{k}$ for all $k$. Thus
$B_{\ue}/\mS B_{\ue}=B/\fkl$ has finite length. Since
$B_{\ue}$ is separated in the $\mS$-adic topology and $S$ is complete, elements of $B$ which generate $B/\fkl$ over
$S$ generate $B_{\ue}$ over $S$ \cite[Theorem~8.4]{Mat89}; and the images of $A$-module generators of $B/(\uf)B$
generate $B/\fkl$.

\ref{lem:Bs:b} The domain $B$ is finite over the image of $S$, and $\dim B=c+a=\dim S$; so the kernel of $S\to B$ is
a prime ideal of height zero in the domain $S$, and the map is injective. In particular $B_{\ue}$ is a torsion free
$S$-module, and its rank is positive. Since $S$ is a regular local ring, the rank of a finite $S$-module is equal to
its multiplicity with respect to $\mS$, computed in dimension $\dim S$ \cite[Theorem~14.8]{Mat89}. By
\ref{lem:Bs:a} this multiplicity is determined by the lengths of the modules $B/\fkl^{k}$, and none of this depends
on the perturbation.

\ref{lem:Bs:c} Write $u=\sum_\beta u_\beta Y_1^{\beta_1}\cdots Y_c^{\beta_c}$ with $u_\beta\in A$. Each of the differences
$\prod_i(f_i+\varepsilon_i)^{\beta_i}-\prod_i(f_i+\varepsilon_i')^{\beta_i}$ lies in the ideal generated by the
$\varepsilon_i-\varepsilon_i'$, and
this ideal is closed in $B$; so $u(\ufe)-u(\ufe[\varepsilon'])$ lies in it as well. The inclusion follows from
$\fkm_B^{T}\subset\fkm_B^{s_0t}\subset\fkl^{t}$.
\end{proof}

Next we apply \cref{lem:coord} to the ring $B$ and the ideal $\fkc=(\uf)B$. This gives $z\in\fkm_B$, a nonzero
$b\in A$, a power $Q$ of $p$ and polynomials $P_u\in A[Z]$ with
\begin{equation}\label{eq:coordB}
b\,u^{Q}-P_u(z)\in(\uf)B\qquad\text{for all }u\in B .
\end{equation}
Let $v:=aQ+\ord_A(b)$, and for a proper ideal $J\supset J_0$ of $B$ let
\[
\fka_J:=(x_1^{v},\dots,x_a^{v})D+(P_u(Z)\mid u\in J)D .
\]
These ideals do not depend on the perturbation. Every finite module over one of the rings $B/\fe B$ with
$\varepsilon_1,\dots,\varepsilon_c\in \fkm_B^{s_0+1}$ is a finite $A$-module (\cref{lem:finite}), and we regard it as a $D$-module with
$Z$ acting as multiplication by $z$.

\begin{lemma}\label{lem:transferB}
Let $T\ge\max\{s_0+1,s_0av\}$ and $\varepsilon_1,\dots,\varepsilon_c\in \fkm_B^{T}$, and let $J\supset J_0$ be a proper ideal of $B$.
Then, for every finite module $V$ over $B/\fe B$,
\[
Q^{a}\,\eHKa(J,V)=\eHKa(\fka_J,V)-\eHKa(\fka_J+bD,V).
\]
\end{lemma}

\begin{proof}
We check the assumptions of \cref{lem:transfer} for $V$ and $\zeta=z$. The module $V$ is finite over the domain $A$,
so it contains a free $A$-submodule $N$ with $\alpha V\subset N$ for some nonzero $\alpha\in A$. We have
$\fkm_B^{s_0t}V\subset\mA^{t}V$ for all $t$ by \cref{lem:finite}\ref{lem:finite:a}; in particular $z^{s_0}V\subset\mA V$. The
elements $x_i$ are in $J$. By \eqref{eq:coordB}, for $u\in J$ the element $bu^{Q}-P_u(z)$ lies in
$(\uf)B\subset\fe B+\fkm_B^{T}$, so it maps $V$ into $\fkm_B^{T}V$, and its $q$-th power maps $V$ into
$\fkm_B^{Tq}V\subset\mA^{avq}V\subset(x_1^{vq},\dots,x_a^{vq})V$. So \cref{lem:transfer} applies:
\[
\HK_{Qq}(J,V)=\HK_q(\fka_J,V)-\HK_q(\fka_J+bD,V)+k_q,
\]
where $k_q$ is bounded by a constant times $q^{a-1}$. Dividing by $q^{a}$ and letting $q\to\infty$ gives the claim.
\end{proof}

\subsection{The characteristic polynomial}\label{ss:charpoly}

For $\varepsilon_1,\dots,\varepsilon_c\in \fkm_B^{s_0+1}$ let
\[
P_{\ue}(Z):=\det\bigl(Z-z\mid B_{\ue}\otimes_SL\bigr)\in L[Z]
\]
be the characteristic polynomial of multiplication by $z$ on the $L$-vector space $B_{\ue}\otimes_SL$. It is a monic
polynomial of degree $n$ (\cref{lem:Bs}\ref{lem:Bs:b}).

\begin{lemma}\label{lem:Pe}
The polynomial $P_{\ue}$ has coefficients in $S$, its lower coefficients are in $\mS$, and $P_{\ue}(z)=0$ in $B$.
\end{lemma}

\begin{proof}
The element $z$ is integral over $S$, so the roots of $P_{\ue}$ in an algebraic closure of $L$ are integral over
$S$, and so are its coefficients. Since $S$ is integrally closed, $P_{\ue}\in S[Z]$. By the Cayley--Hamilton
theorem $P_{\ue}(z)$ annihilates $B_{\ue}\otimes_SL$, and $B_{\ue}\to B_{\ue}\otimes_SL$ is injective because $B_{\ue}$ is a
torsion free $S$-module (\cref{lem:Bs}\ref{lem:Bs:b}).

It remains to show that the image of $P_{\ue}$ in $\kappa[Z]$ is $Z^{n}$. Let $m_1,\dots,m_\mu$ be generators of
$B_{\ue}$ as an $S$-module. Since $z^{s_0}\in\fkl=\mS B_{\ue}$, there are $c_{ij}\in\mS$ with
$z^{s_0}m_i=\sum_jc_{ij}m_j$ in $B_{\ue}$. Let $G_0(W)\in S[W]$ be the characteristic polynomial of the matrix
$(c_{ij})$; it is monic of degree $\mu$, with lower coefficients in $\mS$, and $G_0(z^{s_0})=0$ in $B$ by the
determinant trick. Thus $G(Z):=G_0(Z^{s_0})$ is a monic polynomial in $S[Z]$ with $G(z)=0$, and its image in
$\kappa[Z]$ is a power of $Z$. Every irreducible factor of $P_{\ue}$ in $L[Z]$ divides the minimal polynomial of $z$,
which divides $G$. Hence $P_{\ue}$ divides $G^{n}$ in $L[Z]$ and, since both polynomials are monic with coefficients
in $S$, also in $S[Z]$. So the image of $P_{\ue}$ in $\kappa[Z]$ is a monic divisor of a power of $Z$.
\end{proof}

Let
\[
h_{\ue}(Z)\in A[Z]
\]
be the image of $P_{\ue}$ under the map $S[Z]\to A[Z]$ which sends $Y_1,\dots,Y_c$ to zero. By \cref{lem:Pe} it is a
monic polynomial of degree $n$ whose lower coefficients are in $\mA$.

\begin{lemma}\label{lem:specialize}
Let $\varepsilon_1,\dots,\varepsilon_c\in \fkm_B^{s_0+1}$, and let $\fka\subset D$ be an ideal which contains $x_1^{v},\dots,x_a^{v}$.
Then
\[
\sum_{i=0}^{c}(-1)^{i}\,\eHKa\bigl(\fka,\KH_i(\ufe;B)\bigr)=\eHK\bigl(\fka,D/(h_{\ue})\bigr).
\]
\end{lemma}

\begin{proof}
Let $D_S:=S[[Z]]$. This is a regular local ring with $D_S/(\uY)=D$, and $B_{\ue}$ is a $D_S$-module, with $Z$ acting
as $z$. Let
\[
W:=D_S/(P_{\ue}).
\]
By \cref{lem:Pe} and the Weierstrass preparation theorem, $W$ is a free $S$-module of rank $n$, and $B_{\ue}$ is a
module over $W$. Note that $W/(\uY)W=D/(h_{\ue})$, a ring of dimension $a$.

\emph{Step 1.} We claim that $\len((B_{\ue})_{\mathfrak Q})=\len(W_{\mathfrak Q})$ for every prime $\mathfrak Q$ of $D_S$ with
$\dim D_S/\mathfrak Q=c+a$. Both lengths are zero unless $P_{\ue}\in\mathfrak Q$. In that case $D_S/\mathfrak Q$ is a
quotient of $W$, so it is finite over $S$ and has the same dimension as $S$; hence $\mathfrak Q\cap S=0$. It follows
that $(B_{\ue})_{\mathfrak Q}$ and $W_{\mathfrak Q}$ are localizations of the $L[Z]$-modules $B_{\ue}\otimes_SL$ and
$W\otimes_SL=L[Z]/(P_{\ue})$, at the prime of $L[Z]$ generated by a monic irreducible factor $\pi$ of $P_{\ue}$. Now
for an $L[Z]$-module $X$ of finite dimension over $L$, the length of the localization of $X$ at $(\pi)$ is the
exponent of $\pi$ in the characteristic polynomial of $Z$ on $X$; this is clear for $X=L[Z]/(\pi')$ with $\pi'$
irreducible, and both numbers are additive on short exact sequences. Since $Z$ has the same characteristic
polynomial, $P_{\ue}$, on $B_{\ue}\otimes_SL$ and on $L[Z]/(P_{\ue})$, the claim follows.

\emph{Step 2.} Let $\fkP$ be a prime of $D_S$ which contains $Y_1,\dots,Y_c$, with $\dim D_S/\fkP=a$. For a finite
$W$-module $X$ put
\[
\chi_\fkP(X):=\sum_{i=0}^{c}(-1)^{i}\,\len\bigl(\KH_i(\uY;X)_\fkP\bigr).
\]
The lengths are finite, because the modules $\KH_i(\uY;X)$ are finite modules over $D/(h_{\ue})$, and $\fkP$
corresponds to a prime of $D$ of dimension $a$. The function $\chi_\fkP$ is additive on short exact sequences of
finite $W$-modules, and $\chi_\fkP(X)=0$ if $\dim X<c+a$, because then $\dim X_\fkP\le\dim X-\dim D_S/\fkP<c$
(\cref{lem:serre}\ref{lem:serre:a}). Taking filtrations of $B_{\ue}$ and of $W$ with quotients of the form
$D_S/\mathfrak Q$, we conclude from Step 1 that $\chi_\fkP(B_{\ue})=\chi_\fkP(W)$.

\emph{Step 3.} The sequence $\uY$ is regular on the free $S$-module $W$, so $\KH_i(\uY;W)=0$ for $i\ge1$ and
$\KH_0(\uY;W)=D/(h_{\ue})$. On the other hand $\KK(\uY;B_{\ue})=\KK(\ufe;B)$. So Step 2 says that
\[
\sum_{i=0}^{c}(-1)^{i}\,\len\bigl(\KH_i(\ufe;B)_\fkP\bigr)=\len\bigl((D/(h_{\ue}))_\fkP\bigr)
\]
for every prime $\fkP$ of $D$ with $\dim D/\fkP=a$. Multiplying by $\eHK(\fka,D/\fkP)$ and summing over these primes
gives the lemma, by the associativity formula \eqref{eq:assoc} for the ring $D$.
\end{proof}

Combining \cref{lem:transferB,lem:specialize} we get, for all $\varepsilon_1,\dots,\varepsilon_c\in \fkm_B^{T}$ with
$T\ge\max\{s_0+1,s_0av\}$ and all proper ideals $J\supset J_0$,
\begin{equation}\label{eq:chi-h}
Q^{a}\,\chiHK(\ufe;B,J)=\eHK\bigl(\fka_J,D/(h_{\ue})\bigr)-\eHK\bigl(\fka_J+bD,D/(h_{\ue})\bigr).
\end{equation}
On the right hand side the two ideals and the ring $D$ are fixed before the perturbation is chosen. Only the
polynomial $h_{\ue}$ depends on $\varepsilon_1,\dots,\varepsilon_c$. Note also that no depth condition on $B$ was used, and that the argument
counts every component of the hypersurface $D/(h_{\ue})$ with its full multiplicity.

\subsection{Comparing the polynomials}\label{ss:compare}

To finish the proof of \cref{prop:domain} we have to compare $h_{\ue}$ and $h_{\ue'}$ for two perturbations.

\begin{lemma}\label{lem:coeff}
There are integers $T_2$ and $H\ge0$ with the following property. If
$\varepsilon_1,\dots,\varepsilon_c$ and $\varepsilon_1',\dots,\varepsilon_c'$ are elements of $\fkm_B^{T_2}$ with
$\varepsilon_i-\varepsilon_i'\in\fkm_B^{T}$ for all $i$, where $T\ge T_2$, then
\[
h_{\ue}-h_{\ue'}\in\mA^{\,t-2nH}A[Z]\qquad\text{for }t=\floor{T/s_0}.
\]
\end{lemma}

\begin{proof}
Let $m_1,\dots,m_\mu\in B$ be elements whose images generate $B/(\uf)B$ as an $A$-module; by
\cref{lem:Bs}\ref{lem:Bs:a} they generate $B_{\ue}$ as an $S$-module for all
$\varepsilon_1,\dots,\varepsilon_c\in\fkm_B^{s_0+1}$. Let $n_1,\dots,n_n\in B$ be elements whose images are a basis of
the $L$-vector space $B_0\otimes_SL$, and choose a nonzero $\alpha\in S$ with
\[
\alpha B_0\subset Sn_1+\dots+Sn_n\subset B_0 .
\]
Put
\[
H:=\mu\cdot\ord_S(\alpha)\qquad\text{and}\qquad T_2:=s_0(H+1)+1 .
\]

\emph{Step 1.} We claim that for all $\varepsilon_1,\dots,\varepsilon_c\in\fkm_B^{T_2}$ the $S$-submodule
\[
N_{\ue}:=Sn_1+\dots+Sn_n\subset B_{\ue}
\]
is free with basis $n_1,\dots,n_n$, and that there is an $\alpha_{\ue}\in S$ with
\[
\alpha_{\ue}B_{\ue}\subset N_{\ue}\qquad\text{and}\qquad\ord_S(\alpha_{\ue})=H .
\]
This is the argument of \cref{lem:ann}, over $S$. Write $\alpha m_i=\sum_jc_{ij}n_j$ in $B_0$, with $c_{ij}\in S$; in
$B$ this says that $\alpha(\uf)\,m_i=\sum_jc_{ij}(\uf)\,n_j$. By \cref{lem:Bs}\ref{lem:Bs:c} the elements
\[
\alpha(\ufe)\,m_i-\sum_jc_{ij}(\ufe)\,n_j
\]
are in $\fkm_B^{T_2}\subset\fkl^{H+1}=\mS^{\,H+1}B_{\ue}$. Since $m_1,\dots,m_\mu$ generate $B_{\ue}$ over $S$, there
are $e_{ik}\in\mS^{\,H+1}$ with
\[
\alpha\,m_i-\sum_{k=1}^{\mu}e_{ik}\,m_k=\sum_{j=1}^{n}c_{ij}\,n_j\quad\text{in }B_{\ue}\qquad(i=1,\dots,\mu).
\]
Let $\Phi$ be the $\mu\times\mu$ matrix $\alpha\cdot\mathrm{id}-(e_{ik})$ over $S$, and put
$\alpha_{\ue}=\det\Phi$. Multiplying the equations above by the adjugate of $\Phi$ we see that
$\alpha_{\ue}m_i\in N_{\ue}$ for all $i$, so $\alpha_{\ue}B_{\ue}\subset N_{\ue}$. Expanding the determinant gives
$\alpha_{\ue}-\alpha^{\mu}\in\mS^{\,H+1}$, and since $\ord_S(\alpha^{\mu})=H$ this implies that
$\ord_S(\alpha_{\ue})=H$; in particular $\alpha_{\ue}\ne0$. Now $B_{\ue}/N_{\ue}$ is annihilated by a nonzero element
of $S$, so $N_{\ue}$ has the same rank as $B_{\ue}$, which is $n$. A module of rank $n$ over a domain which is
generated by $n$ elements is free on these elements.

\emph{Step 2.} Now let $\varepsilon_1,\dots,\varepsilon_c$, $\varepsilon_1',\dots,\varepsilon_c'$, $T$ and $t$ be as
in the statement, and put
\[
\eta:=\alpha_{\ue}\,\alpha_{\ue'}\in S .
\]
Multiplication by $z$, followed by the action of $\eta$, maps $N_{\ue}$ into itself, because
$\alpha_{\ue}B_{\ue}\subset N_{\ue}$. Let $\Theta_{\ue}$ be the matrix of this map in the basis $n_1,\dots,n_n$; it has
entries in $S$. Define $\Theta_{\ue'}$ in the same way, using $N_{\ue'}\subset B_{\ue'}$. We claim that
\begin{equation}\label{eq:Theta}
\Theta_{\ue}-\Theta_{\ue'}\in\mS^{\,t}\Mat_n(S).
\end{equation}
To see this, let $\Theta^{\circ}$ be the matrix over $S$ with
\[
\alpha_{\ue}\,z\,n_j=\sum_k\Theta^{\circ}_{kj}\,n_k\quad\text{in }B_{\ue}\qquad(j=1,\dots,n),
\]
so that $\Theta_{\ue}=\alpha_{\ue'}\Theta^{\circ}$. In $B$ these equations say that
$\alpha_{\ue}(\ufe)\,z\,n_j=\sum_k\Theta^{\circ}_{kj}(\ufe)\,n_k$. By \cref{lem:Bs}\ref{lem:Bs:c} the same equations
hold with $\ufe[\varepsilon']$ in place of $\ufe$, up to elements of $\fkl^{t}=\mS^{\,t}B_{\ue'}$; that is,
\[
\alpha_{\ue}\,z\,n_j-\sum_k\Theta^{\circ}_{kj}\,n_k\ \in\ \mS^{\,t}B_{\ue'}\quad\text{in }B_{\ue'}\qquad(j=1,\dots,n).
\]
Multiplying by $\alpha_{\ue'}$, which maps $B_{\ue'}$ into $N_{\ue'}$, and comparing with the definition of
$\Theta_{\ue'}$, we find that
\[
\sum_k\bigl((\Theta_{\ue'})_{kj}-(\Theta_{\ue})_{kj}\bigr)\,n_k\ \in\ \mS^{\,t}N_{\ue'}\qquad(j=1,\dots,n).
\]
Since $N_{\ue'}$ is free on $n_1,\dots,n_n$, this proves \eqref{eq:Theta}.

\emph{Step 3.} Write $P_{\ue}=Z^{n}+\sum_{i=1}^{n}\gamma_{\ue,i}Z^{n-i}$ with $\gamma_{\ue,i}\in S$. Since
$N_{\ue}\otimes_SL=B_{\ue}\otimes_SL$, the characteristic polynomial of $\Theta_{\ue}$ is that of $\eta z$ on
$B_{\ue}\otimes_SL$, which is $Z^{n}+\sum_i\eta^{i}\gamma_{\ue,i}Z^{n-i}$. The same holds for $\Theta_{\ue'}$. The
coefficients of the characteristic polynomial of a matrix are polynomials in its entries, so \eqref{eq:Theta} implies
that $\eta^{i}(\gamma_{\ue,i}-\gamma_{\ue',i})\in\mS^{\,t}$ for all $i$. Because $\ord_S(\eta^{i})=2iH\le2nH$, it
follows that $\gamma_{\ue,i}-\gamma_{\ue',i}\in\mS^{\,t-2nH}$. Setting $Y_1=\dots=Y_c=0$ gives the lemma.
\end{proof}

\begin{proof}[Proof of \cref{prop:domain}]
Let
\[
T_0:=\max\bigl\{T_2,\ s_0av,\ 2s_0(2nH+av+1)\bigr\},
\]
and let $\varepsilon_1,\dots,\varepsilon_c,\varepsilon_1',\dots,\varepsilon_c'\in \fkm_B^{T_0}$ with $\varepsilon_i-\varepsilon_i'\in\fkm_B^{T}$ for all $i$. Since also
$\varepsilon_i-\varepsilon_i'\in\fkm_B^{T_0}$, we may assume that $T\ge T_0$. Let $t=\floor{T/s_0}$ and $L=t-2nH$. By
the choice of $T_0$,
\[
L\ge\frac{T}{s_0}-1-2nH\ge\frac{T}{2s_0}\ge av .
\]
By \cref{lem:coeff}, $h_{\ue}-h_{\ue'}\in\mA^{L}A[Z]$. Let $J\supset J_0$ be a proper ideal. Both of the ideals
$\fka_J$ and $\fka_J+bD$ contain $x_1^{v},\dots,x_a^{v}$, so \cref{lem:close} applies to each of them, and with
\eqref{eq:chi-h} we get
\[
Q^{a}\,\bigl|\chiHK(\ufe;B,J)-\chiHK(\ufe[\varepsilon'];B,J)\bigr|\le\frac{2p\,a\binom n2v^{a+1}}{L}\le\frac{4s_0\,p\,a\binom n2v^{a+1}}{T}.
\]
So the proposition holds with $C=4s_0\,p\,a\binom n2v^{a+1}/Q^{a}$.
\end{proof}

This completes the proof of \cref{thm:chi}.

\subsection{Proof of \texorpdfstring{\cref{cor:single}}{the corollary}}\label{ss:proof-single}

\ref{cor:single:a} Let $T\ge T_0$ and $\varepsilon_1,\dots,\varepsilon_c\in \mR^{T}$. By
\cref{lem:cycle}\ref{lem:cycle:b} and by \cref{thm:chi}, applied with $\varepsilon_1'=\dots=\varepsilon_c'=0$,
\[
\eHKa\bigl(J,\Mp\bigr)\ \ge\ \chiHK(\ufe;M,J)\ \ge\ \chiHK(\uf;M,J)-\frac CT .
\]
If $\dim\KH_1(\ufe;M)<a$, then the first inequality is an equality by \cref{lem:cycle}\ref{lem:cycle:b}, and
$\chiHK(\ufe;M,J)\le\chiHK(\uf;M,J)+C/T$ by \cref{thm:chi}. If $\ufe$ is filter-regular on $M$, then the modules
$\KH_i(\ufe;M)$ with $i\ge1$ have finite length, so $\dim\KH_1(\ufe;M)\le0<a$. Finally, for every $T$ there are
$\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$ such that $\ufe$ is filter-regular on $M$ (\cref{lem:filter}).

\ref{cor:single:b} This is \cref{lem:cycle}\ref{lem:cycle:b} for $\varepsilon_1=\dots=\varepsilon_c=0$.

\ref{cor:single:c} Assume \ref{cor:single:c2}. Let $\delta>0$, and let $T$ be as in \ref{cor:single:c2}; we may assume
that $T\ge T_0$ and $C/T<\delta$. Choose $\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$ such that $\ufe$ is
filter-regular on $M$. Then, by \ref{cor:single:c2} and \ref{cor:single:a},
\begin{align*}
\eHK\bigl(J,\Mbar\bigr)-\chiHK(\uf;M,J)
&\le\bigl|\eHK\bigl(J,\Mbar\bigr)-\eHKa\bigl(J,\Mp\bigr)\bigr|\\
&\qquad+\bigl|\eHKa\bigl(J,\Mp\bigr)-\chiHK(\uf;M,J)\bigr|<\delta+\frac CT<2\delta .
\end{align*}
Since $\delta$ was arbitrary, $\eHK(J,\Mbar)\le\chiHK(\uf;M,J)$. So the sum in \ref{cor:single:b}, which is
non-negative, is zero, and by \cref{lem:cycle}\ref{lem:cycle:b} this implies \ref{cor:single:c1}.

Now assume \ref{cor:single:c1}. By \cref{cor:open} there is a $T_0'\ge T_0$ such that $\dim\Mp=a$ and
$\dim \KH_1(\ufe;M)<a$ for all $\varepsilon_1,\dots,\varepsilon_c\in \mR^{T_0'}$. For these perturbations
\begin{equation}\label{eq:eHK-chi}
\eHK\bigl(J,\Mp\bigr)=\chiHK(\ufe;M,J)
\end{equation}
by \cref{lem:cycle}\ref{lem:cycle:b}; in particular $\eHK(J,\Mbar)=\chiHK(\uf;M,J)$. So \cref{thm:chi} shows that
\ref{cor:single:c3} holds with $T=T_0'$. Finally \ref{cor:single:c3} implies \ref{cor:single:c2}, because $\eHKa$ and
$\eHK$ agree for modules of dimension $a$.

\ref{cor:single:d} This follows from \eqref{eq:eHK-chi} and \cref{thm:chi}. \qed

%% file: 07-applications.tex
\section{Applications}\label{sec:applications}

\subsection{Radical extensions}\label{ss:roots}

When \cref{thm:HK} applies, the Hilbert--Kunz multiplicity of $R/I$ can be realized as a limit of Hilbert--Kunz
multiplicities of finite radical extensions of $R$, obtained by adjoining roots of minimal generators of $I$. For
positive integers $n_1,\dots,n_c$ and elements $f_1,\dots,f_c\in\mR$ we write
\[
R\bigl[f_1^{1/n_1},\dots,f_c^{1/n_c}\bigr]:=\frac{R[U_1,\dots,U_c]}{(U_1^{n_1}-f_1,\dots,U_c^{n_c}-f_c)}.
\]
This is a free $R$-module of finite rank and a local ring; its maximal ideal is generated by $\mR$ and
$U_1,\dots,U_c$.

\begin{corollary}\label{cor:roots}
Let $(R,\mR)$ be a Noetherian local ring of characteristic $p>0$, and let $I=(f_1,\dots,f_c)\subset R$ be an ideal
with minimal generators $f_1,\dots,f_c$. Assume that
\[
\dim \KH_1(I;R)<\dim R/I .
\]
Then there are a constant $C$ and an integer $T_0$ such that
\[
\Bigl|\eHK\bigl(R\bigl[f_1^{1/n_1},\dots,f_c^{1/n_c}\bigr]\bigr)-\eHK(R/I)\Bigr|\le\frac{C}{\min_in_i}
\]
for all $n_1,\dots,n_c\ge T_0$. In particular,
\[
\lim_{n_1\to\infty,\dots,n_c\to\infty}\eHK\bigl(R\bigl[f_1^{1/n_1},\dots,f_c^{1/n_c}\bigr]\bigr)=\eHK(R/I).
\]
\end{corollary}

\begin{proof}
We may assume that $R$ is complete. Let $R'=R[[U_1,\dots,U_c]]$, with maximal ideal $\fkm_{R'}$. The extension
$R\to R'$ is faithfully flat, the elements $f_1,\dots,f_c$ are minimal generators of $IR'$, and
\[
R'/IR'=(R/I)[[\uU]],\qquad \KH_1(IR';R')=\KH_1(I;R)\otimes_RR'=\KH_1(I;R)[[\uU]].
\]
So $\dim R'/IR'=\dim R/I+c\ge1$ and $\dim \KH_1(IR';R')<\dim R'/IR'$. The elements $f_i-U_i^{n_i}$ generate a
perturbation of $IR'$ of order $\min_in_i$, and
\[
R'/(f_1-U_1^{n_1},\dots,f_c-U_c^{n_c})=R\bigl[f_1^{1/n_1},\dots,f_c^{1/n_c}\bigr].
\]
Now apply \cref{thm:HK}\ref{thm:HK:c} to the ring $R'$, the ideal $IR'$ and $M=R'$, with $J_0=J=\fkm_{R'}$,
$\varepsilon_i=-U_i^{n_i}$ and $\varepsilon_i'=0$. Finally, $\HK_q(\fkm_{R'},R'/IR')=q^{c}\HK_q(\mR,R/I)$,
so $\eHK(R'/IR')=\eHK(R/I)$.
\end{proof}

The second statement of \cref{cor:roots} is \cite[Theorem~4.2.15]{CS21}, where $R$ is assumed to be reduced and
$F$-finite and, when $\dim R/I\ge1$, the completion of $R/I$ is assumed to be equidimensional and generically
reduced. Note that when $\dim R/I=0$ the assumption of \cref{cor:roots} says that $\KH_1(I;R)=0$, that is,
$f_1,\dots,f_c$ is a regular sequence. In \cite[Theorem~4.2.15]{CS21} no condition is imposed in this case, but the
condition is needed there as well:

\begin{example}\label{ex:roots}
Let $R=\FF_p[[x,y]]/(y^{2}-x^{3})$ and $I=(x,y)$. Then $\eHK(R/I)=1$. On the other hand
\[
R\bigl[x^{1/n},y^{1/n}\bigr]=\FF_p[[U,V]]/(V^{2n}-U^{3n})
\]
is a one-dimensional ring, so its Hilbert--Kunz multiplicity is its multiplicity, which is $2n$.
\end{example}

One should also keep in mind that $R[f^{1/n}]$ is defined by the equation $U^{n}=f$, and is in general not a domain
even if $R$ is. For example, if $R=\FF_p[[x]]$ and $f=x^{2}$, then $R[f^{1/2m}]=\FF_p[[x,U]]/(U^{2m}-x^{2})$ has
Hilbert--Kunz multiplicity $2=\eHK(R/(x^{2}))$ for every $m\ge1$, while the subring $\FF_p[[x^{1/m}]]$ of an
algebraic closure of the fraction field of $R$, which is also obtained from $R$ by adjoining a $2m$-th root of $f$,
is regular.

\subsection{\texorpdfstring{$F$}{F}-signature and \texorpdfstring{$F$}{F}-rational signature}\label{ss:signature}

Polstra and Smirnov showed that, for a parameter element $f$ of a Gorenstein local ring $R$ and under suitable
assumptions, the $F$-signature of $R/(f+\varepsilon)$ is close to that of $R/(f)$ when $\varepsilon$ lies in a high
power of the maximal ideal \cite{PS20,PS22}. In this subsection we show that results of this kind follow from \cref{thm:HK},
because the invariants in question can be written as differences of Hilbert--Kunz multiplicities of ideals which all
contain one fixed ideal.

We fix a Noetherian local ring $(R,\mR,\kappa)$ of characteristic $p>0$ and an ideal $I=(f_1,\dots,f_c)$ with a fixed
set of minimal generators, such that
\[
\Rbar=R/I\ \text{ is Cohen--Macaulay},\qquad a:=\dim\Rbar\ge1,\qquad\dim \KH_1(I;R)<a .
\]
We also fix elements $\uy=y_1,\dots,y_a$ of $\mR$ whose images form a system of parameters of $\Rbar$, and put
$\fkq=(\uy)R$.

\begin{lemma}\label{lem:CM}
There is a $T\in\NN$ such that, for all $\varepsilon_1,\dots,\varepsilon_c\in \mR^{T}$, the ring $\Rp$ is Cohen--Macaulay of dimension
$a$, the images of $y_1,\dots,y_a$ form a system of parameters of $\Rp$, and
\[
\Rp/\fkq\Rp=R/(I+\fkq)=:E
\]
as quotients of $R$. In particular, $\Rp$ has the same type as $\Rbar$, and it is Gorenstein if $\Rbar$ is.
\end{lemma}

\begin{proof}
We may assume that $R$ is complete. Fix a coefficient field $\kappa\subset R$ and let $A=\kappa[[y_1,\dots,y_a]]$,
as in \cref{con:cohen}. Since $\Rbar$ is a finite $A$-module which is Cohen--Macaulay of dimension $\dim A$, it is a
free $A$-module; in other words, the map $A\to\Rbar$ is flat. By \cref{prop:H1} there is a nonzero $d\in A$ with
$d\,\KH_1(I;R)=0$, and $\depth_{\mA}(A)=a\ge1$. So \cref{thm:flat} applies: there is a $T$ such that for all
$\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}$ the ring $\Rp$ is a finite free $A$-module, and
$\Rp/\mA\Rp=\Rbar/\mA\Rbar$ as quotients of $R$. This proves all the statements.
\end{proof}

So the Artinian ring $E$, and with it the socle $\Soc(E)=(0:_E\mR)$, is the same for all small perturbations. For a
nonzero $\kappa$-subspace $V\subset\Soc(E)$ let $J_V\subset R$ be the preimage of $V$ under $R\to E$. For
$\varepsilon_1,\dots,\varepsilon_c$ as in \cref{lem:CM}, the ideals $J_V\Rp$ are exactly the ideals $\fkq'$ of $\Rp$ with
$\fkq\Rp\subsetneq\fkq'\subset(\fkq\Rp:\mR)$, and $\len(J_V\Rp/\fkq\Rp)=\dim_\kappa V$. We put
\begin{align*}
\sigma(\ue;V)&:=\eHK\bigl(\fkq,\Rp\bigr)-\eHK\bigl(J_V,\Rp\bigr),\\
\sigma_q(\ue;V)&:=\frac{1}{q^{a}}\Bigl[\HK_q\bigl(\fkq,\Rp\bigr)-\HK_q\bigl(J_V,\Rp\bigr)\Bigr].
\end{align*}
(If $J_V=R$, which can only happen if $E=\kappa$, the terms involving $J_V$ are zero.)

Recall that the \emph{$F$-rational signature} $\srat(B)$ of a local ring $B$ of characteristic $p$, defined by
Hochster and Yao \cite{HY22}, is the infimum of the differences $\eHK(\fkq)-\eHK(\fkq')$ over all ideals $\fkq$
generated by a system of parameters of $B$ and all ideals $\fkq'\supsetneq\fkq$. The \emph{relative $F$-rational
signature} $\srel(B)$ of Smirnov and Tucker \cite{ST24} is the infimum of the quotients
$(\eHK(\fkq)-\eHK(\fkq'))/\len(\fkq'/\fkq)$ over the same pairs of ideals. For the Cohen--Macaulay rings $\Rp$
both invariants can be computed from one system of parameters and from the ideals $\fkq'$ between $\fkq$ and
$\fkq:\mR$ \cite[Theorem~2.4]{HY22}, \cite[Corollary~3.7]{ST24}. In our notation,
\begin{equation}\label{eq:sig}
\srat\bigl(\Rp\bigr)=\inf_{\dim_\kappa V=1}\sigma(\ue;V)\qquad\text{and}\qquad
\srel\bigl(\Rp\bigr)=\inf_{V\ne0}\frac{\sigma(\ue;V)}{\dim_\kappa V}.
\end{equation}

\begin{theorem}\label{thm:sig}
In the situation of this subsection, there are a $T_0\in\NN$ and a constant $C$ such that, for all
$\varepsilon_1,\dots,\varepsilon_c,\varepsilon_1',\dots,\varepsilon_c'\in \mR^{T_0}$ with $\varepsilon_i-\varepsilon_i'\in\mR^{T}$ for all $i$,
\[
\bigl|\srat\bigl(\Rp\bigr)-\srat\bigl(\Rp[\varepsilon']\bigr)\bigr|\le\frac CT\qquad\text{and}\qquad
\bigl|\srel\bigl(\Rp\bigr)-\srel\bigl(\Rp[\varepsilon']\bigr)\bigr|\le\frac CT .
\]
Moreover, for all $\varepsilon_1,\dots,\varepsilon_c\in \mR^{T_0}$ and all $q$,
\[
\Bigl|\inf_{\dim_\kappa V=1}\sigma_q(\ue;V)-\srat\bigl(\Rp\bigr)\Bigr|\le\frac Cq\qquad\text{and}\qquad
\Bigl|\inf_{V\ne0}\frac{\sigma_q(\ue;V)}{\dim_\kappa V}-\srel\bigl(\Rp\bigr)\Bigr|\le\frac Cq .
\]
\end{theorem}

\begin{proof}
Apply \cref{thm:HK} with $M=R$ and $J_0=\fkq$, and let $T_0$ and $C$ be as there; we may assume that $T_0$ is at
least the integer $T$ of \cref{lem:CM}. All of the ideals $J_V$ contain $\fkq$. Since $y_1,\dots,y_a$ is a regular
sequence on $\Rp$, the first term of $\sigma_q(\ue;V)$ is equal to $\len(E)$ for all $q$ and all perturbations. Hence
\cref{thm:HK} gives
\[
\bigl|\sigma_q(\ue;V)-\sigma(\ue;V)\bigr|\le\frac Cq\qquad\text{and}\qquad\bigl|\sigma(\ue;V)-\sigma(\ue';V)\bigr|\le\frac CT
\]
for every $V$. These bounds are preserved when we divide by $\dim_\kappa V$, and when we take the infimum over a set
of subspaces $V$. Now use \eqref{eq:sig}.
\end{proof}

For example, suppose that $R$ is excellent. Then a quotient $B$ of $R$ is $F$-rational if and only if $\srat(B)>0$
\cite[Theorem~4.1]{HY22}. So \cref{thm:sig} shows that if $\Rbar$ is $F$-rational, then $\Rp$ is $F$-rational for all
$\varepsilon_1,\dots,\varepsilon_c\in \mR^{T}$ as soon as $T\ge T_0$ and $T>C/\srat(\Rbar)$. For perturbations of a single
nonzerodivisor, De Stefani and Smirnov \cite[Section~3]{DSS24} studied the $F$-rational signature and proved that
$F$-rationality is $\fkm$-adically stable.

Now suppose that $R$ is $F$-finite, and let $s(B)$ denote the $F$-signature of an $F$-finite local ring $B$. If $B$ is
Gorenstein, $\fkq$ is an ideal generated by a system of parameters of $B$, and $u\in B$ generates the socle of
$B/\fkq$, then
\begin{equation}\label{eq:HL}
s(B)=\eHK(\fkq,B)-\eHK\bigl((\fkq,u),B\bigr)
\end{equation}
by a theorem of Huneke and Leuschke \cite{HL02}; see also \cite{Hun13}.

\begin{corollary}\label{cor:Fsig}
In the situation of this subsection, assume in addition that $R$ is $F$-finite and that $\Rbar$ is Gorenstein. Then,
with $T_0$ and $C$ as in \cref{thm:sig},
\[
\bigl|s\bigl(\Rp\bigr)-s\bigl(\Rp[\varepsilon']\bigr)\bigr|\le\frac CT
\]
for all $\varepsilon_1,\dots,\varepsilon_c,\varepsilon_1',\dots,\varepsilon_c'\in \mR^{T_0}$ with $\varepsilon_i-\varepsilon_i'\in\mR^{T}$ for all $i$.
\end{corollary}

\begin{proof}
By \cref{lem:CM} the rings $\Rp$ are Gorenstein, and $\Soc(E)$ is one-dimensional. By \eqref{eq:HL},
$s(\Rp)=\sigma(\ue;\Soc(E))$, and the claim follows as in the proof of \cref{thm:sig}.
\end{proof}

\begin{example}\label{ex:Aj}
Let $\kappa$ be a perfect field of characteristic $p$, and for $j\ge2$ let
\[
C_j=\kappa[[x,y,z]]/(xy-z^{j}),\qquad C_\infty=\kappa[[x,y,z]]/(xy).
\]
These are the quotients of $R=\kappa[[x,y,z]]$ by $f=xy$ and by its perturbations $xy-z^{j}$. The ring $C_\infty$
is Gorenstein of dimension two and $\KH_1(f;R)=0$, so \cref{cor:Fsig} applies. For $q=p^{e}$ let $a_e(C)$ be the
largest rank of a free direct summand of $F^{e}_*C$, so that $s(C)=\lim_ea_e(C)/q^{2}$. One has
$a_e(C)=\HK_q(\fkq,C)-\HK_q((\fkq,u),C)$ for $\fkq$ and $u$ as in \eqref{eq:HL}
\cite{HL02}.

For $C_j$ we can take $\fkq=(x,y)$ and $u=z^{j-1}$. The ring $C_j$ is free over $\kappa[[x,y]]$ with basis
$1,z,\dots,z^{j-1}$, and a direct computation gives, with $q=kj+b$ and $0\le b<j$,
\[
a_e(C_j)=b(k+1)^{2}+(j-b)k^{2}=\frac{q^{2}+b(j-b)}{j},\qquad\text{so}\qquad s(C_j)=\frac1j .
\]
For $C_\infty$ we can take $\fkq=(x+y,z)$ and $u=x$, and we find $a_e(C_\infty)=q$ and $s(C_\infty)=0$. Similarly,
with $\fkm=(x,y,z)$,
\[
\HK_q(\fkm,C_j)=q+2\sum_{i=1}^{q-1}\min\{q,ji\},\qquad\HK_q(\fkm,C_\infty)=q(2q-1),
\]
so that $\eHK(C_j)=2-1/j$ and $\eHK(C_\infty)=2$ (compare \cref{ex:sharp}). Thus
\[
s(C_j)-s(C_\infty)=\frac1j=\eHK(C_\infty)-\eHK(C_j),
\]
which shows that the rate $1/T$ in \cref{thm:sig,cor:Fsig} cannot be improved. Note also that for $q\le j$ the numbers
$a_e(C_j)$ and $\HK_q(\fkm,C_j)$ agree with those of $C_\infty$, although the limits are different. Some
values for $p=3$ are listed in \cref{tab:Aj}.
\end{example}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lcccccc@{}}
\toprule
 & \multicolumn{2}{c}{$q=3$} & \multicolumn{2}{c}{$q=9$} & & \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
 & $\HK_q(\fkm,C)$ & $a_e(C)$ & $\HK_q(\fkm,C)$ & $a_e(C)$ & $\eHK(C)$ & $s(C)$\\
\midrule
$C_2$ & $13$ & $5$ & $121$ & $41$ & $3/2$ & $1/2$\\
$C_3$ & $15$ & $3$ & $135$ & $27$ & $5/3$ & $1/3$\\
$C_4$ & $15$ & $3$ & $141$ & $21$ & $7/4$ & $1/4$\\
$C_5$ & $15$ & $3$ & $145$ & $17$ & $9/5$ & $1/5$\\
$C_\infty$ & $15$ & $3$ & $153$ & $9$ & $2$ & $0$\\
\bottomrule
\end{tabular}
\medskip
\caption{Hilbert--Kunz lengths and splitting numbers of the rings $C_j$ and $C_\infty$ of \cref{ex:Aj}, for
$p=3$.}\label{tab:Aj}
\end{table}

\subsection{\texorpdfstring{$s$}{s}-multiplicity}\label{ss:taylor}

In \cite{Tay18} Taylor introduced a multiplicity function that interpolates between the Hilbert--Samuel and the
Hilbert--Kunz multiplicity. Let $\fkb$ and $J$ be $\mR$-primary ideals of a local ring $(R,\mR)$ of characteristic
$p>0$. For a finite $R$-module $V$ of dimension $a$ and a real number $s>0$, put
\[
h_s(V):=\lim_{q\to\infty}\frac{1}{q^{a}}\,\len_R\!\left(\frac{V}{(\fkb^{\ceil{sq}}+\bracket{J}{q})V}\right),\qquad
e_s(V):=\frac{h_s(V)}{\mathcal H_s(a)},
\]
where $\mathcal H_s(a)$ is the volume of $\{t\in[0,1]^{a}\mid t_1+\dots+t_a\le s\}$. Taylor shows that the limit
exists, and calls $e_s(V)=e_s(\fkb,J;V)$ the \emph{$s$-multiplicity} of $V$. It is natural to wonder how the
$s$-multiplicity behaves under perturbations \cite[Section~5.2, Question~2.6]{CS21}.

\begin{theorem}\label{thm:taylor}
Let $(R,\mR)$ be a Noetherian local ring of characteristic $p>0$, let $I=(f_1,\dots,f_c)\subset R$ be an ideal with
minimal generators $f_1,\dots,f_c$, and let $M$ be a finite $R$-module such that $a=\dim\Mbar\ge1$ and
$\dim \KH_1(I;M)<a$. Let $\fkb$ and $J$ be $\mR$-primary ideals. Then for every $\delta>0$ there is a $T\in\NN$ such
that
\[
\bigl|e_s\bigl(\Mp\bigr)-e_s\bigl(\Mbar\bigr)\bigr|<\delta\qquad\text{for all }s>0\text{ and all }\varepsilon_1,\dots,\varepsilon_c\in\mR^{T}.
\]
\end{theorem}

\begin{proof}
By \cref{thm:HK}\ref{thm:HK:a} and the proof of \cref{lem:ST}, there is a $T_1$ such that for all
$\varepsilon_1,\dots,\varepsilon_c\in \mR^{T_1}$ we have $\dim\Mp=a$, and $\gr_\fkb(\Mp)$ is a quotient of $\gr_\fkb(\Mbar)$. Hence there
is a constant $C_0$ such that
\begin{equation}\label{eq:layers}
\len\bigl(\fkb^{i}V/\fkb^{i+1}V\bigr)\le C_0\,(i+1)^{a-1}\qquad\text{for all }i\ge0,
\end{equation}
for $V=\Mbar$ and for $V=\Mp$ with $\varepsilon_1,\dots,\varepsilon_c\in \mR^{T_1}$. In the rest of the proof $V$ is one of these modules.

\emph{Step 1: small and large $s$.} Choose integers $u_0,w_0\ge1$ with $J^{u_0}\subset\fkb$ and
$\fkb^{w_0}\subset J$. If $s\le1/(2u_0)$ and $q\ge2u_0$, then
$\bracket{J}{q}\subset J^{q}\subset\fkb^{\floor{q/u_0}}\subset\fkb^{\ceil{sq}}$, so
$h_s(V)=e(\fkb,V)\,s^{a}/a!$ and $e_s(V)=e(\fkb,V)$. If $s\ge s_\infty:=\max\{a,w_0\mu_R(J)\}$, then
$\fkb^{\ceil{sq}}\subset J^{\mu_R(J)q}\subset\bracket{J}{q}$, so $h_s(V)=\eHK(J,V)$ and $e_s(V)=\eHK(J,V)$. Thus
$e_s(V)$ is constant for $s\le1/(2u_0)$ and for $s\ge s_\infty$, and it is enough to prove the theorem for $s$ in the
interval $[1/(2u_0),s_\infty]$.

\emph{Step 2: approximation by Hilbert--Kunz multiplicities.} Fix a power $Q_0$ of $p$. For
$s\in[1/(2u_0),s_\infty]$ let $k=\ceil{sQ_0}$ and consider the $\mR$-primary ideal
\[
L_k:=\fkb^{k}+\bracket{J}{Q_0}.
\]
Let $w=\mu_R(\fkb)$. For every power $q'$ of $p$ we have
\begin{equation}\label{eq:mono}
\fkb^{\,q'k+(w-1)(q'-1)}\subset\bracket{(\fkb^{k})}{q'}\subset\fkb^{\,q'k}.
\end{equation}
The second inclusion is clear. For the first, take a monomial of degree $q'k+(w-1)(q'-1)$ in $w$ generators of
$\fkb$ and divide each exponent by $q'$ with remainder; if the quotients added up to at most $k-1$, the degree
would be at most $q'(k-1)+w(q'-1)$, which is smaller. So the monomial is a multiple of the $q'$-th power of a
monomial of degree $k$. Now let $q=q'Q_0$. Since $\ceil{sq}\le q'k<\ceil{sq}+q'$, \eqref{eq:mono} gives
\[
\fkb^{\,\ceil{sq}+wq'}+\bracket{J}{q}\ \subset\ \bracket{L_k}{q'}\ \subset\ \fkb^{\,\ceil{sq}}+\bracket{J}{q}.
\]
By \eqref{eq:layers}, the lengths of $V$ modulo the two outer ideals differ by at most the sum of the numbers
$\len(\fkb^{i}V/\fkb^{i+1}V)$ over $wq'$ consecutive values of $i$, all smaller than $(s_\infty+w+1)q$. Dividing by
$q^{a}=(q'Q_0)^{a}$ and letting $q'\to\infty$ we get
\begin{equation}\label{eq:taylor-approx}
0\ \le\ \frac{\eHK(L_k,V)}{Q_0^{a}}-h_s(V)\ \le\ \frac{wC_1}{Q_0},\qquad C_1:=C_0\,(s_\infty+w+1)^{a-1}.
\end{equation}

\emph{Step 3: conclusion.} Let $\delta>0$ and choose $Q_0$ with $wC_1/Q_0<\delta$. Only finitely many ideals $L_k$
occur as $s$ runs through $[1/(2u_0),s_\infty]$. By \cref{thm:HK}\ref{thm:HK:c} there is a $T\ge T_1$ such that
$|\eHK(L_k,\Mp)-\eHK(L_k,\Mbar)|<\delta Q_0^{a}$ for all of these ideals and all $\varepsilon_1,\dots,\varepsilon_c\in \mR^{T}$. By
\eqref{eq:taylor-approx} we then have $|h_s(\Mp)-h_s(\Mbar)|<3\delta$ for all $s$ in the interval. Since
$\mathcal H_s(a)\ge\mathcal H_{1/(2u_0)}(a)>0$ there, the claim follows.
\end{proof}

The proof only uses the estimate of \cref{thm:HK}\ref{thm:HK:c} for finitely many ideals at a time. The condition on
$\KH_1(I;M)$ cannot be dropped: for $s\ge s_\infty$ the number $e_s(V)$ is $\eHK(J,V)$, and
\cref{cor:single}\ref{cor:single:c} applies. We expect that the convergence in
\cref{thm:taylor} is again of order $1/T$, but this requires a version of \cref{thm:HK} for the ideals
$\fkb^{n}+\bracket{J}{q}$, which we do not discuss here.

%% file: 08-examples.tex
\section{Examples and further directions}\label{sec:examples}

We finish with some examples and with questions that we would like to address in future research.

\subsection{Examples}\label{ss:examples}

Given $I=(\uf)\subset R$ such that the conditions of \cref{thm:HK} are satisfied, it is natural to wonder if the
Hilbert--Kunz multiplicities $\eHK(\Rp)$ are actually equal to $\eHK(\Rbar)$ for small perturbations, as is the case
for the Hilbert--Samuel multiplicity. The following example, which for $s=1$ is \cite[Example~4.1]{PS20} and
\cite[Example~5.1.1]{CS21}, shows that we cannot expect this to happen, and that the rate $1/T$ in
\cref{thm:HK}\ref{thm:HK:c} is the best possible.

\begin{example}\label{ex:sharp}
Let $k$ be a field of characteristic $p>0$ and $R=k[[x,y,z]]$. Let $s$ be a power of $p$ (possibly $s=1$), let
$T\ge s$ be an integer, and consider
\[
f=(xy)^{s}\qquad\text{and}\qquad f+\varepsilon=(xy)^{s}-z^{T}.
\]
Here $a=2$ and $\KH_1(f;R)=0$, so \cref{thm:HK} applies. We claim that for every power $q\ge s$ of $p$, writing
$q=mT+r$ with integers $m\ge0$ and $0\le r<T$,
\begin{equation}\label{eq:sharp}
\HK_q\bigl(\mR,R/(f)\bigr)=2sq^{2}-s^{2}q,\qquad
\HK_q\bigl(\mR,R/(f+\varepsilon)\bigr)=\Bigl(2s-\frac{s^{2}}{T}\Bigr)q^{2}-\frac{s^{2}\,r(T-r)}{T}.
\end{equation}
Consequently
\[
\eHK\bigl(R/(f)\bigr)=2s\qquad\text{and}\qquad\eHK\bigl(R/(f+\varepsilon)\bigr)=2s-\frac{s^{2}}{T},
\]
so the multiplicities of $f$ and of its perturbation of order $T$ differ by exactly $s^{2}/T$. For $s=1$ the value
$2-1/T$ is well known; see \cite[Theorem~3.1]{Con96} or \cite[Example~3.18]{Hun13}. For $s>1$ the ring $R/(f)$ is
not reduced at either of its two minimal primes.

To prove \eqref{eq:sharp}, let $V=k[[x,y]]/(x^{q},y^{q})$. For $0\le j\le q$ the ideal $(xy)^{j}V$ is spanned by the
monomials $x^{\alpha}y^{\beta}$ with $j\le\alpha,\beta<q$, so $\len(V/(xy)^{j}V)=q^{2}-(q-j)^{2}$. This gives the
first formula, since $R/((f)+\bracket{\mR}{q})$ is the direct sum of $q$ copies of $V/(xy)^{s}V$. For the second
formula, note that $R/(f+\varepsilon,x^{q},y^{q})$ is a free $V$-module with basis $1,z,\dots,z^{T-1}$, on which
$z^{T}$ acts as $(xy)^{s}$. Hence
\[
z^{q}\cdot z^{i}=\begin{cases}(xy)^{sm}\,z^{\,i+r}&\text{if }i+r<T,\\[2pt](xy)^{s(m+1)}\,z^{\,i+r-T}&\text{if }i+r\ge T ,\end{cases}
\]
so the cokernel of multiplication by $z^{q}$ on this module is the direct sum of $T-r$ copies of $V/(xy)^{sm}V$ and
$r$ copies of $V/(xy)^{s(m+1)}V$. The exponents are at most $q$: clearly $sm\le mT\le q$, and if $r>0$ then
$s(m+1)\le q$ because $s$ divides $q$ and $sm<q$. Therefore the length is
\[
(T-r)\bigl(q^{2}-(q-sm)^{2}\bigr)+r\bigl(q^{2}-(q-sm-s)^{2}\bigr)=2sq^{2}-s^{2}\bigl(Tm^{2}+2mr+r\bigr),
\]
and $Tm^{2}+2mr+r=q^{2}/T+r(T-r)/T$. \Cref{tab:sharp} lists some values for $p=3$ and $s=1$.
\end{example}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrrrc@{}}
\toprule
 & $q=1$ & $q=3$ & $q=9$ & $q=27$ & $\eHK$\\
\midrule
$xy$ & $1$ & $15$ & $153$ & $1431$ & $2$\\
$xy-z^{2}$ & $1$ & $13$ & $121$ & $1093$ & $3/2$\\
$xy-z^{3}$ & $1$ & $15$ & $135$ & $1215$ & $5/3$\\
$xy-z^{4}$ & $1$ & $15$ & $141$ & $1275$ & $7/4$\\
$xy-z^{5}$ & $1$ & $15$ & $145$ & $1311$ & $9/5$\\
\bottomrule
\end{tabular}
\medskip
\caption{The lengths $\HK_q\bigl(\fkm,k[[x,y,z]]/(g)\bigr)$, where $\fkm=(x,y,z)$, for $p=3$ and the elements $g$ in
the first column (\cref{ex:sharp} with $s=1$). The row of $xy-z^{T}$ agrees with the row of $xy$ as long as $q\le T$.}
\label{tab:sharp}
\end{table}

It is interesting to observe what goes wrong in examples where the multiplicities behave badly with respect to
$\fkm$-adic perturbations. The next example is \cite[Example~4.3]{PS20} and \cite[Example~5.1.2]{CS21}; we look at
it again in the light of \cref{thm:chi}.

\begin{example}\label{ex:planeline}
Let $k$ be a field of positive characteristic, and set $R=k[[x,y,t]]/(xy,xt)$. As a $k$-vector space
$R=k[[y,t]]\oplus x\,k[[x]]$; the minimal primes of $R$ are $(x)$ and $(y,t)$, and $R$ is not equidimensional. We
take $J=\mR$.

\emph{The ideal $(y)$.} The ring $R/(y)=k[[x,t]]/(xt)$ has dimension $a=1$ and $\eHK(R/(y))=2$. Here
$\KH_1(y;R)=(0:_Ry)=x\,k[[x]]$ is a module of dimension one, with $\eHKa(\mR,x\,k[[x]])=1$. So the condition on $\KH_1$
fails, and
\[
\chiHK(y;R,\mR)=2-1=1 .
\]
By \cref{cor:single}\ref{cor:single:a}, the Hilbert--Kunz multiplicities of the rings $R/(y+\varepsilon)$ with
$\varepsilon\in\mR^{T}$ are at least $1-C/T$, and they are at most $1+C/T$ when $y+\varepsilon$ is a nonzerodivisor
on $R$. Indeed, $y+x^{n}$ is a nonzerodivisor on $R$, and $R/(y+x^{n})\cong k[[x,t]]/(x^{n+1},xt)$ has Hilbert--Kunz
multiplicity $1$ for every $n$. On the other hand $R/(y+t^{n})=k[[x,t]]/(xt)$ has Hilbert--Kunz multiplicity $2$ for
every $n$. So the numbers $\eHK(R/(y+\varepsilon))$ do not approach a single value as the order of $\varepsilon$ goes
to infinity.

\emph{The ideal $(x)$.} Here the situation is quite pathological. The ring $R/(x)=k[[y,t]]$ is regular of dimension
$a=2$, and $\KH_1(x;R)=(0:_Rx)=(y,t)k[[y,t]]$ also has dimension two. Thus
\[
\chiHK(x;R,\mR)=1-1=0 .
\]
The perturbations $R/(x+t^{n})\cong k[[y,t]]/(t^{n+1},t^{n}y)$ have dimension one, so
$\eHKa(\mR,R/(x+t^{n}))=0$ for $a=2$, in accordance with \cref{cor:single}\ref{cor:single:a}. As a ring of dimension
one, $R/(x+t^{n})$ has Hilbert--Kunz multiplicity $n$, which is unbounded. This shows why the dimension $a$ has to be
fixed in the definition of $\chiHK$ and in \cref{cor:single}.
\end{example}

In the next example $I$ is generated by two elements.

\begin{example}\label{ex:twoeq}
Let $k$ be a field of characteristic $p>0$, let $B=k[[s^{4},s^{3}t,st^{3},t^{4}]]\subset k[[s,t]]$, and let
\[
R=B[[z]],\qquad I=(s^{4},t^{4}),\qquad J=(z)R .
\]
Then $c=2$, $\dim R=3$ and $a=\dim R/I=1$. The monomials $1$, $s^{3}t$, $st^{3}$, $s^{6}t^{2}$, $s^{2}t^{6}$ are
a basis of $B/(s^{4},t^{4})$, so $R/I$ is a free $k[[z]]$-module of rank $5$, and $\eHK(J,R/I)=5$; note that for a
finite $k[[z]]$-module $V$ the number $\eHKa(J,V)$ is the rank of $V$.

To compute the Koszul homology, let $E=k[[s^{4},s^{3}t,s^{2}t^{2},st^{3},t^{4}]]$ be the normalization of $B$. The ring
$E$ is free over $k[[s^{4},t^{4}]]$ with basis $1,s^{3}t,s^{2}t^{2},st^{3}$, and $E/B\cong k$. Consider the exact
sequence $0\to R\to E[[z]]\to k[[z]]\to0$. Every sequence $s^{4},t^{4}+\varepsilon$ with $\varepsilon\in zR$ is
regular on $E[[z]]$, with quotient a free $k[[z]]$-module of rank $4$. On $k[[z]]$ the elements $s^{4}$ and $t^{4}$
act as zero. From the long exact sequences of Koszul homology one finds
\[
\KH_1(s^{4},t^{4};R)\cong k[[z]],\qquad \KH_2(s^{4},t^{4};R)=0,
\]
and, for the perturbations $s^{4},t^{4}+z^{j}$, which are regular sequences on $R$,
\[
R/(s^{4},t^{4}+z^{j})\cong k[[z]]^{\oplus4}\oplus k[[z]]/(z^{j}).
\]
Therefore
\[
\chiHK(s^{4},t^{4};R,J)=5-1+0=4=\eHK\bigl(J,R/(s^{4},t^{4}+z^{j})\bigr)\qquad\text{for all }j\ge1,
\]
as predicted by \cref{cor:single}\ref{cor:single:a}: the value $\chiHK(s^{4},t^{4};R,J)=4$ is attained by the
regular sequences $s^{4},t^{4}+z^{j}$, and it is smaller than $\eHK(J,R/I)=5$ because $\dim \KH_1(I;R)=1=a$. Note that
$\HK_q\bigl(J,R/(s^{4},t^{4}+z^{j})\bigr)=4q+\min\{q,j\}$, which agrees with $\HK_q(J,R/I)=5q$ for $q\le j$.
\end{example}

\begin{example}\label{ex:hochster}
In \cite[Proposition~4.4]{PS20} the authors work out the following example, reportedly due to Hochster; see also
\cite[Example~5.1.3]{CS21}. Let $k$ be a field of characteristic $p>0$, let
\[
S:=k[[x^{3},x^{2}y,y^{3},y^{2}z,z^{3},z^{2}x]]\subset k[[x,y,z]],
\]
and let $R:=S/(x^{3})$. Then $R/(y^{3})$ has dimension one and $\eHK(R/(y^{3}))=e(R/(y^{3}))=11$, while
$\eHK(R/(y^{3}+z^{3n}))=e(R/(y^{3}+z^{3n}))\ne11$ for every $n\not\equiv1$ mod $3$. By \cref{thm:HS} this is only
possible if
\[
\dim \KH_1(y^{3};R)=\dim\,(0:_Ry^{3})=1=\dim R/(y^{3}).
\]
\end{example}

\subsection{Further directions}\label{ss:questions}

Several of the questions raised in \cite[Section~5.2]{CS21} are answered by the results of this paper.
Question~2.2 there asked whether the equidimensionality and generic reducedness assumptions in
\cite[Theorem~4.2.14]{CS21} have anything to do with the conclusion; by \cref{thm:HK} they do not. Question~2.3
asked whether the condition on $\KH_1(I;M)$ is the correct general condition to ensure good behavior under
$\fkm$-adic perturbations; for the multiplicities considered here, \cref{thm:HS,cor:single} show that it is.
Question~2.6 asked for an analogue of these results for the $s$-multiplicity; this is \cref{thm:taylor}. Here are
some questions which remain. The first and the last are taken from \cite[Section~5.2, Questions~2.1 and~2.5]{CS21}.

\begin{question}\label{q:minh}
When $I=(\uf)\subset R$ satisfies the conditions of \cref{thm:HS}, there are equalities
\[
\sum_{\fkp\in\minh(R/I)}e(R/\fkp)\,\len\bigl((R/I)_\fkp\bigr)=\sum_{\fkq\in\minh(R/\fe)}e(R/\fkq)\,\len\bigl((R/\fe)_\fkq\bigr)
\]
for all sufficiently small perturbations $\fe$ of $I$. What can be said about the behavior of the sets
$\minh(R/\fe)\subset\Spec(R)$ as we range over small perturbations of $I$? The equality above certainly constrains
the size of these sets. Note that in \cref{ex:sharp}, with $s=1$, the ideals $(xy-z^{T})$ are prime and pairwise
distinct, so two primes of $\minh(R/I)$ can be replaced by a single prime which is different for every
perturbation.
\end{question}

\begin{question}\label{q:finite}
\Cref{thm:chi} concerns the Hilbert--Kunz multiplicities of the Koszul homology modules $\KH_i(\ufe;M)$. Do the
normalized Hilbert--Kunz functions of these modules converge uniformly for small perturbations, as in
\cref{thm:HK}\ref{thm:HK:b}? For $i=0$, is there a version of \cref{thm:HK}\ref{thm:HK:b} which does not assume the
condition on $\KH_1(I;M)$?
\end{question}

\begin{question}\label{q:test}
It is known that the $F$-singularities of $\mathbb Q$-Gorenstein rings behave particularly well under $\fkm$-adic
perturbations (see, e.g., \cite{DSS24} and \cite{PSi22}). \Cref{thm:sig,cor:Fsig} compare numerical invariants of
the Frobenius endomorphism of two perturbations $\Rp$ and $\Rp[\varepsilon']$. How do the test ideals, Cartier algebras, and
other constructions from $F$-singularity theory behave under perturbations in the Gorenstein or
$\mathbb Q$-Gorenstein case?
\end{question}